\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,caption,float,xcolor,tikz,url,textcomp,listings}
\usetikzlibrary{arrows.meta,calc}
\definecolor{citecolor}{HTML}{0071BC}
\definecolor{ink}{HTML}{172C42}
\definecolor{lake}{HTML}{00635F}
\definecolor{rust}{HTML}{A44621}
\definecolor{grayblue}{HTML}{475A70}
\usepackage[pagebackref=false,breaklinks=true,colorlinks,
 citecolor=citecolor,linkcolor=citecolor,urlcolor=citecolor,
 pdfauthor={Xiaoyu Li},
 pdftitle={Beating the Silver Rate Takes Choice, Not Clairvoyance}]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}

\setlist{nosep,leftmargin=1.7em,topsep=4pt}
\renewcommand{\paragraph}[1]{\par\vspace{1.25mm}\noindent\textbf{#1}\hspace{.6em}}
\floatstyle{ruled}
\newfloat{algorithm}{tbp}{loa}
\floatname{algorithm}{Algorithm}
\crefname{algorithm}{Algorithm}{Algorithms}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Open question}
\crefname{question}{Open question}{Open questions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{proposition}{Proposition}{Propositions}
\crefname{definition}{Definition}{Definitions}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\calH}{\mathcal H}
\newcommand{\risk}{\mathcal R}
\newcommand{\loss}{\mathcal L}
\newcommand{\dd}{\mathrm d}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\opt}{x_\star}
\newcommand{\val}{f_\star}
\newcommand{\gap}{\mathsf F}
\newcommand{\grad}{\mathsf G}
\newcommand{\distgrad}{\mathsf D}
\newcommand{\scd}{\mathsf S}
\newcommand{\cred}{\mathsf C}
\newcommand{\pcred}{\mathcal C}
\newcommand{\fs}{\varphi}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Law}{\mathcal P}
\newcommand{\eqdef}{\coloneqq}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ce}[1]{\lceil #1\rceil}
\newcommand{\file}[1]{\hyperref[code:#1]{\texttt{\detokenize{#1}}}}
\newcommand{\codefile}[2]{\par\vskip0pt plus 6\baselineskip\penalty-250\vskip0pt plus -6\baselineskip
 \vspace{1.25mm}\noindent\phantomsection\label{code:#1}\textbf{\texttt{\detokenize{#1}}}\hspace{.6em}#2\par\nobreak}
\title{Beating the Silver Rate Takes Choice, Not Clairvoyance}
\author{Xiaoyu Li\\ \href{mailto:xiaoyulics@gmail.com}{\texttt{xiaoyulics@gmail.com}}}
\date{December 2026}
\begin{document}
\hypersetup{pageanchor=false}
\maketitle
\thispagestyle{empty}
\begin{abstract}
\noindent
Gradient descent with stepsizes fixed in advance minimizes smooth convex functions at the silver rate \(T^{-s}\), where \(s=\log_2(1+\sqrt2)\approx1.2716\), and no fixed schedule has a better exponent. Two recent algorithms do better. One reads function values as it runs, and the other tosses coins before it starts. We show that a single quantity limits both: the number of schedules the algorithm can choose from. If it has \(2^B\) schedules, then its worst-case error is \(\Omega(T^{-s}(1+B)^{-(2-s)})\), even if a clairvoyant who knows the function picks the best one. Conversely, for \(B\le T\) we attain error \(O(T^{-s}(1+B)^{-(p-s)})\) in two ways: with \(p=1.2775\) by a deterministic algorithm that sees only gradients and makes \(B\) binary decisions, and with \(p=1.34\) in expectation by \(B\) coin tosses made in advance. A polynomial improvement over the silver rate therefore requires polynomially many bits of choice, and choosing among polynomially many schedules never suffices. An unbounded improvement requires only that \(B\) tend to infinity. The lower bound rests on one quadratic function that is hard for every stable schedule at once. For a single step and the squared gradient norm we solve the problem exactly. The optimal random stepsize is unique and partly continuous, and approximating it by \(K\) values costs \(\Theta(K^{-2})\) on the line and \(\Theta(K^{-1})\) in all higher dimensions.
\end{abstract}
\newpage
\pagestyle{empty}
{\setcounter{tocdepth}{2}\hypersetup{linkcolor=black}
\makeatletter
\renewcommand*\l@section[2]{\addpenalty{-\@highpenalty}\addvspace{1em}%
 \begingroup\parindent0pt\rightskip\@pnumwidth\parfillskip-\@pnumwidth\leavevmode\bfseries
 \setlength\@tempdima{1.9em}\advance\leftskip\@tempdima\hskip-\leftskip#1\nobreak\hfil\nobreak\hb@xt@\@pnumwidth{\hss#2}\par
 \penalty\@highpenalty\endgroup}
\renewcommand*\l@subsection{\@dottedtocline{2}{1.9em}{2.5em}}
\makeatother
\tableofcontents}
\newpage
\pagestyle{plain}
\hypersetup{pageanchor=true}
\setcounter{page}{1}
\section{Introduction}\label{sec:intro}
Plain gradient descent leaves one decision per iteration, the length of the step. On a convex function with Lipschitz gradient, constant stepsizes reduce the objective error at the rate \(1/T\) after \(T\) steps. Varying the stepsizes does better. The silver schedule of Altschuler and Parrilo \cite{AP1,AP} interleaves short steps with occasional very long ones and attains error \(O(T^{-s})\), where \(s=\log_2(1+\sqrt2)\approx1.2716\). For schedules fixed in advance the story ends there. Jeong and Hong \cite{JH} proved that no list of \(T\) real stepsizes written down before the run improves the silver rate by more than a constant factor.

Two recent algorithms get past this barrier while still moving along the current gradient at every step. Divilkovskiy \cite{D} reads function values during the run and uses them to decide whether to extend a block of steps. Grimmer, Shu and Wang \cite{GSW} never look at the function when choosing a step. Their algorithm tosses coins before it starts and follows the schedule that the coins select. Divilkovskiy also gives a randomized variant with the same exponent. The two results suggest two different explanations. In the first algorithm the gain looks like the value of information, since the algorithm learns about its input and adapts to it. In the second algorithm nothing is learned, and the gain looks like the value of surprise, since the adversary must commit to a function without seeing the coins.

The two explanations make conflicting predictions. If information is the source of the gain, then an algorithm that knows the entire function should do far better than one that tosses a few coins. We put this to the test in the most generous way. Fix a list of \(2^B\) schedules in advance. Show a clairvoyant selector the function and the starting point, and let it return the best final iterate that any schedule on the list produces. How much can this selector gain over the silver rate?

We prove that it gains at most a factor polynomial in \(B\). Complete knowledge of the function does not compensate for a short list: a clairvoyant choosing among polynomially many schedules, for which \(B=O(\log T)\), improves the silver rate by at most a power of \(\log T\). In the other direction, \(B\) bits buy a gain of order \((1+B)^c\) for a constant \(c>0\), and this requires neither clairvoyance nor function values. A deterministic algorithm that sees only gradients can do it, and so can an algorithm that sees nothing and tosses \(B\) coins. Information and randomness are thus two ways to spend one resource, the number of schedules available to choose from, which we measure in bits.

\subsection{Our results}\label{sec:results}
An \emph{instance} \(I\) consists of a convex function \(f\colon\R^d\to\R\) with \(L\)-Lipschitz gradient, a minimizer \(\opt\) of \(f\), and a starting point \(x_0\). The dimension \(d\) is finite and arbitrary. A \emph{schedule} \(h\in\R^T\) produces the iterates
\begin{equation}\label{eq:GD}
 x_{i+1}=x_i-(h_i/L)\nabla f(x_i), \qquad 0\le i<T .
\end{equation}
Let \(\val=f(\opt)\). We measure the final iterate by three normalized losses,
\begin{equation}\label{eq:loss}
 \gap=\frac{2(f(x_T)-\val)}{L\norm{x_0-\opt}^2},\qquad
 \grad=\frac{\norm{\nabla f(x_T)}^2}{2L(f(x_0)-\val)},\qquad
 \distgrad=\frac{\norm{\nabla f(x_T)}^2}{L^2\norm{x_0-\opt}^2},
\end{equation}
and write, for example, \(\gap(I,h)\) for the first loss when \(h\) is run on \(I\). A random schedule is \emph{oblivious} if its law does not depend on the instance.

Our first theorem bounds what any selection rule can achieve with \(B\) bits of choice. It is stated for a clairvoyant, and it therefore covers every algorithm that ends up following one of the \(2^B\) schedules, whatever that algorithm observes.

\begin{theorem}[Lower bound with hindsight]\label{thm:lower}
Let \(0\le B\le T\) with \(T\ge1\), and let \(\calH\subseteq\R^T\) be any set of at most \(2^B\) schedules. Then
\[
  \sup_I\,\min_{h\in\calH}\,\gap(I,h)\ =\ \Omega\!\left(\frac{1}{T^{s}\,(1+B)^{2-s}}\right).
\]
The same lower bound holds for \(\sup_I\E\,\gap(I,h)\) whenever \(h\) is an oblivious random schedule with Shannon entropy at most \(B\) bits. Both statements hold with \(\grad\) in place of \(\gap\), and with \(\distgrad\) in place of \(\gap\) and the right side squared. The stepsizes may have either sign.
\end{theorem}

Our second theorem shows that the gain grows polynomially with the number of bits, and that the bits can be spent online or in advance.

\begin{theorem}[Two ways to spend \(B\) bits]\label{thm:upper}
Let \(0\le B\le T\) with \(T\ge1\) and \(B\) an integer.
\begin{enumerate}[label=(\alph*)]
\item \emph{(Gradients only.)} There is a deterministic algorithm that evaluates at most \(T\) gradients and no function values, makes at most \(B\) binary decisions, and satisfies on every instance
\[
  \gap=O\!\left(\frac{1}{T^{s}(1+B)^{p-s}}\right)\qquad\text{with } p=\tfrac{511}{400}=1.2775 .
\]
Every step is determined by \(T\), \(B\) and the outcomes of the decisions so far. The algorithm needs to know neither \(\norm{x_0-\opt}\) nor \(f(x_0)-\val\).
\item \emph{(Coins only.)} There is an oblivious random schedule, sampled with at most \(B\) fair coin tosses, for which the same bound holds in expectation on every instance with \(p=\tfrac{67}{50}=1.34\). When \(T\ge10\) and \(B\ge\fl{T/5}\), it satisfies \(\sup_I\E\,\gap\le(1.27/T)^{1.34}\).
\end{enumerate}
In both parts the same algorithm satisfies the same bound for \(\grad\), and the squared bound for \(\distgrad\). All steps are nonnegative.
\end{theorem}

For real \(B\) one applies \cref{thm:upper} with \(\fl B\), which changes only the constants. For \(B>T\) both theorems hold with \(B\) replaced by \(T\) in the bounds: the algorithms use only \(T\) bits, and \cref{lem:chain} with \(D=T\) and \(k=1\) gives \(\Omega(T^{-2})\) for every schedule. Together the theorems locate two thresholds.

\begin{corollary}[Two thresholds]\label[corollary]{cor:threshold}
Allow \(B=B(T)\) bits of choice, and consider the worst-case value of \(\gap\).
\begin{enumerate}[label=(\alph*)]
\item Error \(o(T^{-s})\) is attainable if and only if \(B(T)\to\infty\).
\item Error \(O(T^{-s-\delta})\) is attainable for some constant \(\delta>0\) if and only if \(B(T)\ge T^{\eta}\) for some constant \(\eta>0\) and all large \(T\).
\end{enumerate}
Both equivalences hold for clairvoyant selection, for deterministic algorithms that see only gradients, and for oblivious coin tosses.
\end{corollary}
\begin{proof}
The upper bounds are \cref{thm:upper}. For the lower bounds, \cref{thm:lower} excludes error \(o(T^{-s})\) along any subsequence on which \(B\) is bounded. It also shows that error \(O(T^{-s-\delta})\) requires \(1+B=\Omega(T^{\delta/(2-s)})\).
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[yshift=.1cm]
 \node[draw=ink,thick,rounded corners=2pt,minimum width=2.5cm,minimum height=3.1cm] (menu) at (0,1.55) {};
 \node at (0,2.77) {\(2^B\) schedules};
 \foreach \y/\a/\b/\c/\e in {2.25/.12/.34/.12/.62,1.8/.12/.5/.12/.3,1.35/.2/.12/.72/.12,.45/.12/.22/.4/.5}{
  \begin{scope}[shift={(-.95,\y)}]
   \draw[line width=3pt,lake] (0,0)--++(\a,0) ++(.09,0)--++(\b,0) ++(.09,0)--++(\c,0) ++(.09,0)--++(\e,0);
  \end{scope}}
 \node at (0,.94) {\(\vdots\)};
 \node[align=right,anchor=east] (c) at (-1.95,2.6) {coins,\\ before the run};
 \node[align=right,anchor=east] (g) at (-1.95,1.55) {gradients,\\ during the run};
 \node[align=right,anchor=east,rust] (h) at (-1.95,.5) {clairvoyant,\\ knows \(f\)};
 \draw[-{Stealth},grayblue,thick] (c.east)--(-1.3,2.25);
 \draw[-{Stealth},grayblue,thick] (g.east)--(-1.3,1.55);
 \draw[-{Stealth},rust,thick] (h.east)--(-1.3,.85);
 \node at (-1.2,-.75) {(a) Three selectors, one list};
\end{scope}
\begin{scope}[xshift=3.75cm,x=5.2cm,y=4.0cm,yshift=-4.75cm]
 \fill[rust!10] (0,1.27155)--(1,2)--(1,1.34)--cycle;
 \fill[lake!14] (0,1.27155)--(1,1.34)--(1,1.23)--(0,1.23)--cycle;
 \draw[->,grayblue] (0,1.23)--(1.06,1.23);
 \draw[->,grayblue] (0,1.23)--(0,2.08);
 \draw[thick,rust] (0,1.27155)--(1,2);
 \draw[thick,lake] (0,1.27155)--(1,1.34);
 \draw[thick,lake,densely dashed] (0,1.27155)--(1,1.2775);
 \draw[grayblue] (1,1.23)--++(0,-.02) node[below,black] {\(1\)};
 \draw[grayblue] (0,1.23)--++(0,-.02) node[below,black] {\(0\)};
 \node[left] at (0,1.285) {\(s\)};
 \node[left] at (0,2) {\(2\)};
 \draw[grayblue] (-.012,2)--(.012,2);
 \node[rust,right] at (1.01,2) {\(2\)};
 \node[lake,right] at (1.01,1.395) {\(1.34\) (coins)};
 \node[lake,right] at (1.01,1.297) {\(1.2775\) (gradients)};
 \node[rust] at (.36,1.83) {impossible};
 \node at (.74,1.55) {open};
 \node[anchor=north] at (.5,1.165) {\(\eta\), where \(B=T^{\eta}\)};
 \node[rotate=90] at (-.17,1.66) {exponent of \(1/T\)};
 \node at (.5,.985) {(b) Exponent bought by \(T^\eta\) bits};
\end{scope}
\end{tikzpicture}
\caption{(a) Our lower bound applies to every rule for selecting from a list of \(2^B\) schedules, including a clairvoyant one. Our algorithms use the two weaker selectors. (b) Attainable and impossible exponents for \(\gap\) with \(B=T^\eta\) bits. Every positive \(\eta\) buys a positive gain over \(s\approx1.2716\), and \(\eta=0\) buys none. At \(\eta=1\) the lower bound is \(\Omega(T^{-2})\).}
\label{fig:summary}
\end{figure}

\Cref{fig:summary} illustrates both theorems and \cref{tab:rates} lists the resulting rates. The corollary is sharp about when a gain is possible. The size of the gain is known only up to the gap between the exponents \(p-s\) and \(2-s\) of \(1+B\), and \cref{sec:conclusion} discusses what closing this gap would require.

\begin{table}[t]
\centering\small
\caption{Worst-case objective error \(\gap\) with \(B\) bits of choice. The lower bounds hold even for a clairvoyant selector.}\label{tab:rates}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
bits \(B\) & lower bound & gradients only, \(p=1.2775\) & coins only, \(p=1.34\)\\
\midrule
\(O(1)\) & \(\Omega(T^{-s})\) & \(O(T^{-s})\) & \(O(T^{-s})\)\\
\(\Theta(\log T)\) & \(\Omega(T^{-s}(\log T)^{-(2-s)})\) &
\(O(T^{-s}(\log T)^{-(p-s)})\) & \(O(T^{-s}(\log T)^{-(p-s)})\)\\
\(\Theta(T^\eta)\), \(0<\eta\le1\) & \(\Omega(T^{-s-\eta(2-s)})\) & \(O(T^{-s-\eta(p-s)})\) & \(O(T^{-s-\eta(p-s)})\)\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Comparison with the two algorithms}\label{sec:comparison}
At \(B=T\), \cref{thm:upper} improves the exponents of both algorithms that motivated this work:
\[
 \underbrace{1.34}_{\text{coins, \cref{thm:upper}(b)}}\ >\
 \underbrace{1.2775}_{\text{gradients, \cref{thm:upper}(a)}}\ >\
 \underbrace{\log_3\tfrac{118}{29}=1.27741\ldots}_{\text{coins, \cite{GSW}}}\ >\
 \underbrace{1.275}_{\text{function values, \cite{D}}} .
\]
Grimmer, Shu and Wang \cite[Section 1.1]{GSW} ask whether adaptive methods can match their randomized schedule. For the exponent in their Theorem 1.2 the answer is yes, and gradients suffice. They also report, without a construction, a randomized exponent of at least \(1.32\), and Zhang \cite{Z} certifies \(1.3\). \Cref{thm:upper}(b) builds on the cross-branch inequalities of \cite{Z}. Divilkovskiy \cite[Theorem 5]{D} quantifies a related trade-off: \(K\le T\) function values yield error \(O(T^{-s}K^{-(1.275-s)})\) when a bound on \(\norm{x_0-\opt}\) is known. \Cref{thm:upper}(a) counts binary decisions based on gradients instead, and for this resource \cref{thm:lower} shows that a trade-off is unavoidable.

\subsection{One step, solved exactly}\label{sec:introone}
For \(T=1\) we solve the problem exactly. For the objective error \(\gap\) the deterministic step \(3/2\) is optimal even among random steps (\cref{prop:obj}). For the gradient losses randomization helps. We find the optimal law and determine what it costs to approximate it with finitely many values, with few bits of entropy, or with a fixed number of coins.

\begin{theorem}[One step, summary of \cref{thm:one,thm:entropy,thm:fair}]\label{thm:onesummary}
For \(T=1\) and the loss \(\grad\), the least worst-case expected loss of a random stepsize is \(c_*=0.212073\ldots\), whereas the best deterministic stepsize has worst-case loss \(1/4\). The optimal law is unique in every dimension. It has atoms at \(1\) and at \(b_*=1.857\ldots\) and a density between them that carries mass \(m_*=\tfrac12-c_*\). The least excess over \(c_*\) for \(K\ge1\) values or \(B\ge0\) coins, and the least entropy that achieves excess at most \(\delta\) as \(\delta\downarrow0\), are as follows.
\begin{center}
\small\upshape
\begin{tabular}{@{}llll@{}}
\toprule
dimension & \(K\) arbitrary values & \(B\) fair coins & entropy in bits for excess \(\delta\)\\
\midrule
\(d=1\) & \(\Theta(K^{-2})\)&\(\Theta((1+B)\,4^{-B})\)&\(\tfrac12m_*\log_2(1/\delta)+O(1)\)\\
\(d\ge2\) & \(\Theta(K^{-1})\)&\(\Theta(2^{-B})\)&\(m_*\log_2(1/\delta)+O(1)\)\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

The optimal law itself appears in \cite[footnote 1]{GSW} with its upper bound. We prove that it is optimal and unique, extend it to a family of losses that interpolates between \(\grad\) and \(\distgrad\), and determine the approximation costs. To leading order, entropy is cheaper than \(\log_2K\) by the factor \(m_*<1\), since only the continuous part of the law must be described finely.

\subsection{Further consequences}\label{sec:further}

Our methods also give a minimax theorem that equates clairvoyant selection with oblivious randomization (\cref{thm:duality}), lower bounds for expected decision counts and for entropy that arises from the data (\cref{cor:adaptive}), and upper and lower bounds for strongly convex functions, where the resource is the number of bits per constant-factor reduction of the distance (\cref{thm:strong}). All these guarantees are uniform in the dimension. \Cref{sec:dimension} uses results of Bell \cite{Bell} to show that the threshold for a polynomial gain by oblivious randomization persists as soon as the dimension tends to infinity with \(T\), however slowly.

\section{Technical overview}\label{sec:overview}
We take \(L=1\) and discuss the loss \(\gap\). Constants are suppressed.

\subsection{A clairvoyant is no stronger than a coin}\label{sec:ov-duality}
The first observation explains why clairvoyance and randomness can share a lower bound. Take two instances and place them on orthogonal coordinates, after rescaling each by \((f,x_0,\opt)\mapsto(\gamma^2f(\cdot/\gamma),\gamma x_0,\gamma\opt)\). Gradient descent uses the same scalar step in all coordinates, so any schedule runs on both instances at once, and the loss on the combined instance is a weighted average of the two losses. With a suitable choice of the scales \(\gamma\) the weights are arbitrary.

An adversary therefore gains nothing by randomizing over instances, since a single instance realizes any finite mixture. Knowing this instance is no more useful than knowing the prior. By convex duality, the clairvoyant value of a list equals the value of the best oblivious distribution over that list (\cref{thm:duality}). It thus suffices to prove lower bounds against oblivious laws, and these laws have an entropy.

\subsection{One quadratic that is hard for every stable schedule}\label{sec:ov-lower}
\paragraph{Why the direct approach fails.}
By \cite{JH} each schedule \(h\) on a list of size \(K\) has its own bad instance \(I_h\) with \(\gap(I_h,h)\gtrsim T^{-s}\). Combining the \(K\) instances as above gives one instance that is bad for the whole list, but each \(I_h\) receives weight \(1/K\), so the bound drops to \(T^{-s}/K\). This leaves open that a polynomial-size list gains a polynomial factor. To lose only a power of \(\log K\), we need an instance that is bad for all schedules simultaneously.

\paragraph{Entropy forces stability.}
No instance is bad for all schedules in \(\R^T\). We first exclude the reckless ones. Suppose an oblivious law of entropy \(B\) has expected loss at most \(\epsilon\) on every instance. With probability at least \(1/2\) it draws a schedule whose own probability is at least \(2^{-O(1+B)}\). The worst-case loss of such a schedule is at most \(\epsilon\,2^{O(1+B)}\), because its worst instance contributes to the expected loss in proportion to its probability. Typical schedules may therefore be exponentially worse than the average, but only exponentially in \(q=O(1+B)\). We call them \(e^q\)-stable.

\paragraph{Stable schedules have few effective steps.}
Set \(k=(T/q)^s\). We may assume \(\epsilon\le1/k\), since otherwise the bound already holds. On a \(1/k\)-strongly convex function the squared-distance ratio \(\norm{x_T-\opt}^2/\norm{x_0-\opt}^2\) is at most \(k\gap\), so a stable schedule increases the squared distance by a factor of at most \(e^q\). Append \(O(q)\) silver schedules of length \(O(k^{1/s})\), each of which contracts it by a constant factor. The repaired schedule is contractive, and the counting theorem of \cite{JH} limits how many long steps it contains. The conclusion is that \(\sum_i\min\{(h_i)_+/k,1\}=O(q)\).

On a quadratic with Hessian \(A\), gradient descent multiplies \(x_0-\opt\) by \(P_h(A)\), where \(P_h(z)=\prod_i(1-h_iz)\). If the eigenvalues lie in \([0,1/k]\), then a step \(h_i\le k\) has no more effect than an \(h_i/k\) fraction of a step of length \(k\). The \(T\)-step schedule thus performs no better there than some polynomial of degree \(O(q)\) (\cref{lem:reduce}). This is the step where \(T\) disappears.

\paragraph{One quadratic for all low-degree polynomials.}
The classical tridiagonal quadratic of dimension \(O(q)\), scaled to have norm at most \(1/k\), is hard for every polynomial of degree \(O(q)\) with constant term one, because each additional degree reaches only one more coordinate. Its loss is \(\Omega(1/(kq^2))=\Omega(T^{-s}q^{-(2-s)})\), which is the bound of \cref{thm:lower}. The polynomial depends on \(h\) and the quadratic does not. This order of quantifiers makes the test universal (\cref{thm:common}).

\subsection{Four chances to stop on one trajectory}\label{sec:ov-deterministic}
\paragraph{Mass, credit and price.}
The algorithms are recursive compositions of blocks of steps. A block with steps \(h_0,\ldots,h_{e-1}\) has \emph{mass} \(M=1+\sum h_i\), and it comes with a scalar \emph{credit} \(\cred\) that depends on the trajectory. The credit, defined in \eqref{eq:C}, is the slack in the inequality that certifies \(\gap\le1/M\). If \(\cred\ge0\) then \(\gap\le1/M\). The goal is to accumulate mass with as few gradient evaluations as possible. If \(n\) evaluations always produced mass \(n^{p}\), the rate would be \(T^{-p}\). The silver recursion produces \(n^s\) with \(\cred\ge0\) on every input. Following \cite{D}, we do not insist on a fixed count. We require \(\cred\ge\tau(n-KM^{1/p})\) for a price \(\tau\), so a block may use additional evaluations only when the trajectory supplies the credit to pay for them.

\paragraph{The obstacle without function values.}
In \cite{D} a comparison of function values decides whether to extend a block. With gradients alone, the function differences that enter the credit are not observable. They can be bounded from below by convexity, but each such bound loses a \emph{comparison slack}, the amount by which the convexity inequality fails to be tight, and the losses accumulate over the prefixes at which one might stop.

\paragraph{Four prefixes and one identity.}
Our recursive step runs two children and then up to three small additional ones. It tests whether to stop after the second child and after each of the first two additional ones, and it always stops after the third. There are thus four possible prefixes (\cref{fig:tree}). We exhibit positive weights \(\pi_0,\ldots,\pi_3\), used only in the analysis, for which the weighted average of the four prefix credits telescopes into the credits of the children plus nonnegative terms, by \eqref{eq:balance}. These terms are large enough to pay for the comparison slacks that the gradient-only estimates lose (\cref{lem:branch}). It follows that if the first three tests fail, then the fourth prefix has the required credit. No comparison with an unexecuted trajectory is needed, so the argument applies to a deterministic algorithm.

\subsection{Pay for one branch, average over all of them}\label{sec:ov-random}
A randomized recursion chooses a random root-to-leaf path in a tree whose nodes are child blocks. Only the \emph{average} credit must be nonnegative, and the analysis may compare endpoints of blocks on different branches, although no execution visits both. This cross-branch principle is used in \cite{GSW}, and we use it in the block form of \cite{Z}. It is the advantage that randomness has over adaptivity in our analysis.

A budget of \(B\) coins is a constraint on every execution and not on the average one. We therefore design trees in which each path separately satisfies the cost inequality \(\sum_i m_i^{1/p}\le1\) for its relative masses \(m_i\), and in which all branching probabilities are multiples of \(1/128\). Seven coins select a path, and every execution meets the evaluation budget and the coin budget without conditioning or rejection. We give two such trees, with 17 and 25 nodes and exponents \(4/3\) and \(1.34\). Their credit inequalities are certified by explicit rational multipliers (\cref{lem:fan}).

\subsection{The geometry of one step}\label{sec:ov-one}
For one step, averaging a one-parameter family of scalar instances shows that \(c_*\) is optimal in every dimension. In the plane a single instance suffices. On it \emph{every} step in the support \([1,b_*]\) of the optimal law gives exactly the loss \(c_*\), and every other step gives more (\cref{fig:plane}). Its objective is half the squared distance to a convex set minus a linear function, and part of the boundary of the set is a prescribed curve. This instance cannot distinguish between two laws on \([1,b_*]\).

To see the shape of the optimal law we perturb the curve. In dimension two or more, one may perturb it by any small Lipschitz function, and a nearly optimal law must integrate all these perturbations almost correctly. On the line our tests require a bounded second derivative, and a matching construction shows that this loss is real. This difference of one derivative is the difference between \(K^{-1}\) and \(K^{-2}\) in \cref{thm:onesummary}.

\subsection{Organization}\label{sec:organization}
\Cref{sec:model} fixes the model. \Cref{sec:duality} proves the minimax identity and \cref{sec:lower} the lower bound, \cref{thm:lower}. \Cref{sec:feedback,sec:random} prove the two parts of \cref{thm:upper}. \Cref{sec:strong} treats strongly convex functions. \Cref{sec:one,sec:support,sec:fair} contain the one-step results. We discuss related work in \cref{sec:related} and open questions in \cref{sec:conclusion}. The appendices contain one deferred proof, the rational certificates, the rounding construction for fair coins, the results for prescribed dimension, a description of the verification code, and the code itself.

\section{Model and notation}\label{sec:model}
\paragraph{Instances and losses.}
Instances, schedules and the losses \(\gap,\grad,\distgrad\) are as in \cref{sec:results}. We write \(R=\norm{x_0-\opt}\) and \(\Delta_0=f(x_0)-\val\), and we omit instances for which a denominator in \eqref{eq:loss} vanishes, since these start at a minimizer. The symbol \(\loss(I,h)\) stands for any one of the three losses. We put \(r=1\) for \(\gap\) and \(\grad\), and \(r=2\) for \(\distgrad\), so that all three losses scale like the \(r\)th power of a rate. Replacing \(f\) by \(f/L\) normalizes \(L=1\), and we do so whenever convenient. The horizon \(T\) and the constant \(L\) are known to the algorithm.

\paragraph{Algorithms and risk.}
A \emph{policy} selects \(h_i\) from the oracle outputs up to and including \(x_i\), and possibly from internal randomness. The direction of the step is always the current gradient. The \emph{risk} of a policy is the supremum over instances of its expected loss, where the instance is fixed before any random choice is made. For an oblivious law \(\pi\) on schedules we write \(\risk(\pi)=\sup_I\E_{h\sim\pi}\loss(I,h)\). A run shorter than \(T\) can be padded by zero steps.

\begin{definition}[Bits of choice]\label[definition]{def:bits}
A \emph{menu} is a set \(\calH\) of schedules fixed before the instance is seen, and a \emph{\(B\)-bit menu} is a menu of size at most \(2^B\). Its entries are arbitrary real vectors.
\end{definition}

A policy that makes at most \(B\) binary decisions, and whose steps are determined by the decision history, selects from a \(B\)-bit menu. The definition counts only the information that determines the schedule. It does not restrict the precision of the gradients or the memory used to reach a decision. Conversely, a bound on the number of real-valued oracle replies does not by itself bound the size of the menu.

\paragraph{Conventions.}
We write \(\log\) for the natural logarithm, \(H_2\) for Shannon entropy in bits, \(x_+=\max\{x,0\}\) and \(\log_+x=\max\{0,\log x\}\). The letters \(c>0\) and \(C<\infty\) denote absolute constants that may change from one occurrence to the next, and \(\lesssim,\gtrsim,\asymp\) hide such constants. In this notation \cref{thm:lower,thm:upper} state that, for \(0\le B\le T\), the least risk is between \((T^s(1+B)^{2-s})^{-r}\) and \((T^s(1+B)^{p-s})^{-r}\) up to constant factors.

\section{Hindsight equals randomization}\label{sec:duality}
This section shows that a clairvoyant selector is exactly as strong as the best oblivious mixture. The reason is that a common scalar step acts on an orthogonal sum of instances as it acts on each summand. One instance can therefore encode any finite prior. The rest of the proof is convex separation, together with a compactness argument that handles unbounded sets of schedules.

We regard a schedule of length \(T\) as a point of \(\R^T\) and write \(\Law(\calH)\) for the Borel probability measures supported on a nonempty closed set \(\calH\subseteq\R^T\).

\begin{theorem}[Hindsight equals randomization]\label{thm:duality}
For each loss in \eqref{eq:loss} and every nonempty closed \(\calH\subseteq\R^T\),
\begin{equation}\label{eq:minimax}
 \sup_I\,\inf_{h\in\calH}\loss(I,h)
 =
 \min_{\pi\in\Law(\calH)}\,\sup_I\int\loss(I,h)\,\dd\pi(h).
\end{equation}
Both sides equal the minimax risk of randomized adaptive policies whose realized schedules belong to \(\calH\). The result also holds for the squared-distance ratio
\(\scd=\norm{x_T-\opt}^2/R^2\) on the class of \(L/\kappa\)-strongly convex objectives, for fixed \(\kappa>1\).
\end{theorem}

\begin{proof}
Normalize \(L=1\), and let \(V\) denote the left side of \eqref{eq:minimax}. The right side is at least \(V\), because an average over \(\calH\) is at least the infimum over \(\calH\). We prove the converse in three steps.

\paragraph{Step 1: one instance encodes a finite prior.}
Let \(I_1,\ldots,I_n\) be instances and let \(w_1,\ldots,w_n\) be positive weights with sum one. Let \(d_j\) be the denominator of the chosen loss on \(I_j\) and set \(\gamma_j=\sqrt{w_j/d_j}\). On the orthogonal sum of the underlying spaces define
\[
 f(x)=\sum_j\gamma_j^2 f_j(x^{(j)}/\gamma_j),\qquad
 x_0=(\gamma_j x_{0,j})_j,\qquad \opt=(\gamma_j x_{\star,j})_j.
\]
This rescaling preserves smoothness and, when applicable, strong convexity. A common schedule produces on the \(j\)th summand exactly the scaled trajectory of \(I_j\). The numerator and the denominator of the loss both add over the summands, with factors \(\gamma_j^2\). The combined instance therefore has the loss \(\sum_j w_j\loss(I_j,\cdot)\), and
\begin{equation}\label{eq:prior}
 \inf_{h\in\calH}\sum_j w_j\loss(I_j,h)\le V .
\end{equation}

\paragraph{Step 2: finitely many instances.}
The value \(V\) is finite. Indeed, a fixed schedule increases distances and gradient norms by a factor of at most \(\prod_i(1+|h_i|)\), and smoothness bounds the initial squared gradient by \(2\Delta_0\). Fix \(\epsilon>0\) and instances \(I_1,\ldots,I_n\). We claim that some finitely supported law on \(\calH\) has expected loss at most \(V+\epsilon\) on each of them. Otherwise the convex hull of the response vectors \((\loss(I_j,h))_{j\le n}\), \(h\in\calH\), is disjoint from the open set \((-\infty,V+\epsilon)^n\). A separating normal vector is then nonnegative, and after normalization it is a probability vector \(w\) with \(\sum_jw_j\loss(I_j,h)\ge V+\epsilon\) for all \(h\in\calH\). This contradicts \eqref{eq:prior}, which extends to weights that vanish by dropping the corresponding instances.

\paragraph{Step 3: all instances at once.}
We add one test instance \(I_0\) to every finite collection, chosen to make its loss coercive in \(h\). Let \(I_0\) be a positive diagonal quadratic with \(T+1\) distinct eigenvalues in \([1/2,1]\), or in \([1/\kappa,1]\) in the strongly convex case, and with all starting coordinates nonzero. Its loss is a positive weighted sum of the squares of the values of the \emph{residual polynomial}
\begin{equation}\label{eq:poly}
 P_h(z)=\prod_{i=0}^{T-1}(1-h_i z)
\end{equation}
at these eigenvalues. A bound on this loss bounds all coefficients of \(P_h\), by interpolation at \(T+1\) points. Writing \(P_h=1+c_1z+c_2z^2+\cdots\), with \(c_2=0\) for \(T=1\), we have \(\sum_i h_i^2=c_1^2-2c_2\). Hence the loss on \(I_0\) has compact sublevel sets in \(\calH\).

The laws on \(\calH\) whose expected loss on \(I_0\) is at most \(V+1\) form a tight and weakly closed family, which is weakly compact by Prokhorov's theorem \cite{Billingsley}. On each instance the loss is continuous and nonnegative in \(h\), so its expectation is lower semicontinuous under weak convergence. The constraints that the expected loss on \(I\) is at most \(V+1/m\), for all instances \(I\) and all integers \(m\ge1\), are therefore closed, and by Step 2 they have the finite intersection property inside the compact family. A law in their intersection has risk at most \(V\). This proves \eqref{eq:minimax} and shows that the minimum is attained.

It remains to place adaptive policies between the two sides. On each instance every realization of a policy has loss at least the infimum over \(\calH\), so the risk of a policy is at least \(V\). Conversely, a policy may draw its schedule from the minimizing law in advance.
\end{proof}

The class of instances in \cref{thm:duality} must contain all finite orthogonal sums, and in this sense the theorem is a statement about guarantees that are uniform in the dimension. It does not assert that a deterministic policy, which must act before it has seen the whole function, attains the common value. For one step it does not: the two values are \(1/4\) and \(0.2120\ldots\) for \(\grad\) by \cref{thm:one}.

\section{One quadratic for all stable schedules}\label{sec:lower}
We now prove \cref{thm:lower}. Write \(W(h)=\sup_I\loss(I,h)\) for the worst-case loss of a single schedule. As a supremum of continuous functions, \(W\) is lower semicontinuous. The theorem below supplies one quadratic that is hard for all schedules with \(W(h)\) below an exponentially relaxed threshold.

\begin{theorem}[Common test]\label{thm:common}
Fix \(1\le q\le T\) and let \(k=2(T/q)^s\). For each loss there exists a quadratic instance \(I_q\) of dimension \(O(q)\), with Hessian norm at most \(L/k\), such that simultaneously for every schedule \(h\in\R^T\),
\begin{equation}\label{eq:common}
 W(h)\le e^q/k^r \quad\Longrightarrow\quad
 \loss(I_q,h)\ge c(kq^2)^{-r}.
\end{equation}
\end{theorem}

The proof has two parts. \Cref{lem:reduce} shows that on the spectral interval \([0,1/k]\) the residual polynomial of a stable schedule is at least as large as some normalized polynomial of degree \(O(q)\). \Cref{lem:chain} constructs a quadratic that is hard for all such polynomials.

\subsection{Stable schedules act like low-degree polynomials}\label{sec:reduce}
The external ingredient is the following counting theorem, which is valid for signed steps.

\begin{lemma}[Jeong and Hong {\cite[Theorem 2.2]{JH}}]\label[lemma]{lem:JH}
If a fixed schedule of length \(n\) has supremum squared-distance ratio strictly less than one over the class of \(1\)-smooth, \(1/k\)-strongly convex functions in all finite dimensions, then
\[
 \#\{i:h_i\ge A\}\le C n A^{-1/s},\qquad 0<A\le k .
\]
\end{lemma}

\begin{lemma}[Repair and degree reduction]\label[lemma]{lem:reduce}
Suppose \(k\ge2\), \(q\ge1\), and a schedule \(h\) of length \(T\) has squared-distance ratio at most \(e^q\) over the class in \cref{lem:JH}. Then there is a real polynomial \(Q\) with \(Q(0)=1\) such that
\begin{equation}\label{eq:reduce}
 \deg Q\le C(T k^{-1/s}+q),\qquad |P_h(z)|\ge|Q(z)|\quad(0\le z\le 1/k).
\end{equation}
The same conclusion holds if \(W(h)\le e^q/k^r\) for any loss in \eqref{eq:loss}.
\end{lemma}
\begin{proof}
We first derive the distance bound from the bound on \(W\), then repair the schedule so that \cref{lem:JH} applies, and finally merge its short steps. Throughout, a \emph{silver block} is a fixed schedule with \(\gap\le 1/M\) and length \(O(M^{1/s})\), which exists for every \(M\ge1\). One can take the next mass of the form \((1+\sqrt2)^j\), by \cite{AP} or by \eqref{eq:split} below.

\paragraph{From loss to distance.}
Suppose \(W(h)\le e^q/k^r\), and consider a \(1/k\)-strongly convex function. For \(\gap\), strong convexity gives \(\scd\le k\,\gap\le e^q\). For \(\distgrad\), strong monotonicity of the gradient gives \(\scd\le k^2\distgrad\le e^q\). For \(\grad\), prepend to \(h\) a silver block of mass at least \(k\). It ensures that the gap at the start of \(h\) is at most \(R^2/(2k)\), where \(R\) is the original distance. The final squared gradient is then at most \(e^q R^2/k^2\), and strong monotonicity again bounds the squared-distance ratio by \(e^q\). If the prepended block reaches a minimizer, the bound is trivial.

\paragraph{Repair.}
Under \(1/k\)-strong convexity, a silver block of mass \(M\ge4k\) contracts the squared distance by a factor of at most \(1/4\). Append \(\ce{q}+1\) such blocks to the schedule. The new schedule is fixed, has length \(n\le T+Cq k^{1/s}\), and has uniform ratio at most \(e^q 4^{-\ce q-1}<1\). \Cref{lem:JH} applies to it, and its step counts dominate those of \(h\). Integrating the count over \(A\) and using \(s>1\) yields
\[
 \sum_{i=0}^{T-1}\min\{(h_i)_+/k,1\}
 =\frac1k\int_0^k\#\{i:h_i\ge A\}\,\dd A
 \le C n k^{-1/s}\le C(Tk^{-1/s}+q).
\]

\paragraph{Merging short steps.}
We use the polynomial comparison from the proof of \cite[Lemma 9]{Bell}. Set \(d_0=\ce{\sum_{0<h_i<k} h_i/k}\) and
\[
 Q(z)=(1-kz)^{d_0}\prod_{h_i\ge k}(1-h_i z).
\]
The degree of \(Q\) is at most one plus the sum just bounded. Let \(0\le z<1/k\). A negative step contributes to \(P_h\) a factor of at least one. For \(0<h_i<k\), concavity of the logarithm gives \(1-h_i z\ge(1-kz)^{h_i/k}\), and the exponents \(h_i/k\) add up to at most \(d_0\). The factors with \(h_i\ge k\) occur in both polynomials. Hence \(|P_h(z)|\ge|Q(z)|\), and the case \(z=1/k\) follows by continuity.
\end{proof}

\subsection{A quadratic for all low-degree polynomials}\label{sec:chain}
\begin{lemma}[A common polynomial test]\label[lemma]{lem:chain}
Let \(D\ge1\) be an integer and let \(k\ge1\). For each loss there is a quadratic instance \(I\) of dimension \(D+1\) and Hessian norm at most \(1/k\) with the following property. If the residual polynomial of \(h\) dominates in modulus, on \([0,1/k]\), some polynomial \(Q\) of degree at most \(D\) with \(Q(0)=1\), then
\[
 \loss(I,h)\ge \big(4k(D+1)^2\big)^{-r}.
\]
The instance does not depend on \(h\) or \(Q\).
\end{lemma}
\begin{proof}
Put \(d=D+1\) and \(v=\mathbf 1_d\), and define a positive definite tridiagonal matrix \(A\) by
\[
 z^\top A z=\frac{1}{4k}\left(z_1^2+\sum_{j=2}^d (z_j-z_{j-1})^2\right).
\]
Its eigenvalues lie between \(1/(4kd^2)\) and \(1/k\). The lower bound follows by telescoping and the Cauchy--Schwarz inequality, and the upper bound from \((a-b)^2\le2a^2+2b^2\).

The vector \(Av\) equals \(e_1/(4k)\), so each \(A^jv\) with \(1\le j\le D\) vanishes beyond coordinate \(j\). Consequently \(z=Q(A)v\) has last coordinate \(z_d=1\), for every admissible \(Q\). Telescoping from \(0\) to \(z_d\) gives \(z^\top A z\ge1/(4kd)\).

For \(\gap\), take \(f(x)=x^\top A x/2\) and start at \(v\). Comparing \(P_h\) and \(Q\) on the spectrum of \(A\) gives
\[
 \gap=\frac{v^\top P_h(A)^2 A v}{d}
 \ge\frac{v^\top Q(A)^2 A v}{d}\ge\frac1{4kd^2}.
\]
On the same instance \(\distgrad\) is at least \(\lambda_{\min}(A)\,\gap\), which is at least \((4kd^2)^{-2}\). For \(\grad\), start instead at \(A^{-1/2}v\). The denominator of the loss is then \(d\), its numerator is \(v^\top P_h(A)^2 A v\), and the same bound applies.
\end{proof}

\begin{proof}[Proof of \cref{thm:common}]
With \(k=2(T/q)^s\) we have \(Tk^{-1/s}\le q\), and \cref{lem:reduce} gives a polynomial of degree at most \(Cq\). Apply \cref{lem:chain} with \(D=\ce{Cq}\), and restore \(L\) by multiplying the objective by \(L\).
\end{proof}

\subsection{From stable schedules to bits}\label{sec:bits}
We now integrate the common test over an oblivious law \(\pi\). By \eqref{eq:common} and Markov's inequality on the single instance \(I_q\),
\begin{equation}\label{eq:tail}
 \PP_\pi\!\left\{W(h)\le\frac{e^q}{[2(T/q)^s]^r}\right\}
 \le C\,\risk(\pi)\big(T^s q^{2-s}\big)^r,\qquad 1\le q\le T .
\end{equation}
A law with small risk thus rarely draws a stable schedule, whereas a law with small entropy usually does. The conflict between the two proves the lower bound.

\begin{proof}[Proof of \cref{thm:lower}]
Let \(\pi\) be a discrete law with \(H_2(\pi)\le B\), and let \(q=4(1+B)\). If \(q>T\), then \cref{lem:chain} with \(D=T\), \(k=1\) and \(Q=P_h\) gives \(\risk(\pi)\ge cT^{-2r}\), and this suffices since \(1+B\ge T/4\).

Let \(q\le T\) and \(k=2(T/q)^s\). If \(\risk(\pi)>k^{-r}\), the claim holds because \(k\lesssim T^s(1+B)^{2-s}\). Assume \(\risk(\pi)\le k^{-r}\). By Markov's inequality for \(-\log\pi(h)\), with probability at least \(1/2\) the drawn schedule has \(\pi(h)\ge e^{-q/2}\). Since losses are nonnegative, every such schedule satisfies
\[
 W(h)\le \risk(\pi)/\pi(h)\le e^{q}/k^r .
\]
The left side of \eqref{eq:tail} is therefore at least \(1/2\), and so \(\risk(\pi)\ge c(T^sq^{2-s})^{-r}\). This proves the bound for oblivious laws. A law on a \(B\)-bit menu has entropy at most \(B\), and \cref{thm:duality} transfers the bound to hindsight selection.
\end{proof}

\paragraph{The dimension of the hard instance.}
For a finite menu the hard instance can be written down directly, in dimension \(O(|\calH|(T+1))\). For \(q=4(1+B)\le T\), assign half of the weight in the orthogonal sum of \cref{sec:duality} to \(I_q\). Divide the other half equally among the schedules that violate the premise of \eqref{eq:common}, using one witnessing instance for each. If there are none, use \(I_q\) alone. Every violating schedule incurs more than \(e^q/(2^{B+1}k^r)\) from its own witness, and every other schedule incurs the common lower bound up to a factor of two. Each witness can be restricted to the affine span of the initial displacement and the gradients at the \(T+1\) points of its trajectory. The same argument covers a menu that depends on the dimension, by fixing a sufficiently large dimension first and leaving unused coordinates at zero.

\paragraph{Fast oblivious laws are unstable.}
The tail bound \eqref{eq:tail} has a consequence that does not mention entropy. If \(\risk(\pi_T)=O(T^{-r(s+\delta)})\) for some \(\delta>0\), then for every \(0<\gamma<\delta/(2-s)\),
\[
 \PP_{\pi_T}\{W(h)>\exp(T^\gamma)\}\ \longrightarrow\ 1\qquad(T\to\infty).
\]
To see this, take \(q=2T^\gamma\) in \eqref{eq:tail}, where \(\delta\le2-s\) may be assumed by \cref{lem:chain} with \(D=T\) and \(k=1\). An oblivious method with a polynomial gain must almost always draw a schedule that is stretched-exponentially bad on some instance. That instance depends on the schedule, and the method is protected only because the adversary commits before the coins are tossed.

\subsection{Other ways to count bits}\label{sec:information}
\paragraph{Adaptive policies and expected budgets.}
For an adaptive policy, the entropy of the schedule on one fixed instance ignores the influence of the data. A deterministic policy, for example, has entropy zero on every instance. The following notion counts both sources of choice. For each finitely supported prior on instances, form the marginal law of the realized schedule, including any internal randomization. The \emph{cost} of the policy is the supremum of the entropy of this law over all such priors, where a law that is not purely atomic has infinite entropy. For an oblivious law the cost is its Shannon entropy. For a deterministic rule with finite range it is the logarithm to base two of the size of the range.

\begin{corollary}[Variable budgets]\label[corollary]{cor:adaptive}
Let \(0\le B\le T\). The lower bound of \cref{thm:lower} applies to the risk of every randomized adaptive policy of cost at most \(B\). It also applies if, on every instance, the expected number of binary decisions is at most \(B\) and the resulting leaf of the decision tree determines the schedule.
\end{corollary}
\begin{proof}
Let \(P_I\) denote the law of the schedule on instance \(I\). We claim that a single menu of \(2^{O(1+B)}\) schedules carries mass at least \(1/2\) under every \(P_I\). Given the claim, the expected loss on each instance is at least half the best loss on this menu, and \cref{thm:lower} applies, with the bound of order \(T^{-2r}\) from \cref{lem:chain} covering the case in which the menu has more than \(2^T\) elements.

We build the menu greedily, starting from the empty set. While there is an instance \(I\) for which more than half of the mass of \(P_I\) lies outside the menu, pick one. By Markov's inequality for the self-information, at least \(7/8\) of the mass of \(P_I\) lies on at most \(2^{8(1+B)}\) atoms. Append to the menu those of these atoms that are new. Each appended set is disjoint from the preceding ones and carries at least \(3/8\) of the mass of its own law.

Suppose this step occurs \(n\) times, and draw one of the \(n\) chosen instances uniformly at random. Given the schedule, guess the index of the appended set that contains it. The guess is correct with probability at least \(3/8\). Describing first whether the guess is correct, and then the index if it is not, shows that the conditional entropy of the index is at most \(1+(5/8)\log_2 n\). The marginal entropy of the schedule is therefore at least \((3/8)\log_2 n-1\). It is also at most \(B\), so \(n\le2^{8(1+B)/3}\), which proves the claim.

For the statement about expected decisions, take all leaves at depth at most \(\fl{2(B+1)}\). By Markov's inequality they carry at least half of the mass on every instance, and there are at most \(2^{2(B+1)}\) of them.
\end{proof}

\paragraph{Approaching the optimal constant.}
The thresholds in \cref{cor:threshold} concern the exponent. A second use of the minimax identity bounds the number of coins that suffice to approach the best possible risk at a given horizon, without assuming any recursive structure.

\begin{proposition}[Coins for a nearly optimal law]\label[proposition]{prop:approx}
Let \(V_T\) be the value in \cref{thm:duality} for the set of all real schedules, or for the set of all nonnegative schedules. For \(0<\eta<1/2\), an oblivious law that uses \(O(T^2+T\log(1/\eta))\) fair coins has risk at most \((1+\eta)V_T\).
\end{proposition}

The proof, in \cref{sec:approxproof}, shows that a minimizing law cannot use steps that are more than exponentially long, and then rounds steps and probabilities. It is an existence proof. It does not find the minimizing law or an efficient way to store the resulting menu.

\section{A deterministic algorithm that sees only gradients}\label{sec:feedback}
This section proves \cref{thm:upper}(a). The algorithm composes blocks of steps recursively, in the framework of \cite{Comp}. From \cite{D} we take the signed quantity that we call credit and the idea of a price per gradient evaluation. Two ingredients are new. First, a child block may return slightly less mass than its parent requests, in which case the parent pays only for the mass delivered and adapts the rest of its plan. Second, a parent may stop at any of four points of one trajectory, and a weighted identity among these four prefixes compensates for the function differences that the algorithm cannot observe.

\subsection{Blocks, mass and credit}\label{sec:blocks}
Set \(L=1\) and write \(f_i=f(x_i)\), \(g_i=\nabla f(x_i)\), \(G_i=\norm{g_i}^2\). It is convenient to attach to each query the \emph{shifted pair}
\[
 y_i=x_i-g_i,\qquad \fs_i=f(x_i)-G_i/2 .
\]
Smooth convex interpolation \cite{THG} takes a simple form in these variables:
\begin{equation}\label{eq:support}
 w\ge \fs_i+\ip{g_i}{v-y_i}
 \quad\text{for }(v,w)=(y_j,\fs_j)\text{ or }(\opt,\val).
\end{equation}
To verify it, apply the unit descent bound to \(f-\ip{g_i}{\cdot}\) at \(x_j\) and use that \(x_i\) minimizes this function. The proof does not require \(x_i\) and \(x_j\) to lie on the same trajectory, and \cref{sec:random} exploits this.

\begin{definition}[Block]\label[definition]{def:block}
A \emph{block} is a run of gradient descent that starts at \(X=x_0\), in local indices, and consists of \(e+1\) observations and \(e\) internal steps \(h_0,\ldots,h_{e-1}\ge0\). Its \emph{mass} is \(M=1+\sum_{i<e}h_i\), and its \emph{credit} is
\begin{equation}\label{eq:C}
 \cred=\sum_{i<e}h_i\big[2(f_i-f_e)+(1-h_i)G_i\big]-M(M-1)G_e .
\end{equation}
\end{definition}

The additional unit of mass accounts for the move from \(x_e\) to \(y_e\), which is used only in the analysis. The credit involves function values, and our algorithm never evaluates it. Its role is explained by the inequality
\begin{equation}\label{eq:block}
 \cred+\norm{y_e-v}^2+2M(\fs_e-w)+M^2G_e\ \le\ \norm{X-v}^2,
\end{equation}
which holds for every pair \((v,w)\) in \eqref{eq:support}. Indeed, expanding successive squared distances shows that the right side minus the left side is twice the sum of the slacks of \eqref{eq:support}, with weight \(h_i\) for \(i<e\) and weight one for \(i=e\). If \(\cred\ge0\), then \eqref{eq:block} at \((\opt,\val)\) gives \(\gap\le1/M\). A block with nonnegative credit and large mass is therefore a good schedule.

\paragraph{Joining two blocks.}
Join blocks \(A\) and \(B\) of masses \(a\) and \(b\) by a step \(1+u\) at the endpoint of \(A\), with \emph{excess} \(u\ge0\). Block \(B\) then starts at \(y_A-u g_A\), the total mass is \(d=a+u+b\), and the observation counts add. Let \(\Delta=\fs_A-\fs_B\), \(P=\ip{g_A}{y_A-y_B}\) and \(S=P-\Delta\ge0\), where the subscripts refer to the endpoints of the blocks. Two facts are used repeatedly:
\begin{align}
 \cred_{AB}&=\cred_A+\cred_B+2(a+u)\Delta+(a^2-u^2)G_A-(d^2-b^2)G_B,\label{eq:join}\\
 R_{AB}&\eqdef(b-u)\Delta+u^2G_A-b^2G_B-\cred_B\ \ge\ u S.\label{eq:R}
\end{align}
For \eqref{eq:join}, change the reference value of \(A\) from \(f_A\) to \(f_B\) and add the connector. Besides the two old terminal terms and the new one, this contributes \(2(a+u)(f_A-f_B)-u(1+u)G_A\), and substituting \(f_i=\fs_i+G_i/2\) gives the formula. For \eqref{eq:R}, average \eqref{eq:block} for \(B\) at the two shifted pairs of the endpoints of \(A\) and \(B\). This gives \(\cred_B\le u^2G_A-b^2G_B+b\Delta-uP\). More precisely, \(R_{AB}\) equals \(uS\) plus the average of the two nonnegative slacks in \eqref{eq:block}. We need this stronger form below.

\paragraph{The silver recursion.}
A useful split of a mass \(M\) takes \(a=\frac{1-x}{1+x}M\), \(b=xM\) and \(u=ax\) for some \(0<x<1\). Substitution yields
\begin{equation}\label{eq:split}
 \cred_{AB}=\cred_A+x^{-2}\cred_B+(x^{-2}-1)R_{AB},
\end{equation}
so nonnegative child credits give nonnegative parent credit. For \(x=\sqrt2-1\) the children have equal mass. Starting from single observations, \(k\) levels of this \emph{equal split} give \(2^k\) observations, mass \((1+\sqrt2)^k\) and \(\cred\ge0\). By \eqref{eq:block} this proves the silver estimate that was used in \cref{lem:reduce}.

\subsection{A recursive step with four possible endpoints}\label{sec:flexible}
To improve on the silver recursion, we let the number of observations depend on the trajectory and require the credit to pay for it. Fix
\begin{equation}\label{eq:parameters}
 p=511/400,\qquad \nu=1/p,\qquad K_0=4,\qquad \zeta=151/150 .
\end{equation}
Fix also a dyadic integer \(N=2^k\). A block of requested mass \(M=N^s m\) has \emph{coarse mass} \(m\ge1\), and we count observations in units of \(N\), so a count \(n\) stands for \(Nn\) gradient evaluations. The algorithm consists of two mutually recursive routines. Both take a coarse mass \(m\) and a price \(\tau>0\), and they give the following guarantees.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
call & returned mass & guarantee\\
\midrule
\(\mathsf V(m,\tau)\) (variable mass) & \(rM\) with \(93/100\le r\le1\) &
 \(\cred\ge\tau[n-K_0(rm)^\nu]\)\\
\(\mathsf E(m,\tau)\) (exact mass) & \(M\) &
 \(\cred\ge\tau[n-K_0\zeta m^\nu]\)\\
\bottomrule
\end{tabular}
\end{center}
A routine may exceed its nominal count \(K_0m^\nu\), but only on trajectories that supply credit \(\tau\) for each additional unit. The exact routine is needed for the final output and for the optional continuations, and it costs slightly more, by the factor \(\zeta\). The price enters the decisions but not the steps: once the binary outcomes are specified, the steps are determined.

\paragraph{Base case.}
For \(1\le m<210\) both routines return the full mass. Apply the equal split \(k\) times to produce \(N\) blocks of mass \(m\). Each of them uses \(\ce m\) observations, with equal steps \(h=(m-1)/(\ce m-1)\le1\) for \(m>1\) and no internal steps for \(m=1\). Such a block has \(\cred\ge0\). Indeed, cocoercivity shows that the gradient norms do not increase, and interpolation gives
\[
 f_i-f_{i+1}\ge \tfrac h2(G_i+G_{i+1})\ge h G_e ,
\]
where the first inequality omits the nonnegative term \((1-h)\norm{g_i-g_{i+1}}^2/2\). Insert this in \eqref{eq:C} and use \(\sum_{i<e}h[2(e-i)h+1-h]=m(m-1)\). By \eqref{eq:split} the whole block has nonnegative credit. Its count is \(\ce m\le4m^\nu\), which follows from \((j+1)^{511}\le4^{511}j^{400}\) for \(1\le j\le209\).

\paragraph{The first two children.}
For \(m\ge210\) we measure masses and excesses in units of the requested mass \(M\), and replace \(\fs_i,G_i,P\) by \(M\fs_i,M^2G_i,MP\). Credits, \(R\) and all positions remain unscaled. Then \eqref{eq:join} and \eqref{eq:R} keep their form, and a connector of excess \(u\) is the actual step \(1+uM\). Both routines first run \(A=\mathsf V(21m/47,\tau)\). Its returned relative mass \(a\) determines the rest of the split,
\[
 x=(1-a)/(1+a),\qquad u=ax,\qquad \lambda=x^{-2}-1,
\]
so that \(a+u=1-x\). After a connector of excess \(u\), the exact routine completes the split with \(\mathsf E(xm,\tau x^2)\) and returns. The variable routine instead runs
\[
 B_0=\mathsf V\big((100x-7)m/93,\tau x^2\big).
\]
Let \(b\) be the relative mass that \(B_0\) returns. The current mass is \(d_0=1-\delta\) with shortfall \(\delta=x-b\). From \(.93\cdot21/47\le a\le21/47\) and \(x-.07\le b\le(100x-7)/93\) we obtain, reading decimals as exact rationals,
\begin{equation}\label{eq:range}
 .382\le x\le .413,\qquad .044\le7(1-x)/93\le\delta\le .070 .
\end{equation}

\paragraph{Three optional continuations.}
The shortfall can be filled in three stages by blocks \(B_1,B_2,B_3\). Each is an exact call preceded by a connector. The cumulative mass through \(B_i\) is \(d_i=1-r_i\delta\), with
\begin{equation}\label{eq:fills}
 \begin{aligned}
 (r_0,r_1,r_2,r_3)&=(1,2/5,3/20,0),&
 (c_1,c_2,c_3)&=(2/3,2/3,3/4),\\
 l_i&=c_i(d_i-d_{i-1}),&
 v_i&=(1-c_i)(d_i-d_{i-1}).
 \end{aligned}
\end{equation}
Thus \(B_i\) has mass \(l_i=q_i\delta\) with \((q_1,q_2,q_3)=(2/5,1/6,9/80)\), and the connector just before it has excess \(v_i\). We also put \(l_0=b\), \(v_0=u\) and \(d_{-1}=a\), and we identify the index \(-1\) with \(A\). Every child input is between \(1\) and \(m/2\), since even the smallest one satisfies \(l_3m\ge (9/80)\cdot.044\cdot210>1\). The routine tests whether to stop after each of \(B_0,B_1,B_2\), and it always stops after \(B_3\). \Cref{fig:tree} shows the four endpoints, and \cref{alg:main} states the routines in full.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=11.8cm,y=1cm,font=\small]
\draw[grayblue,thin] (0,0)--(1,0);
\draw[line width=5pt,lake] (0,0)--(.42857,0);
\draw[line width=5pt,ink] (.6,0)--(.94,0);
\draw[line width=5pt,rust] (.952,0)--(.976,0) (.981,0)--(.991,0) (.99325,0)--(1,0);
\node[above=2pt] at (.2143,0) {\(A\)};
\node[above=2pt] at (.515,0) {\(u\)};
\node[above=2pt] at (.77,0) {\(B_0\)};
\draw[thin,grayblue,dashed] (.94,-.09)--(.26,-1.0) (1,-.09)--(1,-1.0);
\draw[thin,grayblue] (.26,-1.08)--(1,-1.08);
\draw[line width=5pt,rust] (.408,-1.08)--(.704,-1.08) (.765667,-1.08)--(.889,-1.08) (.91675,-1.08)--(1,-1.08);
\foreach \t/\n in {.26/0,.704/1,.889/2,1/3}{
 \draw[ink] (\t,-.95)--(\t,-1.21);
 \node[below] at (\t,-1.19) {\(d_{\n}\)};
}
\node[left] at (.245,-1.08) {shortfall \(\delta\)};
\foreach \t/\n in {.556/1,.827/2,.958/3}{\node[above=3pt,fill=white,inner sep=1pt] at (\t,-1.075) {\(B_{\n}\)};}
\end{tikzpicture}
\caption{One trajectory with four possible endpoints, for \(a=3/7\) and \(\delta=.06\). The upper line shows the requested mass and the lower line magnifies its last \(6\%\). Thin gaps are connector excesses. At each of \(d_0,d_1,d_2\) a single binary test decides whether to continue.}\label{fig:tree}
\end{figure}

\begin{algorithm}[htb]
\caption{The routines \(\mathsf E(m,\tau)\) and \(\mathsf V(m,\tau)\) at fixed \(N\).}\label{alg:main}
\small\noindent The initial gradient is available on entry. Each connector advances the iterate and evaluates the next gradient. A call returns its coarse mass and its count in units of \(N\) observations, including the first and last gradients.
\begin{enumerate}[label=\arabic*.,leftmargin=1.8em,itemsep=1.5pt]
\item If \(m<210\), execute the base block and return \((m,\ce m)\).
\item Set \(M=N^s m\). Run \(\mathsf V(21m/47,\tau)\), obtaining \((am,n_A)\). Save \(g_A,y_A\).
\item Set \(x=(1-a)/(1+a)\) and \(u=ax\). Take step \(1+Mu\).
\item For type \(\mathsf E\), run \(\mathsf E(xm,\tau x^2)\), obtaining \((xm,n_0)\). Return \((m,n_A+n_0)\).
\item For type \(\mathsf V\), run \(\mathsf V((100x-7)m/93,\tau x^2)\), obtaining \((bm,n_0)\). Set \(\delta=x-b\), and compute the masses, excesses and multipliers from \eqref{eq:fills} and \eqref{eq:coeff}. Initialize \(L_{-1}=\tau[n_A-K_0(am)^\nu]\).
\item For \(i=0,1,2,3\), perform the following in order.
\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item If \(i>0\), take step \(1+Mv_i\) and run \(\mathsf E(l_i m,\tau/\Lambda_i)\), obtaining \((l_i m,n_i)\).
\item Let \(n^{(i)}=n_A+\sum_{t=0}^i n_t\). If \(i=3\), return \((m,n^{(3)})\).
\item Compute \(L_i\) by \eqref{eq:score}, using \(G_i=M^2\norm{g_i}^2\) and \(\xi_i=(\tau/\Lambda_i)[n_i-K_0\zeta_i(l_i m)^\nu]\), where \(\zeta_0=1\) and \(\zeta_1=\zeta_2=\zeta_3=\zeta\).
\item If \(L_i\ge\tau[n^{(i)}-K_0(d_i m)^\nu]\), return \((d_i m,n^{(i)})\). Otherwise retain \(g_i,y_i\) for the next test.
\end{enumerate}
\end{enumerate}
\end{algorithm}

\subsection{An identity among the four prefixes}\label{sec:balance}
Write \(\cred_i\) for the credit of \(B_i\) and \(\pcred_j\) for the credit of the prefix \(AB_0\cdots B_j\). Consider a run that goes through \(B_3\). We construct positive weights \(\pi_0,\ldots,\pi_3\) with sum one under which the average of the four prefix credits has a simple expression in the child credits. The weights occur only in the proof, and the algorithm makes no random choice.

Let \(Q(t)=(t-a)(1-t)\), \(\omega_0=1\) and \(\Lambda_0=1+\lambda=x^{-2}\).
For \(1\le i\le3\), write temporarily \(z=d_{i-1}\), \(y=d_i\), \(c=c_i\), \(l=l_i\), \(v=v_i\), and set
\begin{equation}\label{eq:coeff}
 \begin{aligned}
 D_i&=z^2c^2-y^2(1-c)^2,&
 N_i&=Q(z)c^2-Q(y)(1-c)^2,\\
 \beta_i&=D_i/N_i,&
 \Lambda_i&=(y^2-\beta_i Q(y))/l^2,\\
 \alpha_i&=\Lambda_i-1-\beta_i,&
 \omega_i&=\lambda/\beta_i .
 \end{aligned}
\end{equation}
Put \(\omega_4=0\) and \(\pi_j=\omega_j-\omega_{j+1}\) for \(0\le j\le3\).
For \(0\le i\le3\) let \(t_i=d_{i-1}+v_i\) be the cumulative mass just before \(B_i\), and let \(\mu_i=t_i/l_i\).

\paragraph{Signs and margins.}
We have \(2\mu_0<4<\lambda<6\). For each \(i\ge1\), \(z\ge.93\) and \(.41<a<.45\), so
\[
 0\le Q(y)/Q(z)\le (.59/.48)(2/5)<1/2,\qquad (1-c)/c\le1/2 .
\]
In particular \(D_i,N_i>0\), and
\[
 \frac{1}{1-z}<\beta_i\le \frac{z^2}{Q(z)}<\frac{12/5}{1-z}.
\]
The first bound uses \((.93^2-1/4)/.59>1\), and the second follows by cross-multiplication from \(Q(y)/Q(z)<1/2\). Since \(1-y\le(2/5)(1-z)\), the \(\beta_i\) are strictly increasing, and \(\beta_1>\lambda\). Hence all \(\pi_j\) are positive. Moreover \(\Lambda_i l^2\ge .93^2-1/2>1/3\). With \(l\le.028\) and \(l\le1-z\) this gives
\begin{equation}\label{eq:margins}
 \alpha_i l\ge1/(3l)-l-12/5>2,\qquad \alpha_i>2\mu_i .
\end{equation}

\paragraph{The identity.}
Let \(R_i\) denote \eqref{eq:R} across the excess \(v_i\) into \(B_i\), and let \(R_{A,j}\) denote \eqref{eq:R} across \(u\) into the entire suffix \(B_0\cdots B_j\), whose mass is \(d_j-a-u\). Define
\[
 Z_j=R_{A,j}-(1-d_j)\big[(d_j-a)G_j-\fs_A+\fs_j\big].
\]
The intermediate \(Z_j\) can have either sign, but \(Z_3=R_{A,3}\) is nonnegative because \(d_3=1\). We claim that
\begin{equation}\label{eq:balance}
 \sum_{j=0}^3\pi_j\pcred_j
 =\cred_A+\sum_{i=0}^3\omega_i\Lambda_i \cred_i+
   \lambda R_{A,3}+\sum_{i=1}^3\omega_i\alpha_i R_i .
\end{equation}
Substituting \(a+u=1-x\) and \(b=x-\delta\) in \eqref{eq:join} gives \(\pcred_0=\cred_A+\Lambda_0 \cred_0+\lambda Z_0\).
For \(i\ge1\), put \(\Delta_i=\fs_{i-1}-\fs_i\). Joining \(B_i\) to the old suffix and expanding \(R_{A,i}\) gives
\begin{align}
 Z_i-Z_{i-1}
 &=R_i+Q(z)G_{i-1}-Q(y)G_i-(z+y-a-1)\Delta_i .\label{eq:cross}
\end{align}
The choice \eqref{eq:coeff} solves the two endpoint equations
\[
 \Lambda_i v^2=z^2-\beta_i Q(z),\qquad \Lambda_i l^2=y^2-\beta_i Q(y).
\]
Subtracting them and dividing by \(y-z=l+v\) gives \((\Lambda_i-1)(l-v)-\beta_i(z+y-a-1)=2t_i\).
With these three relations, \eqref{eq:cross} and \eqref{eq:R} reproduce every coefficient of the join \eqref{eq:join}, that is,
\begin{equation}\label{eq:increment}
 \pcred_i-\pcred_{i-1}
 =\Lambda_i \cred_i+\beta_i(Z_i-Z_{i-1})+\alpha_i R_i .
\end{equation}
Multiply by \(\omega_i\) and sum over \(i\). Each difference \(Z_i-Z_{i-1}\) then has the same multiplier \(\omega_i\beta_i=\lambda\), so the \(Z\) terms telescope to \(\lambda Z_3\). Since \(\sum_{j\ge i}\pi_j=\omega_i\), this proves \eqref{eq:balance}.

\subsection{A stopping test that uses only gradients}\label{sec:test}
The routine cannot evaluate \(\pcred_j\), which contains the unobservable differences \(\Delta_i\). It uses lower bounds instead. Suppose that lower bounds \(\xi_A\le \cred_A\) and \(\xi_i\le \cred_i\) are known when the respective children return. Starting with \(L_{-1}=\xi_A\), compute the \emph{scores}
\begin{equation}\label{eq:score}
 \begin{aligned}
 \widehat\Delta_i&=\frac{\norm{y_{i-1}-y_i}^2+l_i^2G_i+\xi_i-v_i^2G_{i-1}}{2l_i},\\
 L_i&=L_{i-1}+\xi_i+2t_i\widehat\Delta_i
 +(d_{i-1}^2-v_i^2)G_{i-1}-(d_i^2-l_i^2)G_i.
 \end{aligned}
\end{equation}
Here \(\widehat\Delta_i\) estimates \(\Delta_i\) from below through \eqref{eq:block}. Besides the masses and the lower bounds, the scores depend only on neighboring shifted points and gradient norms. The next lemma shows that each score is a valid lower bound for its prefix, and that the weighted average of the four scores retains everything that the child bounds provide.

\begin{lemma}[Observable prefixes]\label[lemma]{lem:branch}
For every prefix, \(\pcred_j\ge L_j\). If the run goes through \(B_3\), then
\begin{equation}\label{eq:observed}
 \sum_{j=0}^3\pi_j L_j\ \ge\ \xi_A+\sum_{i=0}^3\omega_i\Lambda_i\xi_i .
\end{equation}
\end{lemma}
\begin{proof}
Let \(U_i\ge0\) be the slack of \eqref{eq:block} for \(B_i\), evaluated at the preceding shifted pair, and write \(E_i=\cred_i-\xi_i\) and \(E_A=\cred_A-\xi_A\). Then
\[
 U_i=v_i^2G_{i-1}-\norm{y_{i-1}-y_i}^2+2l_i\Delta_i-l_i^2G_i-\cred_i,
 \qquad 2l_i(\Delta_i-\widehat\Delta_i)=E_i+U_i .
\]
Comparing \eqref{eq:score} with \eqref{eq:join} gives
\begin{equation}\label{eq:errors}
 \pcred_j-L_j=E_A+\sum_{i=0}^j\big[(1+\mu_i)E_i+\mu_i U_i\big]\ge0 ,
\end{equation}
which proves the first claim. The second claim requires that the losses \(\mu_iU_i\) in \eqref{eq:errors} be paid for by the nonnegative terms of \eqref{eq:balance}. We show that
\begin{equation}\label{eq:retain}
 R_{A,3}\ge U_0/2,\qquad R_i\ge U_i/2\quad(1\le i\le3).
\end{equation}
By the remark after \eqref{eq:R}, each \(R\) retains half of the comparison slack of its block at the preceding endpoint. This proves the bounds for \(R_i\). For \(R_{A,3}\), consider the slack at \(A\) of the suffix that starts with \(B_0\). When a child \(B_i\) is attached, this slack increases by the slack of \(B_i\) at \(A\) plus \(2v_i\) times the support slack of the preceding endpoint at \(A\), as one sees by adding the weighted support slacks in \eqref{eq:block}. Both terms are nonnegative, so the final suffix still carries at least \(U_0\).

Now average \eqref{eq:errors} with weights \(\pi_j\) and subtract the result from \eqref{eq:balance}. Each \(E_i\) has the residual coefficient \(\omega_i(\Lambda_i-1-\mu_i)\ge0\). The coefficients available for \(U_i\) through \eqref{eq:retain} are at least \(\lambda/2\) for \(i=0\) and \(\omega_i\alpha_i/2\) for \(i\ge1\). They cover the losses \(\omega_i\mu_i\), by \(2\mu_0<\lambda\) and \eqref{eq:margins}. This proves \eqref{eq:observed}.
\end{proof}

\subsection{Why one of the four prefixes suffices}\label{sec:cost}
It remains to compare the counts. The following lemma states that the children are cheap enough in both routines. In the variable routine the comparison is again an average over the four prefixes, with the same weights as before.

\begin{lemma}[Uniform costs]\label[lemma]{lem:cost}
For all \(x\in[.382,.413]\) and \(\delta\in[.044,.070]\), with \(a=(1-x)/(1+x)\), \(b=x-\delta\) and \eqref{eq:fills}--\eqref{eq:coeff}, we have
\begin{align}
 a^\nu+\zeta x^\nu&\le\zeta,\label{eq:costE}\\
 a^\nu+b^\nu+\zeta\sum_{i=1}^3\omega_i l_i^\nu
 &\le\sum_{j=0}^3\pi_j d_j^\nu .\label{eq:cost}
\end{align}
\end{lemma}

This is an inequality between explicit functions of two variables on a small rectangle. \Cref{sec:costproof} replaces the fractional powers by rational Taylor bounds and reduces \eqref{eq:costE} and \eqref{eq:cost} to the signs of 97 rational numbers.

\begin{proposition}[Guarantees of the two routines]\label[proposition]{prop:routines}
On every input and every trajectory, \(\mathsf V\) and \(\mathsf E\) satisfy the guarantees stated in \cref{sec:flexible}.
\end{proposition}
\begin{proof}
We argue by induction on the recursion depth. The base case was treated in \cref{sec:flexible}. For \(\mathsf E\), \eqref{eq:split} and the guarantees of the two children give
\[
 \cred\ge\tau[n_A+n_0-K_0m^\nu(a^\nu+\zeta x^\nu)],
\]
and \eqref{eq:costE} completes this case.

For \(\mathsf V\), the quantities \(\xi_A=L_{-1}\) and \(\xi_i\) of \cref{alg:main} are lower bounds on the child credits, by induction. If the routine returns after \(B_i\) with \(i\le2\), then \(\pcred_i\ge L_i\) and the test it has passed is exactly the required guarantee. Suppose it reaches \(B_3\), and define \(L_3\) by the same formula, for the analysis only. By \cref{lem:branch,lem:cost},
\begin{align*}
 \sum_{j=0}^3\pi_j L_j
 &\ge \tau\left[n_A+\sum_{i=0}^3\omega_i n_i
 -K_0m^\nu\left(a^\nu+b^\nu+\zeta\sum_{i=1}^3\omega_i l_i^\nu\right)\right]\\
 &\ge \sum_{j=0}^3\pi_j\,\tau[n^{(j)}-K_0(d_jm)^\nu] .
\end{align*}
The first three scores failed their tests, so \(L_j<\tau[n^{(j)}-K_0(d_jm)^\nu]\) for \(j\le2\). Since every weight is positive, the fourth score must satisfy \(L_3\ge\tau[n^{(3)}-K_0(d_3m)^\nu]\), and \(\pcred_3\ge L_3\) gives the guarantee. The argument uses only the executed trajectory.
\end{proof}

\subsection{Unknown scale and the two budgets}\label{sec:budget}
\Cref{prop:routines} bounds the count only relative to the credit, and a large positive credit would permit a long run. If \(R\) were known, a fixed price would resolve this for the objective. Since it is not, we run a chain of blocks whose masses double, in the spirit of \cite[Appendix F]{D}, and set the price of each block from its first gradient.

\paragraph{The chain.}
For \(j=0,\ldots,J\), let \(m_j=2^j\) and \(M_j=N^s m_j\). Join the blocks by unit steps. Block zero is the equal-split silver block, with \(\cred_0\ge0\). Block \(j\ge1\) is a call of \(\mathsf E\). Let \(G_{\rm in}\) be its initial squared gradient, in unscaled \(L=1\) coordinates, and set the price
\[
 \tau=\frac{M_j^2 G_{\rm in}}{4K_0\zeta m_j^\nu}
\]
when \(G_{\rm in}>0\). If \(G_{\rm in}=0\), take price one. In that case every subsequent iterate stays put and \(\cred_j=0\). The gradient used for the price is already part of the block's count. Apply \eqref{eq:block} at the first shifted observation and use \(\fs_e-\fs_{\rm in}\ge\ip{g_{\rm in}}{y_e-y_{\rm in}}\). Completing a square gives \(\cred_j\le (1+M_j^2)G_{\rm in}\), and together with the guarantee of \(\mathsf E\) we obtain
\begin{equation}\label{eq:local}
 n_j\le9K_0\zeta m_j^\nu,\qquad \cred_j\ge-M_j^2G_{\rm in}/4.
\end{equation}

\paragraph{The three losses.}
Write \(\fs_j,G_j,y_j\) for the unscaled terminal data of block \(j\). A unit step gives \(G_{\rm in}\le G_{j-1}\) for \(j\ge1\), so the negative part of the credit in \eqref{eq:local} is covered by \(M_{j-1}^2G_{j-1}\). Applying \eqref{eq:block} at the optimum and summing yields
\begin{equation}\label{eq:chain}
 \norm{y_J-\opt}^2+\sum_{j=0}^J 2M_j(\fs_j-\val)+M_J^2 G_J\le R^2 .
\end{equation}
Each \(\fs_j\) is at least \(\val\), by a unit descent step. This proves \(\gap\le 1/M_J\) and \(\distgrad\le1/M_J^2\). For the third loss, apply \eqref{eq:block} at \((y_{j-1},\fs_{j-1})\) and divide by \(M_j\). For \(j\ge1\) this gives
\[
 2(\fs_j-\fs_{j-1})+M_jG_j\le \tfrac12 M_{j-1}G_{j-1}.
\]
For block zero, comparison with its own initial shifted pair gives \(2(\fs_0-f(x_0))+M_0G_0\le0\), where \(\fs_0\) and \(G_0\) are again the terminal data of block zero. Summing over \(j\) proves \(\grad\le1/M_J\).

\paragraph{The evaluation budget and the bit budget.}
By \eqref{eq:local}, \(\sum_j n_j\le96\cdot2^{J\nu}\), since \(2^{-\nu}<3/5\) and \(9K_0\zeta/(1-3/5)<96\). A recursion node with \(k\) children makes at most \(k-1\) tests, because a variable call that uses \(j\) of the blocks \(B_1,B_2,B_3\) makes at most \(1+j\) tests. The total number of tests is therefore at most the number of leaves of the recursion, and hence at most \(\sum_j n_j\).

Put \(b'=\min\{T,B\}\). If \(b'<96\), take \(J=0\) and the largest dyadic \(N\le T\). Otherwise take the largest dyadic \(N\le T/b'\) and the largest \(J\) with \(96\cdot 2^{J\nu}\le b'\). Then \(N\sum_j n_j\le T\), the number of decisions is at most \(B\), and
\[
 M_J=N^s 2^J\ \gtrsim\ T^s(\min\{T,1+B\})^{p-s}.
\]
The chain makes one fewer update than observations. We pad the remaining updates by zeros, which does not change the final point. All step lengths are determined by \(T\), \(B\) and the binary outcomes. This proves \cref{thm:upper}(a).

\section{An oblivious schedule with a hard budget of coins}\label{sec:random}
This section proves \cref{thm:upper}(b). The construction uses the cross-branch block inequalities of Zhang \cite{Z}. A single tree serves two purposes that must be kept apart. The average over its paths must have nonnegative credit, which is a statement about expectations. Separately, \emph{each path} must stay within the evaluation budget and the coin budget, which is a statement about every execution. Because the second statement holds path by path, the schedule can be sampled directly, without conditioning or rejection.

\begin{theorem}[Fixed horizon, fair coins]\label{thm:random}
Choose a row of the following table. The parameter \(p\) is the exponent, \(K\) the count constant and \(D\) the number of observations budgeted per coin. The last three columns specify the base threshold and the two cutoffs used in the proof.
\begin{center}\upshape
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
rule & \(p\) & \(K\) & \(D\) & \(x_b\) & \(H\) & \(A\)\\
\midrule
17 nodes & \(4/3\)   & \(5/4\) & 4 & 167 & 3500 & 500\\
25 nodes & \(67/50\) & \(127/100\) & 5 & 239 & 5000 & 675\\
\bottomrule
\end{tabular}
\end{center}
Set \(U=\min\{T,D(B+1)-1\}\). For \(U\ge10\) let \(N\) be the largest power of two at most \(T/U\), and put
\begin{equation}\label{eq:mrandom}
 m=(U/K)^p,\qquad M=N^s m .
\end{equation}
There is an oblivious distribution on nonnegative \(T\)-step schedules satisfying
\[
 \E\gap,\ \E\grad\le 1/M,\qquad \E\distgrad\le1/M^2 .
\]
It uses at most \(T\) observations and \(\fl{U/D}\le B\) fair coins on every realization.
\end{theorem}

The constants are small enough for moderate horizons. At \(T=728\) and \(B=145\), the 25-node rule gives the objective bound \((127/72800)^{67/50}\approx0.00020130\), while the ternary guarantee of \cite[Theorem 1.2]{GSW} at this horizon is \((29/118)^6\approx0.00022034\). These numbers compare proved upper bounds, and the worst-case losses themselves may be ordered differently.

\begin{proof}[Proof of \cref{thm:upper}(b) from \cref{thm:random}]
Use the 25-node rule. For \(U<10\) use a silver schedule. Otherwise \(N\asymp T/U\) and \(U\asymp1+B\) for \(B\le T\), which gives \(M\gtrsim T^s (1+B)^{p-s}\). If \(T\ge10\) and \(B\ge\fl{T/5}\), then \(U=T\), \(N=1\) and \(M=(T/1.27)^{1.34}\).
\end{proof}

\subsection{Two trees with a common first block}\label{sec:trees}
We scale masses by the parent mass \(M\). Each node \(i\) in \cref{fig:fan} stands for a child block of relative mass \(m_i\), and before each child other than zero there is a connector of relative excess \(u_i\). A leaf \(\ell\) is chosen with probability \(w_\ell\), and the sampled path \(P_\ell\) consists of the nodes from zero through \(\ell\), inclusive. Each path has total mass one, counting excesses. Set \(\eta=1/p\). The \emph{cost} of a path is the sum of \(m_i^\eta\) along it.

\begin{figure}[htb]
\centering
\begin{minipage}{.405\linewidth}
\centering
\begin{tikzpicture}[x=1.06cm,y=.64cm,
 every node/.style={font=\footnotesize},edge/.style={grayblue,thick},
 internal/.style={circle,inner sep=1pt,minimum size=15pt,fill=ink,text=white},
 leaf/.style={circle,inner sep=1pt,minimum size=15pt,draw=lake,fill=lake!6,text=lake,thick}]
\foreach \i/\x/\y in {0/0/8.4,1/1/11,3/1/10,5/1/8.5,7/1/5,9/2/2.7,11/2/5,13/2/6,15/3/.6,17/3/3,19/2/8,21/3/4,23/4/0}
   \coordinate (n\i) at (\x,\y);
\foreach \i/\x/\y in {2/2/11,4/2/10,6/2/9,8/2/7,10/3/2,12/3/5,14/3/6,16/4/1,18/4/3,20/3/8,22/4/4,24/5/0}
   \coordinate (n\i) at (\x,\y);
\foreach \i/\j in {0/1,1/2,0/3,3/4,0/5,5/6,0/7,7/8,7/9,9/10,7/11,11/12,7/13,13/14,9/15,15/16}
   \draw[edge] (n\i)--(n\j);
\foreach \i/\j in {9/17,17/18,5/19,19/20,9/21,21/22,15/23,23/24}
   \draw[rust,dashed,thick] (n\i)--(n\j);
\foreach \i in {0,1,3,5,7,9,11,13,15,17,19,21,23} \node[internal] at (n\i) {\i};
\foreach \i in {2,4,6,8,10,12,14,16,18,20,22,24} \node[leaf] at (n\i) {\i};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.585\linewidth}
\centering\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rr@{\hspace{9pt}}rrr@{\hspace{10pt}}rrr@{}}
\toprule
&&\multicolumn{3}{c}{17 nodes}&\multicolumn{3}{c}{25 nodes}\\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}
\(i\)&parent&\(m\)&\(u\)&\(w\)&\(m\)&\(u\)&\(w\)\\
\midrule
0&--&1438&0&&1443&0&\\
1&0&60&13&&42&9&\\
2&1&6752&1737&14&6768&1738&11\\
3&0&179&67&&133&49&\\
4&3&6423&1893&20&6491&1884&17\\
5&0&557&211&&356&159&\\
6&5&5651&2143&26&5978&2064&20\\
7&0&949&530&&691&494&\\
8&7&5010&2073&13&5361&2011&2\\
9&7&1004&407&&648&392&\\
10&9&3116&2556&18&3932&2400&6\\
11&7&342&128&&345&122&\\
12&11&4138&2475&16&4455&2450&16\\
13&7&110&27&&114&28&\\
14&13&4632&2314&15&4959&2271&17\\
15&9&522&114&&842&355&\\
16&15&2079&2957&6&2361&2774&9\\
\midrule
17&9&&&&278&103&\\
18&17&&&&3220&2731&9\\
19&5&&&&151&35&\\
20&19&&&&5469&2387&9\\
21&9&&&&83&24&\\
22&21&&&&3639&2586&9\\
23&15&&&&303&61&\\
24&23&&&&1703&3068&3\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{The two randomized rules. A random path from node 0 to a leaf selects the child blocks. The table entries under \(m,u,w\) are \(10^4m_i,10^4u_i,128w_i\). Outlined nodes are leaves. The 25-node rule includes the dashed edges and changes the numbers on the whole tree. For example, leaf 16 uses \(0,7,9,15,16\) in that order, and its probability is \(6/128\) in the first rule and \(9/128\) in the second.}\label{fig:fan}
\end{figure}

\paragraph{Every path is affordable.}
For each node set \(q_i=10^{-8}\ce{10^8 m_i^\eta}\), which can be computed by integer powers. Direct summation in the two trees gives
\begin{equation}\label{eq:Zcost}
 \max_{\ell}\sum_{i\in P_\ell}m_i^\eta\ \le\
 \max_{\ell}\sum_{i\in P_\ell}q_i=
 \begin{cases}
 .99999433 &\text{for 17 nodes},\\
 .99999536 &\text{for 25 nodes}.
 \end{cases}
\end{equation}
The maxima of the rounded sums occur at leaves 8 and 22, respectively. If a child of mass \(m_i x\) costs at most \(K(m_i x)^\eta\), this inequality pays for all the children on any path out of the parent's budget \(Kx^\eta\).

\paragraph{The average path has nonnegative credit.}
The credit analysis uses the entire tree, although only one path is executed and paid for.

\begin{lemma}[Cross-branch inequality]\label[lemma]{lem:fan}
Fix either tree, with \(n\) nodes, and evaluate all its children, using each shared node once. Write \(\cred_\ell^{\rm path}\) for the credit \eqref{eq:C} of path \(\ell\). There are positive constants \(a_i\), depending only on the rule, such that
\begin{equation}\label{eq:Z}
 \sum_\ell w_\ell \cred_\ell^{\rm path}\ \ge\ \sum_{i=0}^{n-1}a_i \cred_i .
\end{equation}
\end{lemma}
\begin{proof}
We subtract from the left side a nonnegative combination of valid inequalities and check that the remainder is a positive semidefinite quadratic form. Scale \(\fs_i,g_i\) by \(M\), keep \(y_i,\cred_i\) unscaled, and use \(G_i=\norm{g_i}^2\) in these coordinates. Write \(j(i)\) for the parent of a nonroot node, \(d_0=m_0\), \(d_i=d_{j(i)}+u_i+m_i\) and \(r_i=\sum_{\ell:i\in P_\ell}w_\ell\). Let \(X_i=y_{j(i)}-u_i g_{j(i)}\) be the starting point of block \(i\). By \eqref{eq:join}, the left side of \eqref{eq:Z} minus \(\sum_i r_i \cred_i\) is
\begin{equation}\label{eq:form}
 F=\sum_{i=1}^{n-1} r_i\left[2(d_j+u_i)(\fs_j-\fs_i)
     +(d_j^2-u_i^2)G_j-(d_i^2-m_i^2)G_i\right],\qquad j=j(i).
\end{equation}
The available inequalities, by \eqref{eq:block} and \eqref{eq:support}, are
\begin{align}
 B_{iv}&=\norm{X_i-y_v}^2-\norm{y_i-y_v}^2+2m_i(\fs_v-\fs_i)-m_i^2G_i\ge \cred_i
                  &&(i>0),\label{eq:crossB}\\
 S_{iv}&=\fs_v-\fs_i-\ip{g_i}{y_v-y_i}\ge0
                  &&(i\text{ nonterminal},\ v\ne i).\label{eq:crossS}
\end{align}
Here \(v\) ranges over the whole tree. For example, the endpoint of node 2 can be compared with that of node 16, although the algorithm never visits both in one execution. The comparison is valid because both endpoints belong to the same convex function.

The certificate in \cref{sec:treecertificate} lists nonnegative rational coefficients for the \(B_{iv}\) and \(S_{iv}\). Subtracting the corresponding linear combination from \(F\) cancels all \(\fs_i\) and leaves a positive semidefinite quadratic form, of rank 24 or 36 in one coordinate, respectively. Sum over coordinates and use the two inequalities above. This proves \eqref{eq:Z}, where \(a_0=1\) and \(a_i\) for \(i>0\) is \(r_i\) plus the sum of the coefficients on \(B_{iv}\) over \(v\).
\end{proof}

\paragraph{How the trees were found.}
Short intermediate blocks followed by large terminal ones supply comparison points at different scales, and this pattern repeats below node 7. We set each terminal mass just below \((1-\sum_{i\in P_\ell\setminus\{\ell\}}m_i^\eta)^p\) and filled the remaining mass with its connector. For fixed masses and excesses, the search for probabilities and multipliers is a semidefinite feasibility problem. We varied the internal parameters, rounded the weights to multiples of \(1/128\), and retained a sparse set of multipliers. The integers in \cref{fig:fan,sec:treecertificate} suffice to verify the result without repeating the search.

\subsection{A deterministic base with a prescribed mass}\label{sec:base}
The recursion needs base blocks of every mass in a bounded range, with nonnegative credit and few observations. We obtain them by joining smaller blocks with connectors that may be shorter than those of \eqref{eq:split}.

\begin{lemma}[Shortening a connector]\label[lemma]{lem:short}
For two blocks with \(\cred_A,\cred_B\ge0\), any excess \(u\ge0\) satisfying \(u(a+b+u)\le ab\) gives \(\cred_{AB}\ge0\).
\end{lemma}
\begin{proof}
Write \(d=a+b+u\) and note that \(u<b\). We first show that \(G_B\le G_A\). Otherwise \eqref{eq:R} gives \(\Delta>(b+u)G_A\). For \(v=\norm{y_B-y_A}\) we have \(\Delta\le v\sqrt{G_A}\), and comparison of \(B\) with the preceding endpoint gives
\[
 v^2+b^2G_B\le u^2G_A+2b\Delta .
\]
Hence \((v-b\sqrt{G_A})^2<u^2G_A\) and \(v<(b+u)\sqrt{G_A}\), which contradicts the lower bound on \(\Delta\). Now set \(\lambda=2(a+u)/(b-u)\) in \eqref{eq:join}. Substitution gives
\[
 \cred_{AB}=\cred_A+(1+\lambda)\cred_B+\lambda R_{AB}
       +\frac{(a+u)(ab-ud)}{b-u}(G_A-G_B)\ge0 . \qedhere
\]
\end{proof}

Keep \(N\) fixed. A call with coarse mass \(x\) must deliver physical mass \(N^s x\). For \(1\le x<x_b\) we use the following base routine. Its integer capacities are \(A_1=10000\) and, for \(2\le j\le75\),
\begin{equation}\label{eq:masscapacity}
  A_j=\fl{\frac{a+b+\sqrt{(a+b)^2+4ab}}2},
  \qquad a=A_{\fl{j/2}},\quad b=A_{\ce{j/2}} .
\end{equation}
They are strictly increasing, with \(A_{57}=1702273\) and \(A_{75}=2409260\). Let \(J(x)\) be the least \(j\) with \(10^4 x\le A_j\). The routine uses at most \(NJ(x)\) observations.

For \(x<2\), use the base routine of \cref{sec:flexible}, with one or two observations before the factor \(N\). For \(x\ge2\), put \(j=J(x)\), take \(a,b\) as in \eqref{eq:masscapacity}, and set
\[
 a'=\min\{a/10^4,x-1\},\qquad b'=\min\{b/10^4,x-a'\},\qquad u'=x-a'-b'.
\]
Both child masses are at least one. Recursively realize \(a'\) and \(b'\), and join them by a step of length \(1+N^s u'\). The capacities ensure that the two counts sum to at most \(Nj\). If \(u'>0\), then both children are at capacity, and \eqref{eq:masscapacity} gives \(u'x\le a'b'\). \Cref{lem:short} therefore proves nonnegative credit.

\subsection{Recursion, evaluations and coins}\label{sec:recursion}
\paragraph{The recursive routine.}
For \(x\ge x_b\), toss seven fair coins and choose a leaf by the weights in \cref{fig:fan}. For each node \(i\) on its path, call the routine at \(m_i x\) with fresh coins, and just before child \(i\ne0\) insert the step \(1+N^s x u_i\). The smallest child input is at least \(\min\{167\cdot.006,239\cdot.0042\}>1\), and the largest is at most \(.6768x\), so the recursion terminates. It can generate the entire schedule before the first gradient evaluation.

\paragraph{Expected credit.}
We claim that \(\E \cred\ge0\) from any starting point, by induction. For the proof alone, sample the child schedules of all nodes independently and run them from the indicated starting points, including those off the chosen path. The starting point of each node is fixed given its ancestors, and the average credit there is nonnegative by induction. The leaf chosen at the parent is independent of this joint realization. Taking the expectation of \eqref{eq:Z} proves the claim, because the selected path has exactly the distribution used by the algorithm. The credit of an individual path may be negative.

\paragraph{Counts on every path.}
Let \(n(x)\) be the observation count divided by \(N\), and let \(I(x)\) be the number of random splits in a realized recursion. Counts add when blocks are joined. We prove that every realization satisfies
\begin{equation}\label{eq:randind}
 n(x)\le K x^\eta\quad(x>15),\qquad
 I(x)+\mathbf 1_{\{x\ge A\}}\le\tfrac{K}{7D}x^\eta\quad(x\ge1).
\end{equation}
The indicator reserves one split in large children to pay for the parent's decision. The proof checks finitely many inputs by integer arithmetic and handles all larger ones by induction.

\paragraph{Inputs up to \(H\).}
For \(h=1,\ldots,2H\), form integer upper bounds \(V_h,W_h\) on \(n,I\) for all inputs \(1\le x\le h/2\). Set \(v_h=J(\min\{h/2,x_b\})\), using the same least-index definition for the auxiliary arguments. For \(h<2x_b\) take \((V_h,W_h)=(v_h,0)\). Otherwise put \(j_i=\ce{hm_i}\) and compute
\[
 V_h=\max\left\{v_h,\max_\ell\sum_{i\in P_\ell} V_{j_i}\right\},
 \qquad W_h=1+\max_\ell\sum_{i\in P_\ell} W_{j_i}.
\]
All indices on the right are smaller than \(h\), so these are upper bounds by induction. Write \(p=a/b'\) and \(K=c/d\) as fractions. For each \(31\le h\le2H\) the following two integer comparisons hold:
\[
 2^{b'}(d\,Z)^a\le c^a(h-1)^{b'},\qquad
 Z\in\{V_h,\ 7D(W_h+\mathbf 1_{\{h\ge2A\}})\}.
\]
Taking \(h=\ce{2x}\) proves \eqref{eq:randind} for \(x\le H\), since \(I(x)=0\) below \(x_b\). The recurrence and the comparisons are implemented in \file{proof/tree.py}, and the following values serve as checksums. The last two columns give the indices that maximize the left-to-right ratio for the two choices of \(Z\).
\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
rule & \(2H\) & \(V_{2H}\) & \(W_{2H}\) & observations & coins\\
\midrule
17 nodes & 7000 & 557 & 15 & 33 & 1082\\
25 nodes & 10000 & 720 & 15 & 474 & 1537\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Inputs beyond \(H\).}
For \(x>H\) every child input exceeds 15, and both the first and the last exceed \(A\), by \cref{fig:fan}. The observation bound follows by summing over the selected path and using \eqref{eq:Zcost}. For the coin bound let \(x_i=m_i x\) on this path. Then
\[
 I(x)+1=2+\sum_i I(x_i)
 \le\sum_i\big(I(x_i)+\mathbf 1_{\{x_i\ge A\}}\big)
 \le\frac{K}{7D}x^\eta\sum_i m_i^\eta\le\frac{K}{7D}x^\eta .
\]
This completes the induction.

\begin{proof}[Proof of \cref{thm:random}]
At \(x=m>15\), \eqref{eq:randind} gives \(N n(m)\le NU\le T\) and \(7I(m)\le U/D\). Pad by zero steps. Apply \eqref{eq:block} at the optimum and at the initial shifted pair, and take expectations using \(\E \cred\ge0\). Since \(\fs_e\ge\val\), the first comparison gives \(2M\E(f_e-\val)\le R^2\) and \(M^2\E G_e\le R^2\). The second gives \(M^2\E G_e\le G_0+2M(\fs_0-\val)\le 2M\Delta_0\). These are the three bounds.
\end{proof}

\paragraph{Sampling the schedule.}
The sampler only traverses the chosen recursion tree. Coarse masses are rational multiples of \(m\) until the deterministic base, and within the base they are affine functions of \(m\) with rational coefficients. All tests are exact by sign tests and integer powers, with \(O(\log T)\)-bit rational coefficients, since the recursion depth is \(O(\log T)\). This statement concerns the generation of the schedule. Gradient descent itself is analyzed in the real-arithmetic model.

\section{Strongly convex functions: bits per contraction}\label{sec:strong}
For strongly convex functions the natural resource is the number of bits per constant-factor reduction of the distance. Let \(\kappa=L/\mu\ge4\) and \(\varepsilon\in(0,1/2]\). We measure the squared-distance ratio \(\scd=\norm{x_T-\opt}^2/R^2\) over the \(\mu\)-strongly convex subclass and write \(l=\log(1/\varepsilon)\).

\begin{theorem}[Bits per contraction]\label{thm:strong}
If a menu of size at most \(2^B\) guarantees \(\scd\le\varepsilon\) even by hindsight, or an oblivious law of entropy at most \(B\) bits guarantees it in expectation, then
\begin{equation}\label{eq:stronglower}
 T\ \gtrsim\ l\max\left\{\sqrt{\kappa},\
 \frac{\kappa^{1/s}}{(1+B/l)^{2/s-1}}\right\}.
\end{equation}
A deterministic gradient-only policy with at most \(B\) decisions suffices in
\begin{equation}\label{eq:strongupper}
 T\ \lesssim\ l\max\left\{\kappa^{1/p},\
 \frac{\kappa^{1/s}}{(1+B/l)^{p/s-1}}\right\}
\end{equation}
steps for \(p=511/400\). For oblivious fair coins the same upper bound holds in expectation for \(p=67/50\).
\end{theorem}
\begin{proof}
Normalize \(L=1\). The upper bounds follow by restarting the algorithms of \cref{thm:upper}. The lower bound combines \cref{lem:reduce} with a quadratic whose spectrum is bounded away from zero.

\paragraph{A test on a positive spectral interval.}
For \(1\le k\le\kappa/2\) and an integer \(D\ge1\), there exists a single diagonal quadratic with eigenvalues in \([1/\kappa,1/k]\) such that every polynomial \(Q\) of degree at most \(D\) with \(Q(0)=1\) yields a squared-distance ratio of at least
\begin{equation}\label{eq:cheb}
 \frac{1}{\cosh^2\!\left(D\operatorname{arcosh}
       \frac{\kappa+k}{\kappa-k}\right)}
 \ \ge\ \exp(-C D\sqrt{k/\kappa}).
\end{equation}
Take the \(D+1\) extrema of the Chebyshev polynomial of degree \(D\), mapped affinely onto this interval, as eigenvalues \(\lambda_i\). Let \(a_i\) be the Lagrange coefficients for evaluation at zero from these nodes. They alternate in sign, since zero lies to the left of all nodes, and evaluating the mapped Chebyshev polynomial gives \(\sum_i |a_i|=\cosh(D\operatorname{arcosh}((\kappa+k)/(\kappa-k)))\). Give the starting point squared coordinates \(|a_i|/\sum_j|a_j|\). Then the Cauchy--Schwarz inequality applied to \(1=\sum_i a_i Q(\lambda_i)\) proves the first bound. The second uses \(\operatorname{arcosh}((1+t)/(1-t))=2\operatorname{artanh}\sqrt t\le4\sqrt t\) for \(0\le t\le1/2\). The same test applies to every polynomial that dominates \(|Q|\) in modulus on the interval. Taking \(D=T\) and \(k=1\) gives \(T\gtrsim\sqrt\kappa\,l\) without restrictions on the menu.

\paragraph{The lower bound.}
By \cref{thm:duality} it suffices to prove the second lower bound for a law with entropy at most \(B\). Set \(q=8(B+l)\). We show that
\begin{equation}\label{eq:strongkey}
 T^s q^{2-s}\ \gtrsim\ \kappa l^2 ,
\end{equation}
which rearranges to \eqref{eq:stronglower}. If \(T<q\), then \(T^s q^{2-s}\ge T^2\gtrsim\kappa l^2\) by the first lower bound. If \(2(T/q)^s>\kappa/2\), then \(T^s q^{2-s}>\kappa q^2/4\). In the remaining case set \(k=2(T/q)^s\in[2,\kappa/2]\).

By Markov's inequality, with probability at least \(3/4\) a drawn schedule has mass at least \(e^{-q}\), and each such schedule has worst squared-distance ratio at most \(e^q\) over the prescribed class. This class contains the class with strong convexity \(1/k\). By \cref{lem:reduce}, every schedule in the high-probability set dominates a polynomial of degree at most \(Cq\) on \([0,1/k]\). Applying \eqref{eq:cheb} with a common integer degree bound gives
\[
 \varepsilon\ge\tfrac34\exp(-C q\sqrt{k/\kappa}).
\]
As \(l\ge\log 2\), this again forces \eqref{eq:strongkey}.

\paragraph{The upper bounds.}
Run \(\ce{\log_2(1/\varepsilon)}\) epochs with \(b_1=\fl{B/\ce{\log_2(1/\varepsilon)}}\) bits each. Choose the epoch length \(n\) as a sufficiently large constant times
\(\max\{\kappa^{1/p},\kappa^{1/s}/(1+b_1)^{p/s-1}\}\), rounded up. Then \(n^s\min(n,1+b_1)^{p-s}\) is a sufficiently large multiple of \(\kappa\). Since \(\scd\le\kappa\gap\), \cref{thm:upper} guarantees a factor \(1/2\) per epoch, conditionally in expectation for fresh oblivious draws. The total bit count and \eqref{eq:strongupper} follow.
\end{proof}

\section{The exact one-step law}\label{sec:one}
For \(T=1\) the three ways of counting bits can be compared up to constants in the excess risk. A menu bounds the number of atoms of a law, entropy charges long descriptions according to how often they are used, and a string of fair coins forces every probability onto a grid. This section solves the unrestricted one-step problem. \Cref{sec:support,sec:fair} determine the three approximation costs.

\subsection{Statement}\label{sec:onestatement}
We treat both gradient losses together. For \(0\le\theta\le1\), consider the loss
\begin{equation}\label{eq:mix}
 \loss_\theta=\frac{\norm{\nabla f(x_1)}^2}
 {(1-\theta)2L\Delta_0+\theta L^2R^2},
\end{equation}
so that \(\theta=0\) gives \(\grad\) and \(\theta=1\) gives \(\distgrad\).
For a law \(\pi\) of a real step \(H\), write \(\risk_d(\pi)\) for the supremum of the expected loss over instances in dimension \(d\), suppressing \(\theta\). Let \(b_*\in(1,2)\) solve
\begin{equation}\label{eq:a}
 2(1+\theta(b_*-1))e^{b_*-1}=1+2b_*+\theta(b_*^2-1).
\end{equation}
The solution is unique, since the left side minus the right side changes sign on \((1,2)\) and has derivative \(2(1+\theta b_*)(e^{b_*-1}-1)>0\). Put
\begin{equation}\label{eq:par}
 a=b_*-1,\quad \alpha=e^{-a},\quad c_*=(1+2b_*+\theta b_*^2)^{-1},\quad
 p_*=\tfrac12(1-\theta c_*),\quad m_*=p_*(1-\alpha).
\end{equation}
In particular \(p_*\alpha=c_*(1+\theta(b_*-1))\). All these quantities are bounded away from zero uniformly in \(0\le\theta\le1\).

\begin{theorem}[Unique optimal step]\label{thm:one}
In every fixed dimension \(d\ge1\), and uniformly over all dimensions, \(\min_\pi\risk_d(\pi)=c_*\). The unique minimizer is
\begin{equation}\label{eq:law}
 \pi_*=p_*\delta_1+p_* e^{1-h}\mathbf 1_{(1,b_*)}(h)\,\dd h+
           (p_*\alpha+\theta c_*)\delta_{b_*}.
\end{equation}
There is a single instance on \(\R^2\) on which every real step has loss at least \(c_*\). The best deterministic step \(h_0\) satisfies
\[
 (h_0-1)^2(1+2h_0+\theta h_0^2)=1,\quad 1<h_0<2,
\]
and its worst-case loss is \((h_0-1)^2\). No deterministic rule does better, even if it chooses the step after seeing \(x_0\), \(f(x_0)\) and \(\nabla f(x_0)\), when no bound on the distance or the gap is given.
\end{theorem}

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
loss & deterministic & randomized & right endpoint \(b_*\) & mass at 1 & continuous mass \(m_*\)\\
\midrule
\(\grad\) & \(0.250000\) & \(0.212073\) & \(1.857677\) & \(0.500000\) & \(0.287927\)\\
\(\distgrad\)&\(0.171573\)&\(0.149874\)&\(1.583074\)&\(0.425063\)&\(0.187801\)\\
\bottomrule
\end{tabular}
\end{center}
For \(\grad\) the law is easy to sample: with probability \(1/2\) take step \(1\), and otherwise take \(1+\min(Z,a)\) with \(Z\sim\operatorname{Exp}(1)\). For \(\distgrad\) the endpoint instead solves \(e^{b_*-1}=1+b_*/2\). The theorem exhibits a strict separation between randomization and deterministic adaptivity at \(T=1\), which was observed for \(\grad\) in \cite[Section 1.1]{GSW}.

The proof has four parts. \Cref{sec:oneupper} proves the upper bounds. \Cref{sec:onescalar} gives a continuum of scalar lower bounds, which already prove that \(c_*\) is optimal in every dimension. \Cref{sec:oneplane} constructs the planar instance. \Cref{sec:rigidity} perturbs these instances to show that every nearly optimal law is close to \(\pi_*\), and this yields uniqueness.

\subsection{The upper bounds}\label{sec:oneupper}
Set \(L=1\), \(g=\nabla f(x_0)\), \(g_h=\nabla f(x_0-hg)\), \(F(h)=f(x_0-hg)-\val\), \(G(h)=\norm{g_h}^2\), and \(\mathcal N=(1-\theta)2F(0)+\theta R^2\). In particular \(\mathcal N\ge G(0)\).

\paragraph{The randomized step.}
Interpolation gives
\begin{equation}\label{eq:stepinterp}
 \frac{G(h)}2\le F(h)-F(0)+(h-\tfrac12)G(0)-F'(h).
\end{equation}
We integrate this against \(e^{1-h}\) on \([1,b_*]\), a density for which the terms in \(F\) telescope: the integral of \(e^{1-h}(F-F')\) is \(F(1)-\alpha F(b_*)\), and the integral of \(e^{1-h}(h-1/2)\) is \(3/2-(b_*+1/2)\alpha\). At the atom at \(1\) we use \(2F(1)+G(1)\le2F(0)-G(0)\), and for the mass \(p_*\alpha\) at \(b_*\) we use \(G(b_*)\le2F(b_*)\). This yields
\begin{align}
 \E_{\pi_*}G(H)
 &\le 2p_*\alpha F(0)+p_*[2-(2b_*+1)\alpha]G(0)+\theta c_*G(b_*)\notag\\
 &= c_*\big\{2(1-\theta)F(0)
       +\theta[2b_*F(0)+b_*(1-b_*)G(0)+G(b_*)]\big\}.\label{eq:upmixed}
\end{align}
The expression in square brackets is at most \(R^2\), since \(2F(0)\le2\ip{g}{x_0-\opt}-G(0)\) and \(G(b_*)\le\norm{x_0-\opt-b_*g}^2\). Hence \(\E_{\pi_*}G(H)\le c_*\mathcal N\).

\paragraph{The deterministic step.}
Take \(h=h_0\) and write \(\rho=h-1\), \(U=G(0)\), \(V=G(h)\), \(P=\ip{g}{g_h}\) and \(v=x_0-\opt\). Interpolation gives \(2F(0)\ge U+2V+2\rho P\), as well as \(\ip{g}{v}\ge U+V+\rho P\) and \(\ip{g_h}{v}\ge V+hP\). Expanding \(\norm{v-hg-g_h}^2\ge0\) and using these bounds we get
\[
 \mathcal N\ge (1-\theta \rho^2)U+[2+\theta(2h-1)]V+2\rho(1+\theta \rho)P .
\]
Cocoercivity gives \(\rho U+(1-\rho)P\ge V\). The defining equation for \(h_0\) implies
\((1-\theta \rho^2)/\rho=2\rho(1+\theta \rho)/(1-\rho)\), and substitution leaves \(\mathcal N\ge V/\rho^2\).

\paragraph{The deterministic lower bound.}
The unit quadratic forces loss \((1-h)^2\). The function with \(f(z)=z^2/2\) for \(z\le1\) and \(f(z)=z-1/2\) for \(z\ge1\), started at \(1+h\), forces loss \(1/(1+2h+\theta h^2)\) for \(h\ge0\). The larger of the two is minimized at \(h_0\), and the first suffices for \(h<0\). After a translation and a constant shift both tests present the same initial point, value and gradient, so a deterministic rule must answer them with the same step.

\subsection{A continuum of scalar lower bounds}\label{sec:onescalar}
Take the same quadratic with a linear tail, started at \(1+x\) for \(1\le x\le b_*\). Its squared gradient after a step \(H\) is \(\min\{1,1+x-H\}^2\), and its denominator is \(d_\theta(x)=1+2x+\theta x^2\). We average these tests, and the unit quadratic, with weights chosen to make the average flat on \([1,b_*]\). For any real \(h\), direct integration gives
\begin{equation}\label{eq:dualstep}
 (h-1)^2+\int_1^{b_*} e^{x-1}\min\{1,1+x-h\}^2\,\dd x
 = e^a-1+(1-h)_+^2+e^a(h-b_*)_+^2 .
\end{equation}
To verify it, note that the derivative of the left side vanishes between \(1\) and \(b_*\), and that outside this interval the expression is quadratic. The corresponding sum of denominators is
\[
 1+\int_1^{b_*}e^{x-1}d_\theta(x)\,\dd x
 =e^a[2b_*-1+\theta(b_*^2-2b_*+2)]-\theta=(e^a-1)/c_*,
\]
where the last equality is \eqref{eq:a}. Averaging \eqref{eq:dualstep} over any law of \(H\) proves the lower bound \(c_*\), already on the line.

The same computation constrains nearly optimal laws. Suppose \(\risk_d(\pi)\le c_*+\delta\) and write \(S(t)=\pi((t,\infty))\). The slack
\begin{equation}\label{eq:slackJ}
 J(x)=(c_*+\delta)d_\theta(x)-\E_\pi\min\{1,1+x-H\}^2
\end{equation}
is nonnegative, and by \eqref{eq:dualstep} and the nonnegative slack of the unit quadratic it satisfies
\begin{equation}\label{eq:scalarcost}
 \int_1^{b_*} J(x)\,\dd x+\E\dist(H,[1,b_*])^2\le C\delta.
\end{equation}
In the sense of distributions on \((1,b_*)\),
\begin{equation}\label{eq:J}
 J''(\dd x)=2\pi(\dd x)-2[S(x)-\theta(c_*+\delta)]\,\dd x .
\end{equation}
Indeed, at \(x=h\) the derivative of the squared minimum jumps down by two, and its ordinary second derivative is two for \(x<h\). Integrating against a \(C^2\) function \(\psi\) with compact support in \((1,b_*)\) we obtain
\begin{equation}\label{eq:second}
 \left|\int\psi\,\dd\pi-\int_1^{b_*}\psi(t)[S(t)-\theta c_*]\,\dd t\right|
 \le C\delta\norm{\psi''}_\infty ,
\end{equation}
where \(\norm{\psi}_\infty\le \norm{\psi''}_\infty\) because \(b_*-1<1\). For \(\delta=0\) this says that the density of \(\pi\) in the interior equals \(S-\theta c_*\), which forces it to be exponential. \Cref{sec:rigidity} gives a quantitative version that also identifies the atoms.

\subsection{A planar extremizer}\label{sec:oneplane}
We now construct one instance in the plane on which every step has loss at least \(c_*\). The objective is half the squared distance to a convex set minus a linear function, so its gradient is governed by metric projection. We choose the set so that the projections of the search ray trace a prescribed curve. The construction leaves enough freedom to perturb the curve later.

\paragraph{Curves that are projections.}
Write \(e=(1,0)\). For an absolutely continuous function \(D\) on \([0,b_*]\), set
\[
 U(h)=2\int_0^h D(t)\,\dd t,\qquad V(h)=\sqrt{U(h)-D(h)^2},\qquad
 q(h)=(D(h),V(h)),\qquad Y(h)=he-q(h).
\]
Assume that \(D(0)=0\), \(D(b_*)=1\), \(V(h)>0\) for \(h>0\), and almost everywhere
\begin{equation}\label{eq:geom}
 D'\le1,\qquad D'U\ge D^2.
\end{equation}
Let \(\mathcal K\) be the convex hull of \(Y([0,b_*])\). We claim that \(Y(h)\) is the projection of \(he\) onto \(\mathcal K\) for \(0<h\le b_*\). Indeed
\[
 Y'(t)=(1-D'(t))(1,-D(t)/V(t)),\qquad
 (D/V)'=(D'U-D^2)/V^3\ge0 .
\]
Consequently \(t\mapsto\ip{q(h)}{Y(t)}\) is nondecreasing up to \(h\) and nonincreasing afterwards. This computation is valid on every compact subinterval away from zero and extends by continuity, and its conclusion is the variational inequality that characterizes the projection. At \(h=0\) use \(Y(0)=0\). Moreover the first coordinate \(Y_1\) is nondecreasing, so \(e\) is an outward normal at \(Y(b_*)\), and the projection of \(he\) stays at \(Y(b_*)\) for \(h\ge b_*\).

\paragraph{The objective.}
Define
\begin{equation}\label{eq:plane}
 f(x)=\min_{y\in \mathcal K}\{\tfrac12\norm{x-y}^2-\ip{e}{y}\}
 =\tfrac12\dist(x+e,\mathcal K)^2-\ip e x-\tfrac12,\qquad x_0=-e .
\end{equation}
This function is convex, and \(\nabla f(x)=x-\operatorname{proj}_{\mathcal K}(x+e)\) is \(1\)-Lipschitz by firm nonexpansiveness of the projection. We have \(g=-e\), \(f(x_0)=1/2\) and \(\val=-\max_{y\in \mathcal K}y_1=1-b_*\). Take \(\opt=Y(b_*)\), so that
\begin{equation}\label{eq:curvedenom}
 2F(0)=2b_*-1,\qquad R^2=b_*^2+U(b_*)-1.
\end{equation}
The squared gradient after a step \(h\ge0\) is
\begin{equation}\label{eq:profile}
 G(h)=
 \begin{cases}
 1-2D(h)+U(h), &0\le h\le b_*,\\
 U(b_*)-1+(h-b_*)^2,& h\ge b_* .
 \end{cases}
\end{equation}
For \(h<0\), monotonicity of the gradient gives \(G(h)\ge1\).

\paragraph{The flat profile.}
Choose the baseline
\begin{equation}\label{eq:baseline}
 D_0(h)=
 \begin{cases}\alpha h,&0\le h\le1,\\
 \alpha e^{h-1},&1\le h\le b_* .
 \end{cases}
\end{equation}
On the first interval \(U_0=\alpha h^2\), and on the second \(U_0=2D_0-\alpha\). Therefore \(V_0>0\) away from zero, and \(D_0'U_0-D_0^2\) equals zero on the first interval and \(D_0(D_0-\alpha)\) on the second. Conditions \eqref{eq:geom} hold. The resulting profile on \(h\ge0\) is
\begin{equation}\label{eq:flat}
 G_0(h)=1-\alpha+
 \begin{cases}
  \alpha(h-1)^2,& 0\le h<1,\\
  0,&1\le h\le b_*,\\
  (h-b_*)^2,&h>b_* .
 \end{cases}
\end{equation}
By \eqref{eq:a}, \(1-\alpha=c_*[(1-\theta)(2b_*-1)+\theta(b_*^2+1-\alpha)]\), so the loss equals \(c_*\) on \([1,b_*]\) and exceeds it elsewhere. This is the planar lower bound promised in \cref{thm:one}, and \cref{fig:plane} shows the instance. It also follows that every optimal law is supported on \([1,b_*]\). In dimension one this follows from \eqref{eq:scalarcost}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\begin{scope}[x=6.0cm,y=1.27cm]
 \draw[->,grayblue] (0,0)--(.98,0) node[below] {\(Y_1\)};
 \draw[->,grayblue] (0,0)--(0,2.14);
 \node[anchor=south west] at (.01,1.94) {height above chord \((\times 100)\)};
 \draw[grayblue,densely dotted] (0,1)--(.37667,1);
 \node[left] at (0,1) {\(1\)};
 \node[below] at (.8576767,0) {\(a\)};
 \filldraw[fill=lake!9, draw=lake, thick] (0,0)--(0.5758536,1.528771)
--(0.5820029,1.545078)
--(0.5881028,1.561153)
--(0.5941530,1.576895)
--(0.6001528,1.592212)
--(0.6061017,1.607016)
--(0.6119992,1.621222)
--(0.6178447,1.634752)
--(0.6236377,1.647531)
--(0.6293775,1.659490)
--(0.6350636,1.670560)
--(0.6406955,1.680681)
--(0.6462725,1.689793)
--(0.6517941,1.697842)
--(0.6572596,1.704775)
--(0.6626685,1.710545)
--(0.6680201,1.715108)
--(0.6733139,1.718421)
--(0.6785491,1.720448)
--(0.6837252,1.721151)
--(0.6888416,1.720501)
--(0.6938976,1.718467)
--(0.6988924,1.715025)
--(0.7038256,1.710150)
--(0.7086964,1.703825)
--(0.7135041,1.696030)
--(0.7182481,1.686753)
--(0.7229277,1.675983)
--(0.7275421,1.663711)
--(0.7320908,1.649932)
--(0.7365729,1.634645)
--(0.7409877,1.617850)
--(0.7453346,1.599551)
--(0.7496128,1.579755)
--(0.7538215,1.558471)
--(0.7579601,1.535714)
--(0.7620277,1.511500)
--(0.7660235,1.485848)
--(0.7699469,1.458780)
--(0.7737971,1.430324)
--(0.7775731,1.400509)
--(0.7812743,1.369367)
--(0.7848999,1.336937)
--(0.7884490,1.303257)
--(0.7919207,1.268373)
--(0.7953143,1.232332)
--(0.7986290,1.195188)
--(0.8018638,1.156994)
--(0.8050179,1.117814)
--(0.8080905,1.077710)
--(0.8110806,1.036753)
--(0.8139874,0.995016)
--(0.8168100,0.952578)
--(0.8195475,0.909524)
--(0.8221988,0.865943)
--(0.8247633,0.821928)
--(0.8272398,0.777580)
--(0.8296274,0.733004)
--(0.8319252,0.688314)
--(0.8341322,0.643627)
--(0.8362475,0.599067)
--(0.8382700,0.554767)
--(0.8401987,0.510866)
--(0.8420327,0.467509)
--(0.8437708,0.424851)
--(0.8454122,0.383054)
--(0.8469557,0.342289)
--(0.8484003,0.302735)
--(0.8497448,0.264583)
--(0.8509884,0.228030)
--(0.8521297,0.193286)
--(0.8531678,0.160572)
--(0.8541016,0.130119)
--(0.8549298,0.102170)
--(0.8556514,0.076983)
--(0.8562653,0.054827)
--(0.8567702,0.035987)
--(0.8571649,0.020760)
--(0.8574484,0.009463)
--(0.8576194,0.002426)
--(0.8576767,0.000000)--cycle;
 \fill[rust] (.575854,1.528771) circle (1.3pt);
 \node[rust,below] at (.575854,1.48) {\(h=1\)};
 \node[anchor=north] at (.484,-.28) {(a) convex set in sheared coordinates};
\end{scope}
\begin{scope}[xshift=7.45cm,yshift=-1.76cm,x=2.42cm,y=11cm]
 \draw[grayblue,->] (-.05,.16)--(2.55,.16) node[below] {\(h\)};
 \draw[grayblue,->] (0,.16)--(0,.418);
 \draw[grayblue,dashed] (1,.16)--(1,.21207318) (1.857676674,.16)--(1.857676674,.21207318);
 \draw[lake,densely dotted] (0,.21207318)--(1,.21207318);
 \draw[thick,lake] plot[domain=0:1,samples=45,variable=\t] ({\t},{.21207318+.15620301*(\t-1)^2})
 -- (1.857676674,.21207318)
 plot[domain=1.857676674:2.475,samples=40,variable=\t] ({\t},{.21207318+.368276*(\t-1.857676674)^2});
 \draw[ultra thick,rust] (1,.21207318)--(1.857676674,.21207318);
 \node[anchor=east] at (0,.21207318) {\(c_*\)};
 \node[anchor=south west] at (.04,.366) {\(\norm{\nabla f(x_h)}^2/(2F(0))\)};
 \node[below] at (1,.16) {\(1\)};
 \node[below] at (1.857676674,.16) {\(b_*\)};
 \node[anchor=north] at (1.18,.132) {(b) loss on the same instance};
\end{scope}
\end{tikzpicture}
\caption{The planar extremizer \eqref{eq:plane} at \(\theta=0\). (a) The vertical displacement \(100(Y_2+Y_1\sqrt{1-\alpha}/a)\) of the boundary of \(\mathcal K\) from a chord, as a function of \(Y_1\). (b) The normalized loss after a step \(h\). It is constant on the entire support \([1,b_*]\) of the optimal random step and larger everywhere else.}
\label{fig:plane}
\end{figure}

\subsection{Nearly optimal laws are nearly exponential}\label{sec:rigidity}
The planar instance alone cannot distinguish between two laws supported on \([1,b_*]\). Perturbing the convex set supplies the missing information. In the plane this replaces the second derivative in \eqref{eq:second} by a Lipschitz bound on interior intervals.

\begin{lemma}[Local constraint]\label[lemma]{lem:local}
If \(d\ge2\), \(\risk_d(\pi)\le c_*+\delta\), \(0<w<a/2\), and \(\psi\) is a \(1\)-Lipschitz function on \(\R\) supported in \([1+w,b_*-w]\), then
\begin{equation}\label{eq:weak}
 \left|\int\psi\,\dd\pi-\int_1^{b_*}\psi(t) [S(t)-\theta c_*]\,\dd t\right|\le C\delta/w .
\end{equation}
\end{lemma}
\begin{proof}
Take \(D_\pm=D_0\pm\epsilon_0 w\psi\) with a sufficiently small absolute \(\epsilon_0>0\). We first verify that both functions are admissible, uniformly over \(w\) and \(\psi\), and then compare the two instances.

Up to \(1+w\) the construction is unchanged. On the support of the perturbation, \(1-D_0'\ge1-e^{-w}\ge w/2\). After \(1+w\), the baseline slack in the second condition of \eqref{eq:geom} is at least \(\alpha^2 w\), since \(e^w-1\ge w\). The changes in \(D\), \(D'\) and \(U\) are bounded almost everywhere by \(C\epsilon_0 w\), using \(\norm{\psi}_\infty\le1\). This preserves the two inequalities, including beyond the support, where \(D'\) is unchanged. Also \(U_0-D_0^2\) has a strictly positive minimum on \([1,b_*]\). Thus both objectives \eqref{eq:plane} are admissible.

For \(h\ge0\) their gradient profiles differ from the baseline by
\[
 \pm 2\epsilon_0 w\left(\int_0^h\psi(t)\,\dd t-\psi(h)\right),
\]
where \(\psi\) is extended by zero, including at \(h>b_*\). By \eqref{eq:curvedenom}, \(\mathcal N\) changes by \(\pm 2\theta\epsilon_0 w\int\psi\). At \(h<0\) both instances have \(G(h)\ge1\). Subtract \(c_*\mathcal N\) for each objective. The baseline difference is nonnegative, and the two new expected differences are at most \(C\delta\). Since the perturbation enters them with opposite signs, its expectation is at most \(C\delta\) in absolute value, and Fubini's theorem gives \eqref{eq:weak}. Whether an atom sits at an endpoint of an interval does not affect the Lebesgue integral.
\end{proof}

\begin{lemma}[Interior rigidity]\label[lemma]{lem:rigid}
Let \(r_0=\delta^{1/3}\) for sufficiently small \(\delta>0\). If \(\risk_d(\pi)\le c_*+\delta\) in any dimension, then
\[
 S(t)=p_*e^{1-t}+\theta c_*+O(r_0),\qquad 1+2r_0\le t\le b_*-2r_0 ,
\]
uniformly. The mass of this interior interval is \(m_*+O(r_0)\).
\end{lemma}
\begin{proof}
We turn \eqref{eq:second} into an integral equation for \(S\), solve it up to one constant, and determine the constant from the second moment.

For interior \(x<y\), approximate \(\mathbf 1_{(x,y]}\) from above and below by smooth cutoffs of width \(r_0\). The upper cutoff is one on \([x,y]\) and vanishes outside \([x-r_0,y+r_0]\). The lower one is supported in \([x,y]\) and equals one on \([x+r_0,y-r_0]\) if that interval is nonempty. Such cutoffs, with values in \([0,1]\) and second derivatives bounded by \(C/r_0^2\), are obtained by rescaling a fixed smooth transition at each end and multiplying. Applying \eqref{eq:second} and \(0\le S\le1\) gives
\begin{equation}\label{eq:volterra}
 S(x)-S(y)=\int_x^y [S(t)-\theta c_*]\,\dd t+O(r_0+\delta/r_0^2).
\end{equation}
The same upper cutoff at a single point bounds every interior atom by \(Cr_0\). Fix \(x=1+2r_0\) and let \(A=e^{x-1}(S(x)-\theta c_*)\). The function \(A e^{1-t}+\theta c_*\) satisfies \eqref{eq:volterra} without error. Subtracting and applying Gronwall's inequality gives \(S(t)=A e^{1-t}+\theta c_*+O(r_0)\) throughout the interval.

It remains to show that \(A=p_*+O(r_0)\). By \eqref{eq:dualstep}, the slack of the unit quadratic is itself at most \(C\delta\). Clamping \(H\) to \([1,b_*]\) changes the second moment about 1 by \(O(\sqrt\delta)\), by \eqref{eq:scalarcost}. Hence
\[
 c_*+O(\sqrt\delta)=\int_1^{b_*}2(t-1)S(t)\,\dd t .
\]
For the optimal law \eqref{eq:law} this identity holds with zero error, and \(S_*(t)=p_* e^{1-t}+\theta c_*\) in the interior. The two omitted strips have total length \(4r_0\), and \(\int_1^{b_*}2(t-1)e^{1-t}\,\dd t\) is uniformly positive. Subtraction gives the value of \(A\). The statement about the mass follows by subtracting the values of \(S\) at the two interior endpoints and accounting for an atom at an endpoint.
\end{proof}

\begin{proof}[Completion of the proof of \cref{thm:one}]
Only uniqueness remains. For a law attaining \(c_*\), let \(\delta\downarrow0\) in \cref{lem:rigid}. This determines the survival function in the interior of \([1,b_*]\). Together with the support in \([1,b_*]\), it determines both endpoint atoms.
\end{proof}

\subsection{Objective error and the role of dimension}\label{sec:oneobj}
The loss \(\gap\) behaves differently at \(T=1\): randomization does not help.
\begin{proposition}[One-step objective error]\label[proposition]{prop:obj}
For \(\gap\) the unique optimal one-step law is the point mass at \(3/2\) in every dimension. Its risk is \(1/4\). In dimension at least two, one instance has loss at least \(1/4+(h-3/2)^2/9\) for every \(h\).
\end{proposition}
\begin{proof}
Take \(h=3/2\) and write \(v=x_0-\opt\). Interpolation at the endpoint gives
\(F(h)\le\ip{g_h}{v}-\tfrac32\ip{g}{g_h}-\tfrac12G(h)\). Interpolating first at the initial point and then along the step gives
\(F(h)\le\ip{g}{v}-G(0)-\tfrac12G(h)-\tfrac12\ip{g}{g_h}\).
Adding the two bounds gives \(2F(h)\le\ip{g+g_h}{v}-\norm{g+g_h}^2\le R^2/4\).

For the lower bound take the unit quadratic started at 1 and the quadratic with a linear tail from \cref{sec:oneupper} started at 4. Their losses at any real step are \((1-h)^2\) and at least \((7-2h)/16\), respectively, where the second bound uses the supporting line on the linear tail. With weights \(1/9\) and \(8/9\), the weighted loss is at least \(1/4+(h-3/2)^2/9\). This proves uniqueness already for scalar tests. The orthogonal sum of \cref{sec:duality} realizes the weighted loss on one instance in dimension two.
\end{proof}

These examples show where the dimension enters \cref{thm:duality}. In one dimension, a selector that is given the whole instance can reach a minimizer in one step, by choosing \(h=L(x_0-\opt)/f'(x_0)\) when the denominator is nonzero. The clairvoyant value is then zero for all three losses, while every oblivious law has positive risk. In dimension two the instances above restore equality between hindsight and randomization, for one step and each of the three losses.

\section{Support size and entropy at one step}\label{sec:support}
The optimal law does not depend on the dimension, but the cost of approximating it does.
\begin{theorem}[Support and entropy]\label{thm:entropy}
Let \(j=2\) if \(d=1\), and \(j=1\) if \(d\ge2\). For every \(\theta\in[0,1]\),
\begin{align}
 \inf_{|\supp\pi|\le K}\risk_d(\pi)&=c_*+\Theta(K^{-j}),\label{eq:K}\\
 \inf_{\substack{\pi\ \mathrm{discrete}\\ \risk_d(\pi)\le c_*+\delta}} H_2(\pi)
 &=\frac{m_*}{j}\log_2(1/\delta)+O(1)\qquad(\delta\downarrow0).\label{eq:entropy}
\end{align}
The constants are uniform in \(\theta\) and \(d\), and the results for \(d\ge2\) also hold for the supremum over all dimensions.
\end{theorem}

The index \(j\) is the number of derivatives of the test function that the hard instances control, by \eqref{eq:second} for \(d=1\) and by \eqref{eq:weak} for \(d\ge2\). The lower bounds use this directly. The upper bound for \(d=1\) requires a separate argument, because a smooth test function is not available for every scalar objective.

\subsection{Lower bounds}\label{sec:supportlower}
Suppose \(\pi\) is discrete and \(\risk_d(\pi)\le c_*+\delta\). The idea is that atoms of mass much larger than \(\delta^{1/j}\) can carry little of the total mass, since a narrow test function placed on them would violate \eqref{eq:second} or \eqref{eq:weak}. Partition the interior into shells
\[
 I_w=\{t\in[1,b_*]: w\le\min(t-1,b_*-t)<2w\},
 \qquad w=2r_0,4r_0,8r_0,\ldots,\quad w\le a/2 ,
\]
and ignore empty shells. Write \(p_i\) for the masses of the atoms \(t_i\in I_w\), \(m_w\) for their total mass, and \(M_w(t)\) for the total mass in \(I_w\) of atoms of size at least \(t>0\). By \eqref{eq:volterra} and the bound on interior atoms, \(m_w\le Cw\) and every \(p_i\le Cr_0\).

\paragraph{Heavy atoms carry little mass.}
We claim that
\begin{equation}\label{eq:collision}
 M_w(t)\le \frac{C\delta}{w^{2-j}t^j}.
\end{equation}
Assume that heavy atoms exist. Take \(\rho=c_0 t\) for a sufficiently small absolute \(c_0>0\), so that \(2\rho\le w/2\). From the heavy atoms choose a maximal \(\rho\)-separated subset. At each selected point place a smooth bump with values in \([0,1]\) that equals one within distance \(\rho\) and vanishes beyond distance \(2\rho\). The sum \(\psi\) of these bumps is at least one on every heavy atom, and bounded overlap gives \(\norm{\psi^{(j)}}_\infty\le C\rho^{-j}\) for \(j=1,2\). Since at most \(M_w(t)/t\) centers were selected, \(\int\psi S\le4c_0 M_w(t)\). Apply \eqref{eq:second} when \(j=2\), or \cref{lem:local} at \(w/2\) after rescaling when \(j=1\). Absorbing \(4c_0 M_w(t)\) on the left proves \eqref{eq:collision}.

\paragraph{Support size.}
On a fixed interval strictly inside \((1,b_*)\), such as \([1+a/4,1+a/2]\), the same bound holds with the factor \(w\) replaced by a constant. The mass of this interval is bounded below by \cref{lem:rigid}. For \(t=C_1\delta^{1/j}\) with a sufficiently large constant \(C_1\), atoms smaller than \(t\) must therefore carry a positive constant mass. This gives \(K\ge c\delta^{-1/j}\), which is the lower bound in \eqref{eq:K}.

\paragraph{Entropy.}
Put \(t_0=\delta^{1/j}\). Integrating the upper tail of the logarithm of the mass in each shell and using \eqref{eq:collision} gives
\begin{align*}
 \sum_{t_i\in I_w} p_i\log_+(p_i/t_0)
 &\le \int_0^\infty\min\{m_w,Cw^{j-2}e^{-jv}\}\,\dd v\\
 &\le C m_w(1+|\log w|+|\log m_w|),
\end{align*}
where shells of zero mass are omitted. The last bound sums to \(O(1)\), since \(m_w\le Cw\) and the widths are dyadic. The shells carry mass \(m_*+O(r_0)\), so their entropy in bits is at least
\[
 (m_*+O(r_0))\log_2(1/t_0)-O(1)
   =\frac{m_*}{j}\log_2(1/\delta)-O(1).
\]
This proves the lower bound in \eqref{eq:entropy}.

\subsection{Upper bounds}\label{sec:supportupper}
For \cref{thm:entropy} we keep the two atoms of \eqref{eq:law} and discretize the continuous part.

\paragraph{Dimension at least two.}
Round the continuous part to \(n\) cells of equal width. On \([1,b_*]\), \(G(h)/\mathcal N\) has Lipschitz constant at most \(2(1+b_*)\), since \(\norm{g}^2\le \mathcal N\), so rounding costs \(O(1/n)\) in risk. With exactly \(B\) fair coins, rounding the entire law to equal-probability quantiles gives excess \(O(2^{-B})\), because the mean absolute displacement is at most the sum of the widths of the quantile bins divided by \(2^B\).

\paragraph{Dimension one: the available slack.}
On the line we prove the stronger bound \(O(n^{-2})\). The gradient need not be differentiable in \(h\), so second-order quadrature does not apply directly. We show instead that wherever the gradient is irregular, the upper bound \eqref{eq:upmixed} has slack that pays for the quadrature error. We may take \(g\ne0\). Write
\[
 z(h)=1-\frac{f'(x_0-hg)}{g},\qquad u=z'\quad\text{almost everywhere}.
\]
Then \(z(0)=0\), \(0\le u\le1\) by convexity and smoothness, and \(G(h)/G(0)=(1-z(h))^2\). The slack in \eqref{eq:stepinterp} divided by \(G(0)\) is
\[
 \int_0^h z(t)\,\dd t-\tfrac12 z(h)^2=\int_0^h z(t)(1-u(t))\,\dd t.
\]
Let \(r_\star=(x_0-\opt)/g\), so that \(r_\star\ge1\) and \(z(r_\star)=1\). Define
\[
 A=\int_1^{b_*}(b_*-t)z(t)(1-u(t))\,\dd t,\qquad
 A'=\int_1^{\min(b_*,r_\star)} z(t)(1-u(t))\,\dd t .
\]
The argument for \eqref{eq:upmixed} in fact proves, for an absolute \(\gamma>0\),
\begin{equation}\label{eq:energy}
 \E_{\pi_*}G(H)\le c_*\mathcal N-\gamma G(0)(A+\theta A').
\end{equation}
Indeed, by Fubini's theorem the integrated interpolation slack contributes at least \(2p_*\alpha G(0)A\). For the second term, the support inequality at the initial point has slack
\[
 \frac{g(x_0-\opt)-G(0)/2-F(0)}{G(0)}
 =\int_0^{r_\star} z(t)(1-u(t))\,\dd t \ge A',
\]
which occurs in \eqref{eq:upmixed} with coefficient \(2\theta c_* b_*\).

\paragraph{Dimension one: a graded partition.}
For \(n\ge2\), partition \([1,b_*]\) into strips \(w/2\le b_*-t\le w\) with \(w=a, a/2,a/4,\ldots\), and stop when the uncovered interval has length at most \(n^{-2}\). Divide each strip into \(\ce{w/(2h_w)}\) equal cells of length at most \(h_w=w^{3/4}/n\), and use one cell on the uncovered interval. There are \(O(n)\) cells, since \(\sum_w w^{1/4}<\infty\) uniformly and the number of strips is \(O(\log n)\). Put the continuous mass of each cell at its conditional mean.

On a cell \(I_i\) of length \(l_i\), let \(a_i=\int_{I_i}u\), \(b_i=\int_{I_i}(1-u)\) and \(v_i=\min(a_i,b_i)\). The absolute quadrature error for \((1-z)^2\), including the mass of the cell, is at most
\begin{equation}\label{eq:cell}
 C(l_i v_i+l_i^3).
\end{equation}
Indeed, \(z\) varies by at most \(a_i\) on the cell, which gives the bound \(Cl_i a_i\). Alternatively, replace \(z\) by the line of slope one that agrees with it at the left endpoint, with uniform error at most \(b_i\) and cost at most \(Cl_i b_i\). For the resulting quadratic the constant and linear parts integrate exactly, and the second-order error is at most \(Cl_i^3\), since the continuous density is bounded.

\paragraph{Dimension one: the slack pays for the error.}
Order the cells of one strip by increasing argument. Since \(z(t)\) dominates the accumulated \(u\) over previous cells, the contribution \(A_w\) of the strip to \(A\) satisfies
\[
 A_w\ge\frac w2\sum_{i<k}a_i b_k
 \ge\frac w4\left[\left(\sum_i v_i\right)^2-h_w\sum_i v_i\right].
\]
Consequently \(\sum_i v_i\le h_w+2\sqrt{A_w/w}\). Summing \eqref{eq:cell} over the strip costs at most \(C(h_w^2+h_w\sqrt{A_w/w})\), and the final uncovered interval costs \(O(n^{-2})\) by boundedness. Since \(\sum_w w^{1/2}=O(1)\), the Cauchy--Schwarz inequality bounds the total absolute error by
\[
 C\big(n^{-2}+n^{-1}\sqrt A\big).
\]
Combine this with \eqref{eq:energy} and complete the square in \(\sqrt A\). The excess in the expected squared gradient is at most \(C G(0)/n^2\). Division by \(\mathcal N\ge G(0)\) gives the claim.

In both dimensions the constructions use \(O(n)\) points. Their entropy is at most a constant plus \(m_*\log_2 n\), by first encoding which of the two endpoint atoms or the continuous part occurs. Choosing \(n\asymp\delta^{-1/j}\) completes the proof of \cref{thm:entropy}.

\section{A fixed number of fair coins at one step}\label{sec:fair}
A string of \(B\) fair coins selects among at most \(2^B\) steps, and it also forces every probability to be a multiple of \(2^{-B}\). On the line this second restriction changes the order of the excess at one end of the family \eqref{eq:mix}.

\begin{theorem}[Probability grid]\label{thm:fair}
Let \(n=2^B\), and let \(V_{n,d}\) be the infimum of \(\risk_d\) over laws sampled using at most \(B\) independent fair coins. Uniformly in \(\theta\in[0,1]\),
\begin{equation}\label{eq:grid}
 V_{n,d}-c_*\ \asymp\
 \begin{cases}
 n^{-2}\big(1+\log_+(1/(\theta+n^{-1/2}))\big),& d=1,\\
 n^{-1},& d\ge2 .
 \end{cases}
\end{equation}
In particular, for scalar \(\grad\) the excess is \(\Theta((1+B)4^{-B})\), whereas for scalar \(\distgrad\) it is \(\Theta(4^{-B})\).
\end{theorem}

The statement for \(d\ge2\) follows from \cref{thm:entropy} and the quantile rounding of \cref{sec:supportupper}. For \(d=1\) we prove the more general version in which each atom is a multiple of \(q=1/n\) for any integer \(n\). The logarithm counts the distance scales on which the interpolation slack degenerates towards the right endpoint. We write \(w(t)=b_*-t\) and \(L_q=1+\log_+(1/(\theta+\sqrt q))\).

\subsection{Lower bound: every distance scale costs \texorpdfstring{\(q^2\)}{q squared}}\label{sec:fairlower}
We may assume that \(q\) is small and that \(0<\delta=\risk_1(\pi)-c_*\le q^2 L_q\). \Cref{thm:entropy} already gives \(\delta\gtrsim q^2\). We show that the slack \(J\) from \eqref{eq:slackJ} has integral at least a constant times \(q^2\) on each of a family of dyadic strips, and then use \eqref{eq:scalarcost}.

\paragraph{Perturbing the scalar tests.}
For \(1<x<b_*\), the scalar test used in \eqref{eq:slackJ} has derivative along the search ray equal to \(1-z_x(h)\), with \(z_x(h)=(h-x)_+\). Replace \(z_x\) by \(z_x+\chi\), where \(\chi\ge0\) is supported in \((1,b_*)\), is absolutely continuous, and has slope in \([0,1]\) before \(x\) and in \([-1,0]\) after \(x\). The new derivative is still nonincreasing and \(1\)-Lipschitz as a function of the step, and integrating it in the spatial variable defines a convex smooth objective with the same starting gradient. The minimizer is unchanged as well, since the derivative does not change at \(h=1+x>b_*\). The initial gap decreases by \(\int\chi\), and the initial distance stays fixed. Applying the risk bound to this objective and using \(1-z_x\le1\) gives
\begin{equation}\label{eq:tentrestr}
 J(x)\ge 2\left((c_*+\delta)(1-\theta)\int\chi-\int\chi\,\dd\pi\right).
\end{equation}

\paragraph{A tent with notches at the atoms.}
Take a strip \(I=\{x:w\le w(x)\le2w\}\) with \(\theta+\sqrt q\le w\le w_0\) for a small absolute \(w_0\). Set \(l=\varepsilon q/w\), where \(\varepsilon>0\) is small and fixed first. By making \(w_0\) small enough we can assume \(l\le w/8\) and \(r=q/10\le l/8\). At every \(x\in I\) put
\[
 T_x(t)=\tfrac12(l-|t-x|)_+,\quad
 E_x=\supp\pi\cap[x-l/2,x-l/4],\quad
 D_x(t)=\tfrac14\big(r-\dist(t,E_x)\big)_+ ,
\]
with \(D_x=0\) if \(E_x\) is empty. Then \(\chi=T_x-D_x\) is admissible, because \(D_x\) is supported inside the increasing half of the tent, has slope at most \(1/4\) in modulus, and has height at most \(r/4\). Each atom has mass at least \(q\), so the notches gain
\[
 \int D_x\,\dd\pi-(c_*+\delta)(1-\theta)\int D_x
 \ge \tfrac r4\pi(E_x)-\tfrac{r^2}4\#E_x\ge c q\,\pi(E_x).
\]
For the unmodified tent, use \eqref{eq:J} and \(T_x''=(\delta_{x-l}+\delta_{x+l})/2-\delta_x\). Double integration by parts is valid by smoothing the tent, since \(J\) is continuous. The term \(J(x)\) cancels from \eqref{eq:tentrestr}, which gives
\[
 \tfrac12[J(x-l)+J(x+l)]
 \ \ge\ 2\int T_x(t)[c_*+\delta-S(t)]\,\dd t+c q\,\pi(E_x)
 \ \ge\ -C w l^2+c q\,\pi(E_x).
\]
The last inequality follows from \cref{lem:rigid}, \(S_*(b_*-)=c_*(1+\theta b_*)\), and \(\delta^{1/3}=o(\sqrt q)\).

\paragraph{Summing over scales.}
The middle half of \(I\) carries probability at least \(c w\), again by \cref{lem:rigid}, since the interior density of the optimal law is bounded below. Each atom there belongs to \(E_x\) for a set of \(x\in I\) of length \(l/4\). Integrating the last display over \(I\) shows that on the strip enlarged by \(l\) at each end,
\[
 \int J\ \ge\ c q l w-Cw^2l^2=(c\varepsilon-C\varepsilon^2)q^2 .
\]
Fix \(\varepsilon\) so that the coefficient is positive. The enlarged strips for dyadic \(w\) have bounded overlap. Summing over them and using \eqref{eq:scalarcost}, together with \(\delta\gtrsim q^2\) when there are few strips, proves \(\delta\gtrsim q^2L_q\).

\subsection{Upper bound: directed rounding}\label{sec:fairupper}
For the upper bound we round the survival function of the optimal law to the grid. The direction in which probability errors are moved matters: an excess at a later point must be paired with a deficit at an earlier one, because only then can the slack in \eqref{eq:energy} pay for it. Write \(S_*(t)=p_*e^{1-t}+\theta c_*\) on the open interval \(I=(1,b_*)\), extended by its one-sided limits at the endpoints.

\begin{lemma}[Directed rounding]\label[lemma]{lem:roundgrid}
Given any fixed \(\sigma>0\), for all sufficiently small \(q=1/n\) there is a nonincreasing function \(S_q\) with values in \([0,1]\cap q\mathbb Z\) on \(I\) with the following property. Write \(e=S_q-S_*\). There exist \(k(s,t)\ge0\) on \(s<t\) in \(I\) and a remainder \(r\) such that almost everywhere
\begin{align}
 e(t)&=\int_{s<t}k(s,t)\,\dd s-\int_{v>t}k(t,v)\,\dd v+r(t),\label{eq:div}\\
 0\le k(s,t)&\le \sigma(w(t)+\theta),\quad
 \int_{s<t}k(s,t)\,\dd s\le Cq,\quad \norm e_\infty\le Cq,\label{eq:capacity}\\
 \int_I|r|&\le Cq^2,\qquad \iint_{s<t}(t-s)k(s,t)\,\dd s\,\dd t\le Cq^2 L_q .
 \label{eq:costgrid}
\end{align}
The constants may depend on \(\sigma\) only.
\end{lemma}

Here \(k(s,t)\) is the rate at which a deficit at \(s\) is paired with an excess at \(t>s\). \Cref{sec:roundproof} constructs \(S_q\) and \(k\) on a partition of \(I\) that is graded towards \(b_*\).

\begin{proof}[Proof of \cref{thm:fair}, upper bound for \(d=1\)]
Use the grid survival function of \cref{lem:roundgrid}, extended by one to the left of 1 and by zero from \(b_*\) onwards. Its jumps define the required law. In the scalar notation of \eqref{eq:energy}, integrating the derivative of \((1-z)^2\) shows that the error in the expected value of \(G/G(0)\) relative to \(\pi_*\) is
\begin{equation}\label{eq:gridloss}
 -2\int_I u e+2\int_I z e-2\int_I z(1-u)e .
\end{equation}
We bound the three terms in the order second, third, first. For the second, \(\left|\int z e\right|\le Cq^2 L_q\) by \eqref{eq:div} and \eqref{eq:costgrid}, since \(z\) is \(1\)-Lipschitz and bounded. For the third,
\[
 \left|\int z(1-u)e\right|\le \sigma A+C_\sigma q^2,
\]
because \(Cq\le \sigma w(t)\) outside a terminal interval of length \(Cq/\sigma\), whose contribution is \(O_\sigma(q^2)\).

For the first term, \(0\le u\le1\) implies \(u(t)-u(s)\ge-u(s)(1-u(t))\). Hence
\[
 -\int u e\le \iint_{s<t} k(s,t)u(s)(1-u(t))\,\dd s\,\dd t+Cq^2 .
\]
Up to \(t=r_\star\), use \(k(s,t)\le\sigma(w(t)+\theta)\) and \(\int_1^t u(s)\,\dd s\le z(t)\). This part costs at most \(\sigma(A+\theta A')\). Beyond \(r_\star\) we have \(z(t)\ge1\), so the bound \(Cq\) on the incoming integral and the same argument on a terminal interval give at most \(\sigma A+C_\sigma q^2\).

Substitute these bounds in \eqref{eq:gridloss}. With a fixed choice \(6\sigma<\gamma\), the terms with \(A\) and \(A'\) are absorbed by \eqref{eq:energy}, and the excess is \(O(q^2L_q)\) after division by \(\mathcal N\). All smallness thresholds are absolute once \(\sigma\) is fixed, and bounded \(n\) is covered by adjusting constants.
\end{proof}

\section{Related work}\label{sec:related}
\paragraph{Stepsize schedules and their limits.}
For quadratic functions, schedules derived from Chebyshev polynomials \cite{Young} match the rate \(T^{-2}\) of momentum methods \cite{NY,Nesterov,Nem92}. For smooth convex functions, Altschuler's thesis \cite{Alt} studied acceleration by stepsizes alone, and performance estimation \cite{DT,KF16,THG} made the worst-case analysis of short schedules systematic, including computer-assisted searches \cite{DVR}. Fractal schedules were studied in \cite{AGZ}. Improvements over constant stepsizes came from long steps \cite{GSW23,G24} and from the silver schedule \cite{AP1,AP}. Later work extended them to gradient norms, to every horizon and to optimal compositions \cite{GSW25,Comp,ZJ}, and to guarantees at all times \cite{KS,ZLDC}. Lower bounds for predetermined schedules developed rapidly in the course of 2026 \cite{MC,JCY,YL,HC}. They culminated in the sharp theorem of Jeong and Hong \cite{JH}, whose counting estimate is an ingredient of our lower bound. Bell \cite{Bell} shows that the silver exponent is optimal only when the dimension is unrestricted.

\paragraph{Randomized and adaptive stepsizes.}
Altschuler and Parrilo \cite{APrand} accelerate gradient descent on separable functions by drawing inverse stepsizes independently from the arcsine law. Divilkovskiy \cite{D} and Grimmer, Shu and Wang \cite{GSW} pass the silver exponent on general smooth convex functions. The former bounds the number of function values that suffices for a given gain, and the latter ask how deterministic and randomized schemes compare. Comparisons between different random outcomes appear in \cite{GSW} and, in the block form that we use, in \cite{Z}, which reaches exponent \(1.3\). Adaptive rules for the length of a gradient step have a long history, for example the methods of Barzilai and Borwein \cite{BB} and of Malitsky and Mishchenko \cite{MM}. Our lower bound applies to an adaptive rule whenever its decisions select from a finite menu.

\paragraph{Oblivious algorithms and the cost of randomness.}
Oracle lower bounds for first-order methods without restrictions on the update go back to Nemirovsky and Yudin \cite{NY}, and Drori \cite{Drori} determined the exact minimax value. Arjevani and Shamir \cite{AS} study methods whose stepsizes are chosen independently of the function, which corresponds to one schedule in our terminology. The equality of hindsight and randomization in \cref{thm:duality} is a minimax principle in the sense of Yao \cite{Yao}, with the additional feature that a prior over instances is itself an instance. The number of coins behaves differently here than in communication complexity, where Newman \cite{Newman} shows that \(O(\log n)\) shared random bits suffice for inputs of \(n\) bits, up to a small increase of the error. That argument samples a few seeds and takes a union bound over the inputs. By \cref{thm:lower}, no choice of polynomially many seeds preserves a polynomial gain over the silver rate. At one step, our approximation problem resembles the quantization of a probability distribution \cite{GL}, with a risk that is defined by hard instances and not by a fixed metric.

\section{Conclusion and discussion}\label{sec:conclusion}
Adaptivity and randomization are different capabilities. For the stepsizes of gradient descent, our results suggest regarding both as ways to index a list of schedules, and regarding the length of that list as the quantity that limits the rate. The logarithmic dependence is what makes this view informative. A polynomially long list improves on a single schedule by at most a power of \(\log T\), and this remains true if the best entry is revealed for free. What an algorithm observes affects how well it uses its bits, but it does not compensate for a lack of them.

The lower bound also describes what a fast oblivious method must look like. A single schedule can match the rate \(T^{-2}\) on all quadratics \cite{Young}, and our hard instance is a quadratic. The two facts are compatible because every schedule that does well on this quadratic is exponentially unstable on some other convex function. A fast method is thus a mixture of schedules nearly all of which would be unusable on their own, and it is safe only because each instance is bad for few of them. Bits of choice pay for this protection. The same trade-off between the stability of the components and the performance of the mixture may appear in other settings in which a fixed algorithm is limited by its worst instance, and a common test in the sense of \cref{thm:common} is a way to quantify it.

\paragraph{Scope.}
The theorems concern updates along the current gradient, as in \eqref{eq:GD}, and do not cover momentum. They are uniform in the dimension, and \cref{sec:dimension} describes what changes when the dimension is prescribed. The algorithms are analyzed in exact arithmetic. The randomized bound \((1.27/T)^{1.34}\) is explicit and holds from \(T=10\) onwards, while the guarantee of the deterministic algorithm is asymptotic. With the constants of \cref{sec:budget} it makes its first binary decision only when \(\min\{T,B\}\ge12678\). We have not optimized these constants.

\paragraph{Open questions.}
The thresholds in \cref{cor:threshold} are sharp, and the exponents are not.

\begin{question}\label[question]{q:exponent}
What is the best exponent attainable with \(B=T\) bits, or with \(B=T^\eta\)?
\end{question}
At \(\eta=1\) it lies between \(1.34\) and \(2\). On the side of the lower bound, \cref{lem:reduce} replaces all short steps by a power of one linear factor and retains only a residual polynomial. The universal test that follows is a quadratic, which cannot detect the order of the steps. An improvement would have to use information that the residual polynomial discards, and therefore a common instance that is not quadratic. On the side of the algorithms, larger trees can be searched by the same semidefinite program, and we do not know the limit of this approach.

\begin{question}\label[question]{q:adaptive}
Can a deterministic policy attain the exponent \(1.34\), or, more generally, the best exponent of an oblivious law?
\end{question}
The deterministic proof combines prefixes of one executed trajectory, whereas the randomized proof compares endpoints on incompatible branches. At one step the values of the two models differ for the gradient losses, by \cref{thm:one}, and agree for \(\gap\), by \cref{prop:obj}. Whether a difference appears in the exponent is open. A separation would show that information and randomness, although limited by the same resource, do not use it equally well.

\begin{question}\label[question]{q:law}
What is the structure of the optimal oblivious law for \(T\ge2\), and how many coins does it take to approach it?
\end{question}
For \(T=1\) and the gradient losses the optimal law is unique and partly continuous, and its approximation cost depends on the dimension. There the entropy that is needed and the length of a coin string already have different leading constants. For general \(T\), \cref{prop:approx} bounds the number of coins for a fixed relative accuracy by \(O(T^2)\), and we do not know whether \(O(T)\) coins suffice.

\paragraph{Use of generative AI and status of verification.}
This manuscript is an AI-generated research draft. Its proofs have not undergone independent peer review or end-to-end formal verification. Parts of the argument are checked in Lean and by exact rational arithmetic, and \cref{sec:checks} states which parts.

\bibliographystyle{alphaurl}
\bibliography{refs}

\begin{thebibliography}{GSW25b}

\bibitem[AGZ21]{AGZ}
Naman Agarwal, Surbhi Goel, and Cyril Zhang.
\newblock Acceleration via fractal learning rate schedules.
\newblock In {\em ICML}, 2021.
\newblock URL: \url{https://arxiv.org/abs/2103.01338}.

\bibitem[Alt18]{Alt}
Jason~M. Altschuler.
\newblock Greed, hedging, and acceleration in convex optimization.
\newblock Master's thesis, Massachusetts Institute of Technology, 2018.

\bibitem[AP24]{APrand}
Jason~M. Altschuler and Pablo~A. Parrilo.
\newblock Acceleration by random stepsizes: Hedging, equalization, and the
  arcsine stepsize schedule.
\newblock {\em arXiv preprint arXiv:2412.05790}, 2024.
\newblock URL: \url{https://arxiv.org/abs/2412.05790}.

\bibitem[AP25a]{AP1}
Jason~M. Altschuler and Pablo~A. Parrilo.
\newblock Acceleration by stepsize hedging: Multi-step descent and the silver
  stepsize schedule.
\newblock {\em Journal of the ACM}, 2025.
\newblock URL: \url{https://doi.org/10.1145/3708502}.

\bibitem[AP25b]{AP}
Jason~M. Altschuler and Pablo~A. Parrilo.
\newblock Acceleration by stepsize hedging: Silver stepsize schedule for smooth
  convex optimization.
\newblock {\em Mathematical Programming}, 2025.
\newblock URL: \url{https://doi.org/10.1007/s10107-024-02164-2}.

\bibitem[AS16]{AS}
Yossi Arjevani and Ohad Shamir.
\newblock On the iteration complexity of oblivious first-order optimization
  algorithms.
\newblock In {\em ICML}, 2016.
\newblock URL: \url{https://arxiv.org/abs/1605.03529}.

\bibitem[BB88]{BB}
Jonathan Barzilai and Jonathan~M. Borwein.
\newblock Two-point step size gradient methods.
\newblock {\em IMA Journal of Numerical Analysis}, 1988.

\bibitem[Bel26]{Bell}
Logan Bell.
\newblock The optimal stepsize rate of gradient descent depends on the
  dimension.
\newblock Preprint, 2026.
\newblock URL:
  \url{https://www.primalspace.me/papers/gradient-descent-dimension-gaps/optimal-stepsize-rate.pdf}.

\bibitem[Bil99]{Billingsley}
Patrick Billingsley.
\newblock {\em Convergence of Probability Measures}.
\newblock Wiley, second edition, 1999.

\bibitem[Div26]{D}
Maxim Divilkovskiy.
\newblock Adaptive gradient descent breaks the silver rate.
\newblock {\em arXiv preprint arXiv:2612.38130}, 2026.
\newblock URL: \url{https://arxiv.org/abs/2612.38130}.

\bibitem[Dro17]{Drori}
Yoel Drori.
\newblock The exact information-based complexity of smooth convex minimization.
\newblock {\em Journal of Complexity}, 2017.
\newblock URL: \url{https://doi.org/10.1016/j.jco.2016.11.001}.

\bibitem[DT14]{DT}
Yoel Drori and Marc Teboulle.
\newblock Performance of first-order methods for smooth convex minimization: A
  novel approach.
\newblock {\em Mathematical Programming}, 2014.
\newblock URL: \url{https://doi.org/10.1007/s10107-013-0653-0}.

\bibitem[DVR24]{DVR}
Shuvomoy {Das Gupta}, Bart P.~G. {Van Parys}, and Ernest~K. Ryu.
\newblock Branch-and-bound performance estimation programming: A unified
  methodology for constructing optimal optimization methods.
\newblock {\em Mathematical Programming}, 2024.
\newblock URL: \url{https://doi.org/10.1007/s10107-023-01973-1}.

\bibitem[GL00]{GL}
Siegfried Graf and Harald Luschgy.
\newblock {\em Foundations of Quantization for Probability Distributions}.
\newblock Springer, 2000.

\bibitem[Gri24]{G24}
Benjamin Grimmer.
\newblock Provably faster gradient descent via long steps.
\newblock {\em SIAM Journal on Optimization}, 2024.
\newblock URL: \url{https://doi.org/10.1137/23M1588408}.

\bibitem[GSW23]{GSW23}
Benjamin Grimmer, Kevin Shu, and Alex~L. Wang.
\newblock Accelerated gradient descent via long steps.
\newblock {\em arXiv preprint arXiv:2309.09961}, 2023.
\newblock URL: \url{https://arxiv.org/abs/2309.09961}.

\bibitem[GSW25a]{GSW25}
Benjamin Grimmer, Kevin Shu, and Alex~L. Wang.
\newblock Accelerated objective gap and gradient norm convergence for gradient
  descent via long steps.
\newblock {\em INFORMS Journal on Optimization}, 2025.
\newblock URL: \url{https://doi.org/10.1287/ijoo.2024.0057}.

\bibitem[GSW25b]{Comp}
Benjamin Grimmer, Kevin Shu, and Alex~L. Wang.
\newblock Composing optimized stepsize schedules for gradient descent.
\newblock {\em Mathematics of Operations Research}, 2025.
\newblock URL: \url{https://arxiv.org/abs/2410.16249}.

\bibitem[GSW26]{GSW}
Benjamin Grimmer, Kevin Shu, and Alex~L. Wang.
\newblock On randomization in smooth convex optimization and beating the silver
  exponent.
\newblock {\em arXiv preprint arXiv:2612.42935}, 2026.
\newblock URL: \url{https://arxiv.org/abs/2612.42935}.

\bibitem[HC26]{HC}
H.~He and G.~Cheng.
\newblock Optimal polynomial exponents of gradient descent with arbitrary real
  stepsizes.
\newblock SSRN preprint 7569138, 2026.

\bibitem[JCY26]{JCY}
M.~Jung, H.~Cho, and C.~Yun.
\newblock Stronger lower bounds for (non-)anytime acceleration of gradient
  descent.
\newblock {\em arXiv preprint arXiv:2609.04032}, 2026.
\newblock URL: \url{https://arxiv.org/abs/2609.04032}.

\bibitem[JH26]{JH}
Yechan Jeong and Youngjoon Hong.
\newblock Silver rate is sharp for gradient descent.
\newblock {\em arXiv preprint arXiv:2611.30100}, 2026.
\newblock URL: \url{https://arxiv.org/abs/2611.30100}.

\bibitem[KF16]{KF16}
Donghwan Kim and Jeffrey~A. Fessler.
\newblock Optimized first-order methods for smooth convex minimization.
\newblock {\em Mathematical Programming}, 2016.
\newblock URL: \url{https://doi.org/10.1007/s10107-015-0949-3}.

\bibitem[KS24]{KS}
Guy Kornowski and Ohad Shamir.
\newblock Open problem: Anytime convergence rate of gradient descent.
\newblock In {\em COLT}, 2024.

\bibitem[MC26]{MC}
Jianhao Ma and Yuxin Chen.
\newblock A lower bound for stepsize-based acceleration of gradient descent.
\newblock {\em arXiv preprint arXiv:2608.10418}, 2026.
\newblock URL: \url{https://arxiv.org/abs/2608.10418}.

\bibitem[MM20]{MM}
Yura Malitsky and Konstantin Mishchenko.
\newblock Adaptive gradient descent without descent.
\newblock In {\em ICML}, 2020.
\newblock URL: \url{https://arxiv.org/abs/1910.09529}.

\bibitem[Nem92]{Nem92}
Arkadi~S. Nemirovsky.
\newblock Information-based complexity of linear operator equations.
\newblock {\em Journal of Complexity}, 1992.
\newblock URL: \url{https://doi.org/10.1016/0885-064X(92)90013-2}.

\bibitem[Nes83]{Nesterov}
Yurii~E. Nesterov.
\newblock A method of solving a convex programming problem with convergence
  rate {$O(1/k^2)$}.
\newblock {\em Doklady Akademii Nauk SSSR}, 1983.

\bibitem[New91]{Newman}
Ilan Newman.
\newblock Private vs. common random bits in communication complexity.
\newblock {\em Information Processing Letters}, 1991.
\newblock URL: \url{https://doi.org/10.1016/0020-0190(91)90157-D}.

\bibitem[NY83]{NY}
Arkadi~S. Nemirovsky and David~B. Yudin.
\newblock {\em Problem Complexity and Method Efficiency in Optimization}.
\newblock Wiley, 1983.

\bibitem[THG17]{THG}
Adrien~B. Taylor, Julien~M. Hendrickx, and Fran{\c{c}}ois Glineur.
\newblock Smooth strongly convex interpolation and exact worst-case performance
  of first-order methods.
\newblock {\em Mathematical Programming}, 2017.
\newblock URL: \url{https://doi.org/10.1007/s10107-016-1009-3}.

\bibitem[Yao77]{Yao}
Andrew Chi-Chih Yao.
\newblock Probabilistic computations: Toward a unified measure of complexity.
\newblock In {\em FOCS}, 1977.
\newblock URL: \url{https://doi.org/10.1109/SFCS.1977.24}.

\bibitem[YL26]{YL}
Yuhan Ye and Kaizhao Liu.
\newblock Silver rate is (almost) optimal for gradient descent.
\newblock {\em arXiv preprint arXiv:2609.09152}, 2026.
\newblock URL: \url{https://arxiv.org/abs/2609.09152}.

\bibitem[You53]{Young}
David Young.
\newblock On {Richardson's} method for solving linear systems with positive
  definite matrices.
\newblock {\em Journal of Mathematics and Physics}, 1953.
\newblock URL: \url{https://doi.org/10.1002/sapm1953321243}.

\bibitem[Zha26]{Z}
Aitian Zhang.
\newblock Breaking the silver rate to 13/10 via cross-branch block-level
  coupled {PEP} and deterministic-horizon randomized gradient descent.
\newblock Optimization Online, 2026.
\newblock URL:
  \url{https://optimization-online.org/wp-content/uploads/2026/12/Zhang2026_BPEP_Randomized_GD_13_10.pdf}.

\bibitem[ZJ26]{ZJ}
Zehao Zhang and Rujun Jiang.
\newblock Accelerated gradient descent by concatenation of stepsize schedules.
\newblock {\em SIAM Journal on Optimization}, 2026.
\newblock URL: \url{https://arxiv.org/abs/2410.12395}.

\bibitem[ZLDC24]{ZLDC}
Zihan Zhang, Jason~D. Lee, Simon~S. Du, and Yuxin Chen.
\newblock Anytime acceleration of gradient descent.
\newblock {\em arXiv preprint arXiv:2411.17668}, 2024.
\newblock URL: \url{https://arxiv.org/abs/2411.17668}.

\end{thebibliography}
\newpage
\appendix
\crefalias{section}{appendix}
\crefalias{subsection}{appendix}
\begin{center}{\Large\bfseries Appendix}\end{center}
\section{Coins for a nearly optimal law}\label{sec:approxproof}
\begin{proof}[Proof of \cref{prop:approx}]
Take a minimizing law, which exists by \cref{thm:duality}, and set \(\epsilon=\eta/10\). We have \(cT^{-2r}\le V_T\le1\), by \cref{lem:chain} with \(D=T\) and \(k=1\), and by the zero schedule. We first bound the steps with high probability and then round.

\paragraph{Long steps are unlikely.}
At each point \(x_j=(1+j/T)/2\), \(0\le j\le T\), the scalar quadratic with curvature \(x_j\) gives \(\E |P_h(x_j)|^2\le4V_T\). With probability at least \(1-\epsilon\), all the values \(|P_h(x_j)|\) are therefore at most \(2\sqrt{(T+1)/\epsilon}\). On this event, interpolation at the imaginary unit \(\mathrm i\) gives
\[
 |P_h(\mathrm i)|\le 2\sqrt{(T+1)/\epsilon}\,
   (4T)^T\sum_{j=0}^T \frac1{j!(T-j)!}
 \le C^T/\sqrt\epsilon ,
\]
where the first inequality uses \(|\mathrm i-x_j|\le2\) and the equal spacing of the nodes. Since \(2+|h|\le\sqrt5\,|1-\mathrm ih|\) for real \(h\), it follows that \(\prod_i(2+|h_i|)\le (\sqrt5)^T |P_h(\mathrm i)|\le M\), where \(M=C_0^T/\sqrt\epsilon\) for a large absolute \(C_0\).

\paragraph{Rounding the steps.}
Condition on this event and round each coordinate to a grid with error at most \(\tau\le1\), preserving nonnegativity when required. At \(L=1\), the old and the new gradient norms at index \(j\) are bounded by \(\norm{\nabla f(x_0)}\prod_{i<j}(2+|h_i|)\). Subtracting the two updates and using the same product, we find that the final iterates differ by at most \(T\tau M\norm{\nabla f(x_0)}\). Every normalized loss therefore changes by at most \(C T\tau M^2\). For the objective, use convexity in both directions between the two endpoints. For the gradient losses, use Lipschitz continuity and \(\norm{\nabla f(x_0)}^2\le\min\{R^2,2\Delta_0\}\). Choose \(\tau=c_0\epsilon T^{-2r-1}M^{-2}\) with \(c_0\) small, so that this change is at most \(\epsilon V_T\).

\paragraph{Rounding the probabilities.}
The rounded law has at most \(m=(C M/\tau)^T\) atoms. Let \(D\) be the least power of two that is at least \(m/\epsilon\), and give each atom of probability \(\rho\) the capacity \(\fl{(1+\epsilon)D\rho}\). The total capacity is at least \(D\). Allocating the \(D\) strings of \(\log_2D\) coins within these capacities multiplies the risk by at most \(1+\epsilon\). The overall factor is at most \((1+\epsilon)((1-\epsilon)^{-1}+\epsilon)\le1+\eta\), and \(\log_2D=O(T^2+T\log(1/\eta))\).
\end{proof}

\section{The cost inequalities of the deterministic algorithm}\label{sec:costproof}
\begin{proof}[Proof of \cref{lem:cost}]
We bound the fractional powers by rational polynomials, clear denominators, and verify the sign of every coefficient in a basis in which negative coefficients imply negativity on the rectangle.

\paragraph{Rational bounds for the powers.}
Put \(k=\nu(1-\nu)/2\) and define
\[
 U(t;r,A)=A\big[1+\nu w-k w^2+k(2-\nu)w^3/3\big],\qquad w=t/r-1.
\]
For \(t>0\) this majorizes \(t^\nu\) whenever \(A>0\) and \(A^{511}\ge r^{400}\). Indeed, for \(A=r^\nu\) it is the cubic Taylor polynomial of \(t^\nu\) at \(r\), and the fourth derivative of \(t^\nu\) is negative. In particular the bracket is positive, so a larger \(A\) gives a larger bound. Let \(U_j\) denote \(U\) with the parameters in column \(j\) of the following table.
\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
\(j\)&\(a,x\) & \(b\) & \(1\) & \(2\) & \(3\)\\
\midrule
\(r\) & \(43/100\)& \(17/50\)& \(57/2500\)& \(19/2000\)& \(513/80000\)\\
\(10^6 A\)&516520&429786&51836&26122&19204\\
\bottomrule
\end{tabular}
\end{center}
All five comparisons \(A^{511}\ge r^{400}\) are integer inequalities. In the last three columns the centers are \(q_i\cdot.057\). For the powers \(d_j^\nu\) we use
\[
 d_0^\nu\ge1-\nu\delta-.089\delta^2,\qquad
 d_{i-1}^\nu-d_i^\nu
 \le-\nu(r_{i-1}-r_i)\delta-k(r_{i-1}^2-r_i^2)\delta^2.
\]
In the first bound, Taylor's theorem gives a quadratic coefficient of magnitude at most \(k+k(2-\nu)(100/93)^3\cdot.07/3<.089\). For the second bound, integrate \(\nu(1-t)^{\nu-1}\ge\nu+2kt\) from \(r_i\delta\) to \(r_{i-1}\delta\).

\paragraph{Reduction to two polynomials.}
Since \(\sum_j\pi_jd_j^\nu=d_0^\nu+\sum_{i=1}^3\omega_i(d_i^\nu-d_{i-1}^\nu)\), it suffices to show that the following two expressions are at most zero:
\begin{align*}
 F_E&=U_{a,x}(a)+\zeta\big[U_{a,x}(x)-1\big],\\
 F_V&=U_{a,x}(a)+U_b(b)-1+\nu\delta+.089\delta^2\\
 &\quad+\sum_{i=1}^3\omega_i
 \big[\zeta U_i(l_i)-\nu(r_{i-1}-r_i)\delta-k(r_{i-1}^2-r_i^2)\delta^2\big].
\end{align*}
Substitute \(\omega_i=(1-x^2)N_i/(x^2D_i)\) and form
\[
 P_E=(1+x)^3F_E,\qquad
 P_V=(1+x)^3 x^2 D_1D_2D_3 F_V .
\]
These are polynomials in \((x,\delta)\) of bidegree at most \((6,0)\) and \((8,9)\), respectively.

\paragraph{Signs of the coefficients.}
For each of the two polynomials \(P\), with its degree pair \((n,m)\), expand
\[
 \sum_{i,j}c_{ij}X^iY^j=(1+X)^n(1+Y)^m
 P\left(\frac{.382+.413X}{1+X},\frac{.044+.070Y}{1+Y}\right).
\]
The substitution maps the quadrant \(X,Y\ge0\) onto the rectangle without two of its edges. The table lists upper bounds for \(10^9\max_i c_{ij}/[\binom ni\binom mj]\).
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
\(j\)&0&1&2&3&4&5&6&7&8&9\\
\midrule
\(P_E\)&\(-275046\)\\
\(P_V\)&\(-502\)&\(-1546\)&\(-2245\)&\(-2640\)&\(-2764\)&\(-2650\)&\(-2322\)&\(-1804\)&\(-1112\)&\(-261\)\\
\bottomrule
\end{tabular}
\end{center}
All 97 coefficients are negative. After division by the positive factors, \(F_E\) and \(F_V\) are negative, uniformly over the quadrant, and continuity extends the bound to the closed rectangle.

The coefficients can be found by expansion. Alternatively, let \(D(X,Y)\) be the right side of the preceding display and take the coefficients of
\(\sum_{r=0}^n\sum_{s=0}^m D(r,s)\ell_r^n(X)\ell_s^m(Y)\), where
\(\ell_r^n(X)=\prod_{0\le j\le n,\,j\ne r}(X-j)/(r-j)\).
This is the exact calculation in \file{proof/check.py}.
\end{proof}

\section{Rational certificates for the two trees}\label{sec:treecertificate}
This appendix contains all the data needed to verify \cref{lem:fan}, and it describes a verification by rational arithmetic alone. For \(n\in\{17,25\}\), take the corresponding columns of \cref{fig:fan}. In lexicographic order of \((i,v)\) list the \(n(n-1)\) forms \(B_{iv}\) of \eqref{eq:crossB}, including \(v=i\). Append the \(S_{iv}\) of \eqref{eq:crossS}, again in lexicographic order, with nonterminal \(i\) and \(v\ne i\). Call the forms \(D_t\), with indices \emph{starting at zero}. In one coordinate, translate \(y_0\) to zero and form
\[
 F-\sum_t\lambda_t D_t=P^\top \fs+z^\top \mathsf H z,\qquad
 z=(y_1,\ldots,y_{n-1},g_0,\ldots,g_{n-1}).
\]
Here \(F\) is \eqref{eq:form} and \(\mathsf H\) is symmetric. In particular, the coefficient of a mixed monomial is twice the corresponding matrix entry.

\subsection{The multipliers}
Each table below gives pairs \((t,10^6\lambda_t)\). The array beneath each table lists the indices for which \(\lambda_t\) is unknown. All unlisted multipliers are zero. Let \(v=(m_0-d_1,\ldots,m_0-d_{n-1},1,\ldots,1)\) with \(n\) ones. Solve the square system
\begin{equation}\label{eq:solve}
 P_i=0\ (1\le i<n),\qquad (\mathsf Hv)_j=0\quad(j\text{ any coordinate except }g_0).
\end{equation}
These conditions express translation invariance of the function values and equality on a trajectory with constant gradient. To form the system, let \(E(D)\) concatenate the \(3(n-1)\) left sides formed from \(D\) alone. Each unknown has column \(E(D_t)\), and the right side is \(E(F)-\sum_{\rm fixed}\lambda_t E(D_t)\).

\begin{center}
\begin{minipage}{\linewidth}\centering\small
{\bfseries 17 nodes.}\quad 28 assigned multipliers and 48 unknowns\par\smallskip
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rr@{\hspace{14pt}}rr@{\hspace{14pt}}rr@{\hspace{14pt}}rr@{}}
\toprule
\(t\)&\(10^6\lambda_t\)&\(t\)&\(10^6\lambda_t\)&\(t\)&\(10^6\lambda_t\)&\(t\)&\(10^6\lambda_t\)\\
\midrule
0&187302402&159&100220&267&65426&318&62287\\
35&42872653&165&262180&274&389145&330&46493\\
71&9527713&183&40151088&282&1737&334&113304\\
107&4302366&191&3089&286&645&350&80034\\
147&9871727&211&170104118&289&1212&382&126698\\
155&4886&217&95165634&302&30121&395&610534\\
157&1480&247&28198266&308&53381&398&100027\\
\bottomrule
\end{tabular}
\[
\begin{array}{rrrrrrrrrrrr}
1&19&21&32&34&53&66&70&93&100&113&123\\
134&138&168&169&181&189&195&201&202&209&227&236\\
253&265&270&272&276&279&290&291&306&327&332&340\\
342&346&348&358&363&366&367&377&381&390&410&412
\end{array}
\]
\end{minipage}
\end{center}
\begin{center}
\begin{minipage}{\linewidth}\centering\small
{\bfseries 25 nodes.}\quad 50 assigned multipliers and 72 unknowns\par\smallskip
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rr@{\hspace{14pt}}rr@{\hspace{14pt}}rr@{\hspace{14pt}}rr@{\hspace{14pt}}rr@{}}
\toprule
\(t\)&\(10^6\lambda_t\)&\(t\)&\(10^6\lambda_t\)&\(t\)&\(10^6\lambda_t\)&\(t\)&\(10^6\lambda_t\)&\(t\)&\(10^6\lambda_t\)\\
\midrule
0&289750993&307&138810324&445&9108&626&163112&774&13151\\
51&67105549&313&74518570&455&51728750&631&1259&779&207726\\
103&15947972&367&15090955&509&331229449&646&29728&790&118830\\
155&69113&389&67208&521&214401441&652&141476&838&62098\\
211&11552926&393&299694&529&42013&661&464&842&3885\\
227&12003&395&12046&533&909&670&49231&861&482\\
229&29159&397&20241&535&12339&691&11278&862&40171\\
249&16759&421&68530590&565&68643271&694&86221&878&7634\\
263&33247711&427&1393&589&68979&718&6055&881&455058\\
283&2102&439&130815&616&257&766&126788&886&184529\\
\bottomrule
\end{tabular}
\[
\begin{array}{rrrrrrrrrrrr}
1&33&45&48&53&77&98&100&129&145&148&169\\
183&198&213&247&248&269&279&298&299&319&331&335\\
348&361&387&398&411&447&448&469&477&495&498&511\\
531&548&573&591&598&600&602&607&618&643&650&676\\
690&703&706&708&724&726&736&740&764&767&778&804\\
806&809&814&830&831&837&851&859&870&885&902&904
\end{array}
\]
\end{minipage}
\end{center}

\subsection{Verification}
\paragraph{Elimination.}
Rational elimination gives nonsingular systems, and all retained multipliers are positive. Both full residuals satisfy \(P=0\) and \(\mathsf Hv=0\), and all rows for terminal gradients vanish. Delete the rows and columns of the terminal gradients and of \(g_0\), leaving a matrix \(A\) in the inherited order. This suffices, because one can subtract a multiple of \(v\) from any \(z\) to set its \(g_0\) coordinate to zero without changing the form. For the reduced matrix use the iteration
\[
 A=\begin{pmatrix}d&u^\top\\u&V\end{pmatrix}
 \ \longmapsto\ V-uu^\top/d .
\]
All pivots \(d\) are positive. The last two columns below give the minimum active multiplier and the minimum reduced pivot, each multiplied by \(10^8\) and rounded down.
\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
nodes & slots & positive & rank / size & multiplier & pivot\\
\midrule
17 & 416 & 76 & \(24/33\) & 6117 & 149\\
25 & 912 & 122 & \(36/49\) & 25700 & 647\\
\bottomrule
\end{tabular}
\end{center}
The file \file{proof/tree.py} reconstructs both solutions using only the integers in \file{proof/tree17.json} and \file{proof/tree25.json}. It also checks the unreduced matrices by retaining zero rows until their turn in the elimination. No semidefinite solver or numerical eigenvalue tolerance is needed.

\paragraph{A second positivity test.}
The file \file{lean/Tree.lean} starts from the full rational multipliers after clearing denominators. It checks their signs and allowed indices, the mass, probability and cost calculations, and the cancellations above. It verifies positivity independently of the pivot calculation. For each unscaled reduced matrix \(A\), it supplies an integer matrix \(R\) and checks that \(A-10^{-24}RR^\top\) has positive diagonal and is strictly diagonally dominant. This implies positive definiteness by \(2|xy|\le x^2+y^2\). The kernel checks the integer inequalities. The interpretation in terms of quadratic forms and the stochastic induction are paper arguments. The finite count recurrences are checked in Python.

\paragraph{Comparison with the certificate of Zhang.}
The file \file{proof/check.py} also verifies the eight-node certificate of \cite{Z} from the data in \file{proof/zhang-comb.json}, whose source is given there. It checks 84 multipliers and a residual of rank 10 in size 15. At exponent \(13/10\) the certified average cost is \(99972473353/10^{11}\). The path with blocks of relative masses \(.2722,.5530\) has cost greater than one at that exponent, so this certificate controls the average count and not the count of every path. Our two rules use their own data.

\section{Directed rounding onto a probability grid}\label{sec:roundproof}
\begin{proof}[Proof of \cref{lem:roundgrid}]
We partition \(I\) into cells graded towards \(b_*\), choose \(S_q\) on each cell so that the average errors on consecutive cells cancel, and then pair the errors of adjacent cells. When \(\theta\) is small, a terminal tail is rounded up and paired with earlier cells at a comparable scale.

Choose a large constant \(D\) depending on \(\sigma\) and set \(r_0=\sqrt{Dq}\). For sufficiently small \(q\), choose a dyadic subdivision \(R=a2^{-J}\), \(J\ge0\), with
\[
 \min\{a,\max(\theta,r_0)\}\le R<2\min\{a,\max(\theta,r_0)\}.
\]
Thus \(J+1=O(L_q)\). Write \(w\) for the coordinate \(b_*-t\). We ignore cell endpoints and take right-continuous versions at the end.

\paragraph{Regular cells.}
Use the strips \(R2^j\le w\le R2^{j+1}\), \(0\le j<J\). When \(\theta\ge r_0\), put \(m=\fl{R^2/(Dq)}\) and divide strip \(j\) into \(m4^j\) equal cells. Also divide \(0\le w\le R\) into \(m\) equal cells. When \(\theta<r_0\), use \(m=1\) and leave \(0\le w\le R\) aside as a tail. In both cases \(R^2/m\asymp Dq\).
Order the regular cells \(I_i\), \(1\le i\le M\), by increasing \(t\) and write \(l_i=|I_i|\). Each length equals the preceding one or is twice as large. Directly from the partition,
\begin{equation}\label{eq:cellsizes}
 l_1\asymp Dq,\quad
 q/l_i\le C(w(t)+\theta)/D\quad(t\in I_i),\quad
 \sum_i l_i^2\le C Dq(J+1).
\end{equation}
Indeed, strip \(j\) has cell length \(R2^{-j}/m\) and contributes \(R^2/m\) to the last sum. When the terminal strip is regular, \(\theta\ge R/2\).

\paragraph{The tail when \(\theta<r_0\).}
On the tail set \(S_q=q\ce{S_*/q}\), hence \(0\le e\le q\). Pair each interval
\(R2^{-j-1}\le w(t)\le R2^{-j}\) with the earlier regular strip \(R2^j\le w(s)\le R2^{j+1}\), for \(0\le j<J\). On this rectangle put
\[
 k(s,t)=e(t)/(R2^j).
\]
The incoming integral is \(e(t)\) and the density is at most \(2w(t)/D\). The outgoing integral is constant on each regular cell, say \(d_i\), with \(0\le d_i\le q/2\). Each rectangle contributes at most \(2qR^2\) to the last integral of \eqref{eq:costgrid}. The unpaired end of length \(R2^{-J}=R^2/a\) contributes \(O(Dq^2)\) to the remainder. If there is no tail, set \(d_i=0\).

\paragraph{The grid values on a regular cell.}
Prescribe the total incoming mass of cell \(i\) as \(A_{i-1}=4q l_i\), and set \(A_M=0\). We need \(S_q\) on \(I_i\) to satisfy
\begin{equation}\label{eq:cellbalance}
 \frac1{l_i}\int_{I_i} e=\frac{A_{i-1}-A_i}{l_i}-d_i .
\end{equation}
For \(i<M\) we have \(A_i=4ql_{i+1}\) with \(l_{i+1}/l_i\in\{1,2\}\), so the right side is in \([-4.5q,0]\). On the last cell it is in \([3.5q,4q]\).

For a cell \((u,v)\) use \(q\fl{(S_*+\beta)/q}\), clipped to the interval
\([q\ce{S_*(v)/q},q\ce{S_*(u)/q}]\).
These choices are globally nonincreasing, including the junction with the tail. Their cell average varies continuously with \(\beta\), since \(S_*\) is strictly decreasing. For \(i<M\) vary \(\beta\) from \(-6q\) to \(q\), which ensures \(e\le q\). For \(i=M\) vary it from \(q\) to \(7q\), which ensures \(e\ge0\). At \(\beta=q\) the error lies in \([0,q]\) almost everywhere. At \(-6q\) it is at most \(-6q\) away from the clipped endpoint region, and at \(7q\) it is at least \(6q\) there. Clipping affects length at most \(Cq\), since \(-S_*'\) is bounded below. As \(l_i\ge cDq\), choosing \(D\) large guarantees the desired average by continuity. Throughout, \(|e|\le7q\). For small \(q\) the grid values are in \([0,1]\), since both endpoint atoms of \(\pi_*\) are bounded below.

\paragraph{Pairing adjacent cells.}
Write \(e+d_i=P_i-Q_i\) on \(I_i\), with nonnegative \(P_i,Q_i\) of integrals \(A_{i-1},A_i\). To do this, add a common nonnegative constant to the positive and negative parts of \(e+d_i\). The positive part integrates to at most \(1.5q l_i\) for \(i<M\), and on the last cell it already has integral \(A_{M-1}\). Thus \eqref{eq:cellbalance} gives both required integrals, and \(P_i,Q_i\le12q\). For consecutive cells put
\[
 k(s,t)=Q_i(s)P_{i+1}(t)/A_i,\qquad (s,t)\in I_i\times I_{i+1}.
\]
This has the indicated marginals. The missing input \(P_1\) goes into \(r\), with integral \(4q l_1=O(Dq^2)\). Take \(k=0\) on the remaining pairs. The net incoming mass, after subtracting the outgoing tail contribution \(d_i\), gives \eqref{eq:div}. The adjacent-cell density is at most \(36q/l_{i+1}\), and the total cost is at most \(\sum_{i<M}(l_i+l_{i+1})A_i\le 8q\sum_i l_i^2\). By \eqref{eq:cellsizes} a sufficiently large \(D\) gives all of \eqref{eq:capacity}--\eqref{eq:costgrid}.
\end{proof}

\section{When the dimension is prescribed}\label{sec:dimension}
The guarantees in the body of the paper are uniform in the dimension. Bell \cite[Theorems 1 and 2]{Bell} proves in a recent preprint that in every fixed dimension a predetermined schedule can improve the silver exponent by a positive amount, which is exponentially small in the dimension. This appendix derives a version with a budget of bits. Its results depend on that preprint. The results in the body do not, apart from the elementary comparison of \cref{lem:reduce}, for which we gave a proof.

Fix the dimension \(d\), and allow the schedule distribution to depend on \(d\). Write \(V_{T,d}(B)\) for the infimum of the risk over countably supported oblivious laws with entropy at most \(B\). Throughout this appendix put
\[
 b=\min\{T,1+B\},\qquad z=T/b .
\]
\begin{theorem}[Dimension and bits]\label{thm:dimension}
For all three losses there are absolute positive constants \(c,C\) such that
\begin{equation}\label{eq:fixed}
 \frac{c}{[b^2 z^{s+C e^{-cd}}(1+\log z)^C]^r}
 \ \le\ V_{T,d}(B)\
 \le\ \frac{C}{[b^{67/50} z^{s+c e^{-Cd}}]^r}.
\end{equation}
The upper bound uses at most \(B\) fair coins. A deterministic gradient-only decision tree obeys the same upper bound with \(511/400\) replacing \(67/50\).
In particular, if \(d(T)\to\infty\), the criterion for a polynomial gain in \cref{cor:threshold} still holds for oblivious randomization. For hindsight selection among \(K(T)\) schedules, the necessity part holds if \(d(T)/K(T)\to\infty\).
\end{theorem}

The lower bound follows the proof of \cref{thm:lower}, with the counting theorem of \cite{JH} replaced by an estimate from \cite{Bell} that needs only \(d\) dimensions. The upper bound inserts the improved schedules of \cite{Bell} at the bottom of our two recursions.

\subsection{Allowing an exponentially large individual loss}
A good mixture may have no good component, so we first extend Bell's load estimate to schedules whose own loss is exponentially large. Let \(L_t=\sum_i\min\{(h_i)_+/t,1\}\) and \(S_t=\sum_i\log(1+|h_i|/t)\). A cut at each \(h_i\ge t\) divides the remaining steps into consecutive stretches, including the initial and final ones. Let \(l_j\) be the sums of the positive parts in these stretches, and define
\[
 A_{t,\epsilon}=\log(\epsilon t)+\sum_{h_i\ge t}\log h_i-\sum_j\log(l_j+\epsilon t).
\]
Here \(S_t\) is the spread and \(A_{t,\epsilon}\) the gain in the terminology of \cite{Bell}. Let \(W_d(h)\) be the worst loss in dimension \(d\), in our normalization. For integers \(i\ge250\) set
\[
 x_i=(35/36)^i,\quad \rho_i=1/s-x_i,\quad t_i=\exp(1000/x_i),\quad
 j=4i,\quad M=2^{j+6},\quad \gamma=x_i/300,\quad \epsilon=x_i^4.
\]
We use the following three inputs from \cite[Propositions 2 and 3, Lemma 21 and Appendix D.2]{Bell}.
\begin{enumerate}[label=(\roman*)]
\item If throughout \([t_i,k]\) we have
\[
 A_{t,\epsilon}+\log(1+\textstyle\sum_l(h_l)_+/(\epsilon t))
 \le(x_i/10)L_t+F,\qquad L_t\ge\max(1,20F),
\]
then \(k^{\rho_i}L_k\le300 t_i^{\rho_i}L_{t_i}\).
\item For \(d\ge 5\cdot10^6 i\) and \(t\ge t_i\), put
\(\Gamma=A_{t,\epsilon}-22\gamma L_t-600\log M(1+S_{2^j t})\).
Then \(W_d(h)^{1/r}\ge e^{\lambda\Gamma}/(16M^2 t)\), where \(\lambda=1\) for \(\distgrad\) and \(\lambda=2\) otherwise.
\item For \(\tau\ge3\), \(W_d(h)^{1/r}\ge\exp(\lambda(S_\tau-9L_\tau))/(6\tau)\).
For the gradient losses this follows from the explicit terminal value \(u_N\) in the proof of \cite[Lemma 21]{Bell} and the two gradient estimates immediately above the conclusion of (74) in Appendix D.2 of that paper.
\end{enumerate}
The choices ensure \(t_i\ge M^{40}e^{3/\gamma}\), \(1/M\le\gamma\le1/10\) and \(10/M\le\epsilon\le1\), as in the proof of \cite[Lemma 11]{Bell}.

\paragraph{Verifying the hypothesis of (i).}
Suppose \(k\ge1\), \(Q\ge1\) and \(W_d(h)^{1/r}\le e^Q/k\). For \(t_i\le t\le k\), input (iii) gives \(S_\tau\le9L_\tau+C(Q+i)\) throughout \(t\le\tau\le2^j t\). Termwise \(S_\tau-S_{2\tau}\ge L_\tau/4\). Iterating the resulting affine inequality gives
\[
 S_{2^j t}\le9(35/36)^j L_t+C(Q+i)=9 x_i^4 L_t+C(Q+i).
\]
Input (ii) gives \(\Gamma\le C(Q+i)\). The logarithm in (i) is at most \(2\log M+S_{2^j t}\), by bounding one plus a sum by the product of one plus each term. Thus the first inequality in (i) holds with \(F_i=C_0 i(Q+i)\) for a large absolute \(C_0\), since \(22\gamma+9x_i^4(600\log M+1)\le x_i/10\) for \(i\ge250\).

\paragraph{The load estimate.}
We claim that for some absolute \(\Lambda>1\) and \(d\ge5\cdot10^6 i\),
\begin{equation}\label{eq:bellex}
 L_k\le20F_i+\Lambda^i T k^{-\rho_i}.
\end{equation}
If \(L_k<20F_i\) this holds immediately. Otherwise all smaller thresholds have load at least \(20F_i\), and we argue by induction on \(i\). For \(i=250\), the bound \(L_t\le T\) suffices up to \(t_i\) and input (i) suffices above it, after increasing \(\Lambda\). For the induction step use \(k'=\min(k,t_i)\). The stability hypothesis still holds at \(k'\), and \(L_{k'}\ge20F_i>20F_{i-1}\). In the induction we retain the stronger bound \(L_{k'}\le\Lambda^{i-1}T(k')^{-\rho_{i-1}}\) in this large-load case, which the base argument gives as well. Since \((k')^{\rho_i-\rho_{i-1}}\le e^{1000/35}\), applying (i) if \(k>k'\) costs at most another factor \(300\). Taking \(\Lambda\ge300 e^{1000/35}\) sufficiently large completes the induction.

\subsection{One scalar distribution suffices for the lower bound}
\paragraph{Oblivious laws.}
For \(b<T\) choose \(Q=4b\) and \(k=z^{1/\rho_i}\). If the risk exceeds \(k^{-r}\), the bound below is immediate. Otherwise at least half of the law has atom probability at least \(e^{-Q}\), as in \cref{sec:bits}, so \(W_d(h)^{1/r}\le e^Q/k\) there. By \eqref{eq:bellex}, \(L_k\le e^{Ci}b\), and the comparison of factors in \cref{lem:reduce} gives degree at most \(1+L_k\). The quadratic in \cref{lem:chain} need not fit inside \(\R^d\). Diagonalize it and express its loss as a convex combination of the normalized losses on scalar quadratics. The weights are the scalar denominators divided by their sum, and they do not depend on \(h\). After averaging over the law, at least one scalar quadratic must therefore have expected loss at least
\[
 c e^{-Ci}(k b^2)^{-r}.
\]
This argument uses no minimax identity in fixed dimension. For \(b=T\) diagonalize the unrestricted test in \cref{lem:chain} with \(D=T\) and \(k=1\).

\paragraph{Choice of the parameter.}
Let \(i\) be the smaller of \(\fl{d/(5\cdot10^6)}\) and
\(\max\{250,\ce{\log(1+\log z)/\log(36/35)}\}\). Then \(e^{Ci}\le C(1+\log z)^C\) and \(1/\rho_i\le s+C x_i\), with \(x_i\le C e^{-cd}+1/(1+\log z)\). When the dimension does not permit \(i\ge250\), the unconditional \(T^{-2r}\) bound suffices after increasing \(C\). This proves the first inequality of \eqref{eq:fixed}.

\paragraph{Hindsight.}
Fix any \(i\ge250\) and let \(b=\min\{T,1+\log_2 K\}\). When \(b<T\), take an orthogonal sum of the common test in its full dimension and one witness in dimension \(5\cdot10^6 i\) for each schedule violating \(W_{5\cdot10^6 i}(h)^{1/r}\le e^Q/k\). The argument at the end of \cref{sec:bits} then uses at most \(C_i K\) dimensions and gives loss \(\gtrsim_i (b^2 z^{1/\rho_i})^{-r}\). Hence a fixed gain in the exponent forces polynomially many bits whenever \(d(T)/K(T)\to\infty\), by fixing \(i\) large enough for that gain. If \(b=T\) the claimed bit requirement is automatic.

\subsection{Combining a dimension gain with a bit gain}
\paragraph{Primitive blocks as children.}
The primitive blocks of \cite{Bell} have a different certificate, and we first explain why both of our constructions can use them. Denote by \(\mathcal B_M(v,w)\) the right side of \eqref{eq:block} minus all terms on its left except \(\cred\). Any assigned number \(\cred\le \mathcal B_M(v,w)\) for all comparison pairs works as a child credit. In fact
\[
 \mathcal B_{a+u+b}(v,w)=\mathcal B_A(v,w)+\mathcal B_B(v,w)
 +2u(w-\fs_A-\ip{g_A}{v-y_A})+(\cred_{AB}-\cred_A-\cred_B),
\]
where the last difference is the endpoint expression in \eqref{eq:join}. Thus the credit defined by that join continues to satisfy \eqref{eq:block}. The remaining identities and the randomized certificate use only this inequality and endpoint data.

For dyadic \(N\) there is, by \cite[Section 4.5]{Bell}, a primitive schedule of \(N\) observations and mass \(X\ge c N^{s+c e^{-Cd}}\). Its primitive inequality is
\[
 \norm{X_{\rm in}-v}^2-\norm{x_e-v}^2-(X^2-1)G_e-2(X-1)(\fs_e-w)\ge0
\]
for all shifted pairs. Adding twice the terminal support slack gives \(\mathcal B_X(v,w)\ge0\), so we may give the block credit zero. By \cite[Lemma 4 and the following paragraph]{Bell}, joining primitive blocks of masses \(A,B\) preserves this property when \(u\ge0\) and \(u(A+B+u)\le AB\), with \(u=0\) also following by continuity.

\paragraph{Replacing the unit of mass.}
Replace the physical unit \(N^s\) in \cref{sec:feedback,sec:random} by \(8X\). To realize a base mass \(8Xm\) with \(m\ge1\), take \(j=\fl{8m}\) copies of the primitive schedule and connect them with common excess \(u=X(8m-j)/(j-1)\). Since \(0\le u\le X/7\), every join with the next copy is allowed. The count in units of \(N\) is \(j\le 8\ce m\), so multiplying the base count constants by eight suffices.

In the deterministic construction take \(K_0=32\) and replace 96 by 768. Propagate the realized masses in \(\mathsf V\) exactly as before. The composition identity displayed above also gives the addition of slacks used in \eqref{eq:retain}. In the randomized construction take the 25-node rule with \(U=\min(T,5B+4)\ge40\) and \(m=(U/40)^{67/50}\). Use the primitive copies directly for all \(1\le x<239\). Their count is at most \(8\ce{x}\le40x^{50/67}\), since \((j+1)^{67}\le5^{67}j^{50}\) for \(1\le j\le238\). By \eqref{eq:Zcost} this propagates on each path, and the split count in \eqref{eq:randind} is unchanged. For smaller budgets use a single primitive schedule. The same proofs now give mass at least \(c z^{s+c e^{-Cd}}b^p\) for the corresponding \(p\). This proves the upper bounds and the theorem.

\section{Verification and reproducibility}\label{sec:checks}
We wrote Lean files, exact rational checks, and floating-point tests. This appendix states what each of them covers, and \cref{sec:code} contains their complete code. The parts of the proofs that are not mentioned here are paper proofs. The lower bound uses \cite[Theorem 2.2]{JH} as an external theorem, and \cref{sec:dimension} uses further preprint results specified there.

\subsection{Lean}
Four files use the Lean 4.36.0 standard library only. They report the axioms of the checked conclusions and contain no admitted proofs.

\paragraph{Lower bound.}
In \file{lean/Reduction.lean}, the theorem \texttt{degree\_reduction} handles arbitrary signed lists after rescaling the spectral variable to \([0,1]\), using the pairwise argument of \cite[Lemma 9]{Bell}. The same file proves finite propagation and the two Rayleigh bounds for the tridiagonal matrix of \cref{lem:chain}, before the factor \(1/(4k)\). It does not formalize the spectral theorem or the repair and counting steps of \cref{lem:reduce}.

\paragraph{Deterministic algorithm.}
In \file{lean/Block.lean} the scalar identities are checked over an ordered field. The theorems \texttt{retain} and \texttt{slack\_add} use endpoint support and block inequalities. From the two endpoint equations, \texttt{endpoints} and \texttt{fill\_identity} check \eqref{eq:increment} using \texttt{crossingZ}. Taking the prefix increments as inputs, \texttt{raw\_balance} proves their weighted identity. Given the error decompositions and the margins proved in the text, \texttt{margin} and \texttt{weighted\_scores} check the cancellation in \cref{lem:branch}. The theorem \texttt{fourth\_passes} uses the weighted cost and score bounds and three failed tests. The theorem \texttt{paid} proves the credit inequality by induction on finite annotated trees with these scalar premises. Finally \texttt{local\_bound} and \texttt{final\_guarantees} check the price implication and the telescoping, given the stage inequalities. The smooth convex analysis that supplies the premises is a paper proof.

\paragraph{Integer comparisons.}
The comparisons in \file{lean/Numbers.lean} use kernel reduction. They include the signs of the integer-scaled coefficients in the proof of \cref{lem:cost} and the equality of their evaluations to the corresponding formulas on both interpolation grids. The degree bounds and the Taylor argument are not formalized. The scope of \file{lean/Tree.lean} is described in \cref{sec:treecertificate}.

\subsection{Exact rational checks}
\paragraph{Scalar inequalities and identities.}
The file \file{proof/check.py} reconstructs all 97 coefficients in the proof of \cref{lem:cost} by rational interpolation. It checks the Taylor constants, the base counts and the strict comparisons of exponents. For example, it checks \(118^{400}<29^{400}3^{511}\), and it expands \((1+\sqrt2)^{400}=u+v\sqrt2\) over the integers to check \(2^{511}>u\) and \((2^{511}-u)^2>2v^2\). It also tests the four-prefix identities as linear forms on 23 data variables at twelve rational pairs \((x,\delta)\). These last checks cover particular parameter values, and the symbolic identities in the proof apply throughout the rectangle. A separate check expands two one-step children and their join on a polynomial interpolation grid for both the data and the three step parameters.

\paragraph{All four stops occur.}
Take \(N=1\), \(m=256\) and \(\tau=1\) in a single variable call, starting at \(x_0=256\cdot21/47\) on the line. Use \(f'(x)=\max\{-c,\min\{x,1\}\}\) and \(L=1\). Write the margin as the score minus its stopping threshold. The same first two child masses give four different outcomes as \(c\) changes.
\begin{center}
\small
\begin{tabular}{@{}ccrrrrr@{}}
\toprule
\(c\)&endpoint&count&margin 0&margin 1&margin 2&margin 3\\
\midrule
.44&\(d_0\)&201&272.95& & &\\
.47&\(d_1\)&206&\(-824.50\)&996.90& &\\
.46&\(d_2\)&208&\(-453.68\)&\(-452.18\)&12977.65&\\
.45&\(d_3\)&210&\(-87.87\)&\(-86.36\)&\(-85.61\)&10640.63\\
\bottomrule
\end{tabular}
\end{center}
The fourth margin is computed only for this check. All children here are base cases. The script \file{proof/four_stops.py} replays their gradients as rationals, encloses each fractional power between successive multiples of \(10^{-9}\) by integer comparisons, and certifies each sign. The displayed margins are rounded.

\paragraph{A path on which the conditional loss is large.}
The guarantee of \cref{thm:random} holds on average and can fail on individual paths. For the 17-node rule with \(T=80\) and \(B=20\), we have \(N=1\) and \(m=256\). Only terminal node 2 can lead to a second random split. There are 15 possible traversals, and each uses 75 to 78 observations. For \(f'(x)=\max\{-1,\min\{x,1\}\}\) and \(x_0=127\), consider the four quantities \(m\gap\), \(m\grad\), \(m^2\distgrad\) and \(\cred/R^2\). On the path to leaf 16, which has probability \(3/64\), the middle two quantities are
\[
 256/253>1,\qquad 65536/16129>4 ,
\]
and the credit is negative. Averaging the four quantities over all traversals, multiplying by \(10^6\) and rounding down gives respectively
\[
 25359,\qquad 47522,\qquad 190834,\qquad 783755 .
\]
This computation uses rational trajectories. The script \file{method/audit_random.py} enumerates the \(2^{14}\) relevant words and independently reconstructs every path. It compares the emitted steps at 30 endpoint seeds, and it tests 72 further samples across both rules through \(T=4096\) in floating point.

\subsection{Implementations and floating-point tests}
\paragraph{Deterministic algorithm.}
The reference implementation in \file{method/gradient_policy.py} takes only a gradient callback. The routine \texttt{solve} uses the conservative choice of budgets from \cref{sec:budget}. For small examples \texttt{fit\_chain} bounds each child's target by its largest possible mass. At an internal node it takes the larger of 210 and the sum of child bounds, to cover a possible base case. In this mode take \(T=3000\), \(B=18\), \(N=1\) and \(c=.508\) in the function above. The starts \(2740\) and \(2741\) use 2711 and 2709 observations, with seven and six comparisons. Their first differing step, indexed from zero, is \(h_{2134}\), approximately \(4.04180\) and \(352.34410\), respectively.

The file \file{method/audit.py} checks this example and replays 125 more runs to check counts, stage inequalities and final guarantees. The file \file{method/internal.py} audits 971 calls across 25 chains and four isolated blocks, covering all stopping points. These are floating-point regression tests. The theorems use real arithmetic and do not assert a finite-precision stability guarantee.

\paragraph{One step.}
The files \file{method/one_step.py} and \file{method/fair_grid.py} check one-step formulas, sampled planar projections and the rounding construction of \cref{lem:roundgrid}. The witness losses that they report are lower bounds from selected instances. They are not estimates of the full worst-case optimum.

\clearpage
\section{Source code}\label{sec:code}
This appendix contains the complete code described in \cref{sec:checks}. To run it, save each listing under the file name in its heading. The names are relative to a common directory. The listings can be copied without changes from the \LaTeX{} source of this paper. In the typeset version, long lines are broken and a hook marks each continuation.

\subsection{Lean files}\label[appendix]{sec:code-lean}
The files compile separately under Lean 4.36.0 with its bundled standard library. Each ends by printing the axioms of its main theorems. The only axioms reported are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\codefile{lean/Reduction.lean}{Degree reduction, finite propagation and the Rayleigh bounds of the lower bound.}
\begin{lstlisting}
import Std
/- Degree reduction for signed residual polynomials.
   Inputs are the normalized steps h_i/k, and z here denotes k times an eigenvalue.
   This uses the pairwise proof in Bell, Lemma 9, as an alternative to the
   log-concavity proof in Section 5. -/
open Lean.Grind Std
namespace Silver
set_option maxHeartbeats 800000
variable {R : Type} [Field R] [LE R] [LT R] [IsLinearOrder R] [LawfulOrderLT R] [OrderedRing R]

def residual : List R → R → R
  | [], _ => 1
  | h::s, z => (1-h*z)*residual s z

def units (R : Type) [Field R] : Nat → R
  | 0 => 0
  | n+1 => units R n + 1

noncomputable def clipped (h : R) : R := by
  classical
  exact if h ≤ 0 then 0 else if h ≤ 1 then h else 1

noncomputable def load : List R → R
  | [] => 0
  | h::s => clipped h + load s

theorem multSq {a b s t : R} (h : a^2 ≤ b^2) (p : s^2 ≤ t^2) :
    (a*s)^2 ≤ (b*t)^2 := by
  have m := OrderedRing.mul_le_mul_of_nonneg_right h (OrderedRing.sq_nonneg (a := s))
  have n := OrderedRing.mul_le_mul_of_nonneg_left p (OrderedRing.sq_nonneg (a := b))
  grind

theorem factorNonneg {a z : R} (h : a ≤ 1) (l : 0 ≤ z) (u : z ≤ 1) : 0 ≤ 1-a*z := by
  have t := OrderedRing.mul_le_mul_of_nonneg_right h l
  grind

theorem sqMono {a b : R} (h : 0 ≤ a) (p : a ≤ b) : a^2 ≤ b^2 := by
  have m := OrderedRing.mul_le_mul_of_nonneg_right p h
  have n := OrderedRing.mul_le_mul_of_nonneg_left p (show 0 ≤ b by grind)
  grind

theorem noCarry {a b z : R} (ha : 0 ≤ a) (hb : 0 ≤ b) (hs : a+b ≤ 1)
    (hz : 0 ≤ z) (hu : z ≤ 1) :
    (1-(a+b)*z)^2 ≤ ((1-a*z)*(1-b*z))^2 := by
  apply sqMono (factorNonneg hs hz hu)
  have t := OrderedRing.mul_nonneg (OrderedRing.mul_nonneg ha hb) (OrderedRing.sq_nonneg (a := z))
  grind

theorem carry {a b z : R} (ha : a ≤ 1) (hb : b ≤ 1)
    (hz : 0 ≤ z) (hu : z ≤ 1) :
    ((1-(a+b-1)*z)*(1-z))^2 ≤ ((1-a*z)*(1-b*z))^2 := by
  apply sqMono
  · exact OrderedRing.mul_nonneg (factorNonneg (by grind) hz hu) (by grind)
  · have m := OrderedRing.mul_nonneg (show 0 ≤ 1-a by grind) (show 0 ≤ 1-b by grind)
    have t := OrderedRing.mul_nonneg m (OrderedRing.sq_nonneg (a := z))
    grind

theorem merge (s : List R) :
    ∃ (q : List R) (b : R), 0 ≤ b ∧ b ≤ 1 ∧
      units R q.length + b = load s ∧
      ∀ z : R, 0 ≤ z → z ≤ 1 → ((1-b*z)*residual q z)^2 ≤ (residual s z)^2 := by
  classical
  induction s with
  | nil =>
    refine ⟨[], 0, ?_, ?_, ?_, ?_⟩
    · grind
    · grind
    · simp only [List.length_nil, units, load]; grind
    · intro z _ _; simp only [residual]; grind
  | cons h s ih =>
    obtain ⟨q,b,hb,ub,len,dom⟩ := ih
    by_cases hn : h ≤ 0
    · refine ⟨q,b,hb,ub,?_,?_⟩
      · simp only [load, clipped, ite_eq_left hn]; grind
      · intro z hz hu
        have p : 1^2 ≤ (1-h*z)^2 := by
          apply sqMono (by grind)
          have m := OrderedRing.mul_le_mul_of_nonneg_right hn hz
          grind
        have m := multSq p (dom z hz hu)
        simp only [residual]
        grind
    · by_cases hsmall : h ≤ 1
      · by_cases low : h+b ≤ 1
        · refine ⟨q,h+b,by grind,low,?_,?_⟩
          · simp only [load, clipped, ite_eq_right hn, ite_eq_left hsmall]; grind
          · intro z hz hu
            have f := noCarry (show 0 ≤ h by grind) hb low hz hu
            have u := multSq f (show (residual q z)^2 ≤ (residual q z)^2 by grind)
            have v := multSq (show (1-h*z)^2 ≤ (1-h*z)^2 by grind) (dom z hz hu)
            simp only [residual]
            grind
        · refine ⟨1::q,h+b-1,by grind,by grind,?_,?_⟩
          · simp only [load, clipped, ite_eq_right hn, ite_eq_left hsmall,List.length_cons,units]; grind
          · intro z hz hu
            have f := carry hsmall ub hz hu
            have u := multSq f (show (residual q z)^2 ≤ (residual q z)^2 by grind)
            have v := multSq (show (1-h*z)^2 ≤ (1-h*z)^2 by grind) (dom z hz hu)
            simp only [residual]
            grind
      · refine ⟨h::q,b,hb,ub,?_,?_⟩
        · simp only [load, clipped, ite_eq_right hn, ite_eq_right hsmall,List.length_cons,units]; grind
        · intro z hz hu
          have v := multSq (show (1-h*z)^2 ≤ (1-h*z)^2 by grind) (dom z hz hu)
          simp only [residual]
          grind

theorem degree_reduction (s : List R) :
    ∃ q : List R, units R q.length ≤ load s + 1 ∧
       ∀ z : R, 0 ≤ z → z ≤ 1 → (residual q z)^2 ≤ (residual s z)^2 := by
  obtain ⟨q,b,hb,_,len,dom⟩ := merge s
  refine ⟨b::q,?_,?_⟩
  · simp only [List.length_cons,units]; grind
  · exact dom


/- The unscaled pinned chain matrix is DᵀD with first difference operator
   D and a zero left boundary. Indices 0,...,last are active. -/
def diff (v : Nat → R) : Nat → R
  | 0 => v 0
  | j+1 => v (j+1)-v j

def mat (last : Nat) (v : Nat → R) (i : Nat) : R :=
  diff v i - if i < last then diff v (i+1) else 0

def iterate (last : Nat) : List R → Nat → R
  | [], _ => 1
  | h::s, i => iterate last s i - h * mat last (iterate last s) i

def sqsum (v : Nat → R) : Nat → R
  | 0 => (v 0)^2
  | j+1 => sqsum v j + (v (j+1))^2

theorem propagation (last : Nat) (s : List R) (i : Nat)
    (length : s.length ≤ i) (bound : i ≤ last) : iterate last s i = 1 := by
  induction s generalizing i with
  | nil => rfl
  | cons h s ih =>
    simp only [List.length_cons] at length
    cases i with
    | zero => omega
    | succ j =>
      have a := ih j (by omega) (by omega)
      have b := ih (j+1) (by omega) bound
      simp only [iterate, mat, diff]
      split
      · have c := ih (j+2) (by omega) (by omega)
        grind
      · grind

theorem units_nn (n : Nat) : (0:R) ≤ units R n := by
  induction n with
  | zero => simp only [units]; grind
  | succ n ih => simp only [units]; grind

theorem sum_nn (v : Nat → R) (n : Nat) : 0 ≤ sqsum v n := by
  induction n with
  | zero => exact OrderedRing.sq_nonneg
  | succ n ih =>
    have h : 0 ≤ (v (n+1))^2 := OrderedRing.sq_nonneg
    simp only [sqsum]
    grind

theorem cauchy_step (n x y e : R) (hn : 0 < n) (hx : x^2 ≤ n*e) :
    y^2 ≤ (n+1)*(e+(y-x)^2) := by
  have hpos : 0 ≤ n+1 := by grind
  have hgap : 0 ≤ n*e-x^2 := by grind
  have a := OrderedRing.mul_nonneg hpos hgap
  have b : 0 ≤ (x-n*(y-x))^2 := OrderedRing.sq_nonneg
  apply Classical.byContradiction
  intro h
  have v : 0 < y^2-(n+1)*(e+(y-x)^2) := by grind
  have m := OrderedRing.mul_pos hn v
  grind

theorem endpoint_bound (v : Nat → R) (j : Nat) :
    (v j)^2 ≤ units R (j+1) * sqsum (diff v) j := by
  induction j with
  | zero => simp only [sqsum, diff, units]; grind
  | succ j ih =>
    have h0 := units_nn (R := R) j
    have hp : 0 < units R (j+1) := by rw [units]; grind
    have a := cauchy_step _ (v j) (v (j+1)) _ hp ih
    rw [units, sqsum, diff]
    exact a

theorem spectral_lower (v : Nat → R) (j : Nat) :
    sqsum v j ≤ (units R (j+1))^2 * sqsum (diff v) j := by
  induction j with
  | zero => simp only [sqsum, diff, units]; grind
  | succ j ih =>
    have a := endpoint_bound v (j+1)
    have b := sum_nn (diff v) (j+1)
    have c := units_nn (R:=R) (j+1)
    have h1 : sqsum (diff v) j ≤ sqsum (diff v) (j+1) := by
      simp only [sqsum]
      have h : 0 ≤ (diff v (j+1))^2 := OrderedRing.sq_nonneg
      grind
    have h2 := OrderedRing.mul_le_mul_of_nonneg_left h1
      (OrderedRing.sq_nonneg (a := units R (j+1)))
    have h3 := OrderedRing.mul_nonneg c b
    rw [units] at a
    rw [sqsum, units]
    grind

theorem spectral_upper (v : Nat → R) (j : Nat) :
    sqsum (diff v) j + 2*(v j)^2 ≤ 4 * sqsum v j := by
  induction j with
  | zero =>
    have a : 0 ≤ (v 0)^2 := OrderedRing.sq_nonneg
    simp only [sqsum, diff]
    grind
  | succ j ih =>
    have a : 0 ≤ (v (j+1)+v j)^2 := OrderedRing.sq_nonneg
    simp only [sqsum, diff]
    grind

/-- One and the same pinned chain works for every list of length ≤ last. -/
theorem chain_energy (last : Nat) (s : List R) (length : s.length ≤ last) :
    1 ≤ units R (last+1) * sqsum (diff (iterate last s)) last := by
  have far := propagation last s last length (by omega)
  have en := endpoint_bound (iterate last s) last
  rw [far] at en
  grind

end Silver
#print axioms Silver.degree_reduction
#print axioms Silver.spectral_lower
#print axioms Silver.spectral_upper
#print axioms Silver.chain_energy
\end{lstlisting}

\codefile{lean/Block.lean}{Scalar identities and the credit induction of the deterministic algorithm.}
\begin{lstlisting}
import Std

/- Branch algebra and recursion in Section 6. All data are arbitrary elements
   of an ordered field, with no floating-point arithmetic. -/
open Lean.Grind Std
namespace Silver
set_option maxHeartbeats 1400000
variable {R : Type} [Field R] [LE R] [LT R] [IsLinearOrder R] [LawfulOrderLT R] [OrderedRing R]

def join (a b u ca cb pa pb ga gb : R) : R :=
  ca + cb + 2*(a+u)*(pa-pb) + (a^2-u^2)*ga - ((a+u+b)^2-b^2)*gb

def cmp (u b pa pb ga gb cb : R) : R :=
  (b-u)*(pa-pb) + u^2*ga - b^2*gb - cb

def slack (u b pa pb ga gb cb D : R) : R :=
  u^2*ga-D+2*b*(pa-pb)-b^2*gb-cb

def score (a b u L ga gb xi estimate : R) : R :=
  2*(a+u)*estimate + (a^2-u^2)*ga - ((a+u+b)^2-b^2)*gb - L*xi

theorem retain (u b pa pb ga gb cb D P U : R)
    (hu : 0 ≤ u) (hs : pa-pb ≤ P)
    (ha : U ≤ slack u b pa pb ga gb cb D)
    (hb : cb ≤ u^2*ga + D - 2*u*P - b^2*gb) :
    U ≤ 2*cmp u b pa pb ga gb cb := by
  have h := OrderedRing.mul_le_mul_of_nonneg_left hs hu
  unfold slack at ha
  unfold cmp
  grind

theorem estimate_error (a b u L ca cb pa pb ga gb xi D e mu : R)
    (hm : mu*b=a+u)
    (he : 2*b*e = D+b^2*gb+xi-u^2*ga) :
    join a b u ca cb pa pb ga gb =
      ca+(1+L)*xi+score a b u L ga gb xi e
      +(1+mu)*(cb-xi)+mu*slack u b pa pb ga gb cb D := by
  unfold score join slack
  grind

theorem prefix_identity (a u x t L ca cb pa pb ga gb : R)
    (hu : u=a*x) (ha : a+u+x=1) (hl : (1+L)*x^2=1) :
    join a (x-t) u ca cb pa pb ga gb =
    ca+(1+L)*cb+L*(cmp u (x-t) pa pb ga gb cb-t*((u+(x-t))*gb-(pa-pb))) := by
  have h1 : 2*(a+u)=L*(x-u) := by grind
  have h2 : a^2-u^2=L*u^2 := by grind
  unfold join cmp
  grind

omit [LE R] [LT R] [IsLinearOrder R] [LawfulOrderLT R] [OrderedRing R] in
theorem crossing (u b v l cb cf pa pb pf ga gb gf : R) :
    cmp u (b+v+l) pa pf ga gf (join b l v cb cf pb pf gb gf) -
      cmp v l pb pf gb gf cf =
    cmp u b pa pb ga gb cb - (v+l)*((u+b)*gb-(pa-pb)) +
      (b+u)*((v+l)*gb-pb+pf) := by
  unfold cmp join
  grind

theorem cancel_price (t u v : R) (ht : 0 < t) (h : t*u ≤ t*v) : u ≤ v := by
  apply Classical.byContradiction
  intro hh
  have hv : 0 < u-v := by grind
  have hm := OrderedRing.mul_pos ht hv
  grind

/-- Adding F to B contributes two nonnegative slacks at the anchor.
    Here D = ||yB - yA||², E = ||yF - yA||² and Q = <gB,yA-yB>. -/
theorem slack_add (u b v l pa pb pf ga gb gf cb cf D E Q : R)
    (hv : 0 ≤ v) (hs : Q ≤ pa-pb)
    (hf : cf ≤ D+2*v*Q+v^2*gb-E+2*l*(pa-pf)-l^2*gf) :
    slack u b pa pb ga gb cb D ≤
      slack u (b+v+l) pa pf ga gf (join b l v cb cf pb pf gb gf) E := by
  have h := OrderedRing.mul_le_mul_of_nonneg_left hs hv
  unfold slack join
  grind

def pot (a z : R) : R := (z-a)*(1-z)
def crossZ (a u b pa pb ga gb cb : R) : R :=
  cmp u b pa pb ga gb cb - (1-(a+u+b))*((b+u)*gb-(pa-pb))

theorem crossingZ (a u b v l cb cf pa pb pf ga gb gf : R) :
    let z := a+u+b
    let y := z+v+l
    crossZ a u (b+v+l) pa pf ga gf (join b l v cb cf pb pf gb gf) -
      crossZ a u b pa pb ga gb cb =
    cmp v l pb pf gb gf cf + pot a z * gb - pot a y * gf -
    (z+y-a-1)*(pb-pf) := by
  dsimp only
  unfold crossZ pot
  have h := crossing u b v l cb cf pa pb pf ga gb gf
  grind

theorem endpoints (a z y v l B F : R)
    (hy : y=z+v+l) (hp : 0 < v+l)
    (h0 : F*v^2=z^2-B*pot a z)
    (h1 : F*l^2=y^2-B*pot a y) :
    (F-1)*(l-v)-B*(z+y-a-1)=2*(z+v) := by
  have hh : (v+l)*((F-1)*(l-v)-B*(z+y-a-1)-2*(z+v))=0 := by
    unfold pot at *
    grind
  grind

theorem fill_identity (a z y v l B F cd cf pb pf gb gf Z Z' : R)
    (hy : y=z+v+l) (hp : 0 < v+l)
    (h0 : F*v^2=z^2-B*pot a z) (h1 : F*l^2=y^2-B*pot a y)
    (hx : Z'-Z = cmp v l pb pf gb gf cf + pot a z * gb - pot a y * gf -
      (z+y-a-1)*(pb-pf)) :
    join z l v cd cf pb pf gb gf =
      cd+F*cf+B*(Z'-Z)+(F-1-B)*cmp v l pb pf gb gf cf := by
  have hl := endpoints a z y v l B F hy hp h0 h1
  rw [hx]
  unfold join cmp
  grind

/-- Sum of four prefix quantities with respective weights
    1-w1, w1-w2, w2-w3 and w3. -/
def mix (w1 w2 w3 q0 q1 q2 q3 : R) : R :=
  (1-w1)*q0+(w1-w2)*q1+(w2-w3)*q2+w3*q3

/-- Set r0 = Λ0 C0 and ri = Λi Ci + αi Ri for i>0. -/
theorem raw_balance (a p0 p1 p2 p3 r0 r1 r2 r3 z0 z1 z2 z3 L b1 b2 b3 w1 w2 w3 : R)
    (h0 : p0=a+r0+L*z0)
    (h1 : p1=p0+r1+b1*(z1-z0))
    (h2 : p2=p1+r2+b2*(z2-z1))
    (h3 : p3=p2+r3+b3*(z3-z2))
    (u1 : w1*b1=L) (u2 : w2*b2=L) (u3 : w3*b3=L) :
    mix w1 w2 w3 p0 p1 p2 p3 = a+L*z3+r0+w1*r1+w2*r2+w3*r3 := by
  unfold mix
  grind

def errorTerm (m e u : R) : R := (1+m)*e+m*u

/-- t=λ for the first suffix and t=α_i otherwise.
    For i=0 the R term comes from the full suffix. -/
theorem margin (F x c t r m u : R)
    (hx : x ≤ c) (hu : 0 ≤ u) (hm : 0 ≤ m)
    (hr : u ≤ 2*r) (ht : 2*m ≤ t) (hf : 1+t ≤ F) :
    F*x + errorTerm m (c-x) u ≤ F*c + t*r := by
  have q : 0 ≤ t := by grind
  have h := OrderedRing.mul_le_mul_of_nonneg_left hr q
  have b := OrderedRing.mul_le_mul_of_nonneg_right ht hu
  have hc : 0 ≤ F-1-m := by grind
  have j := OrderedRing.mul_le_mul_of_nonneg_left hx hc
  unfold errorTerm
  grind

/-- wi is a survival weight. zi collects the nonnegative comparison credit
    and the priced child in each term of raw_balance. ei is errorTerm. -/
theorem weighted_scores (x e p0 p1 p2 p3 s0 s1 s2 s3 w1 w2 w3
    z0 z1 z2 z3 f0 f1 f2 f3 e0 e1 e2 e3 : R)
    (hw1 : 0 ≤ w1) (hw2 : 0 ≤ w2) (hw3 : 0 ≤ w3)
    (raw : mix w1 w2 w3 p0 p1 p2 p3 = x+e+z0+w1*z1+w2*z2+w3*z3)
    (o0 : p0=s0+e+e0)
    (o1 : p1=s1+e+e0+e1)
    (o2 : p2=s2+e+e0+e1+e2)
    (o3 : p3=s3+e+e0+e1+e2+e3)
    (m0 : f0+e0 ≤ z0) (m1 : f1+e1 ≤ z1) (m2 : f2+e2 ≤ z2) (m3 : f3+e3 ≤ z3) :
    x+f0+w1*f1+w2*f2+w3*f3 ≤ mix w1 w2 w3 s0 s1 s2 s3 := by
  have q1 := OrderedRing.mul_le_mul_of_nonneg_left m1 hw1
  have q2 := OrderedRing.mul_le_mul_of_nonneg_left m2 hw2
  have q3 := OrderedRing.mul_le_mul_of_nonneg_left m3 hw3
  rw [o0, o1, o2, o3] at raw
  unfold mix at *
  grind

/-- n0 includes A and B0. Counts and allowances absorb the parent price.
    ki is the i-th stopping allowance, and k is the weighted child cost. -/
theorem fourth_passes (w1 w2 w3 n0 n1 n2 n3 k k0 k1 k2 k3 s0 s1 s2 s3 : R)
    (hw : 0 < w3) (ha : w3 ≤ w2) (hb : w2 ≤ w1) (hc : w1 ≤ 1)
    (avg : n0+w1*n1+w2*n2+w3*n3-k ≤ mix w1 w2 w3 s0 s1 s2 s3)
    (cost : k ≤ mix w1 w2 w3 k0 k1 k2 k3)
    (f0 : s0 < n0-k0) (f1 : s1 < n0+n1-k1) (f2 : s2 < n0+n1+n2-k2) :
    n0+n1+n2+n3-k3 ≤ s3 := by
  have p := OrderedRing.mul_le_mul_of_nonneg_left (show s0 ≤ n0-k0 by grind)
    (show 0 ≤ 1-w1 by grind)
  have q := OrderedRing.mul_le_mul_of_nonneg_left (show s1 ≤ n0+n1-k1 by grind)
    (show 0 ≤ w1-w2 by grind)
  have r := OrderedRing.mul_le_mul_of_nonneg_left (show s2 ≤ n0+n1+n2-k2 by grind)
    (show 0 ≤ w2-w3 by grind)
  unfold mix at *
  apply cancel_price w3 _ _ hw
  grind


/-- Trace c n k means c is the signed block quantity, n is the price times
    its observation count, and k is the corresponding allowance. During a
    variable call an unfinished prefix has k=n-score. The third parameter
    is reset to the mass-based budget when a stopping test is certified. -/
inductive Trace : R → R → R → Prop where
  | leaf (c n k : R) (hc : 0 ≤ c) (hn : n ≤ k) : Trace c n k
  | fixed (c ca cb a ka b kb k L r : R)
      (left : Trace ca a ka) (right : Trace cb b kb)
      (hl : 0 ≤ L) (hr : 0 ≤ r)
      (split : c=ca+(1+L)*cb+L*r)
      (cost : ka+(1+L)*kb ≤ k) :
      Trace c (a+(1+L)*b) k
  | attach (c ca cb a ka b kb F inc m u : R)
      (path : Trace ca a ka) (child : Trace cb b kb)
      (hm : 0 ≤ m) (hu : 0 ≤ u)
      (obs : c=ca+inc+errorTerm m (cb-(b-kb)) u) :
      Trace c (a+F*b) (ka+F*b-inc)
  | stop (c n k s : R) (path : Trace c n (n-s)) (test : n-k ≤ s) :
      Trace c n k
  | finish (c w1 w2 w3 n0 n1 n2 n3 k k0 k1 k2 k3 s0 s1 s2 s3 : R)
      (path : Trace c (n0+n1+n2+n3) (n0+n1+n2+n3-s3))
      (hw : 0 < w3) (ha : w3 ≤ w2) (hb : w2 ≤ w1) (hc : w1 ≤ 1)
      (avg : n0+w1*n1+w2*n2+w3*n3-k ≤ mix w1 w2 w3 s0 s1 s2 s3)
      (cost : k ≤ mix w1 w2 w3 k0 k1 k2 k3)
      (f0 : s0 < n0-k0) (f1 : s1 < n0+n1-k1) (f2 : s2 < n0+n1+n2-k2) :
      Trace c (n0+n1+n2+n3) k3

theorem paid (c n k : R) (t : Trace c n k) : n-k ≤ c := by
  induction t with
  | leaf => grind
  | fixed c ca cb a ka b kb k L r _ _ hl hr spl cost ia ib =>
    have x := OrderedRing.mul_nonneg hl hr
    have y := OrderedRing.mul_le_mul_of_nonneg_left ib hl
    grind
  | attach c ca cb a ka b kb F inc m u _ _ hm hu obs ia ib =>
    have x := OrderedRing.mul_nonneg hm hu
    have y := OrderedRing.mul_le_mul_of_nonneg_left ib hm
    unfold errorTerm at obs
    grind
  | stop => grind
  | finish c w1 w2 w3 n0 n1 n2 n3 k k0 k1 k2 k3 s0 s1 s2 s3 _
      hw ha hb hc avg cost f0 f1 f2 ih =>
    have h := fourth_passes w1 w2 w3 n0 n1 n2 n3 k k0 k1 k2 k3 s0 s1 s2 s3
      hw ha hb hc avg cost f0 f1 f2
    grind


/-- k=4*ζ*m^nu. The zero-gradient case is covered by the second disjunct. -/
theorem local_bound (M g t n k C : R) (hm : 1 ≤ M) (hg : 0 ≤ g)
    (ht : 0 < t) (hk : 0 ≤ k) (hnn : 0 ≤ n)
    (price : 4*(t*k) = M^2*g ∨ (g = 0 ∧ C = 0))
    (tr : Trace C (t*n) (t*k)) (cap : C ≤ (1+M^2)*g) :
    n ≤ 9*k ∧ -(M^2*g)/4 ≤ C := by
  have h := paid C (t*n) (t*k) tr
  have m : 0 ≤ M^2-1 := by
    have h1 : 0 ≤ M-1 := by grind
    have h2 : 0 ≤ M+1 := by grind
    have h3 := OrderedRing.mul_nonneg h1 h2
    grind
  have a := OrderedRing.mul_nonneg m hg
  have hn : 0 ≤ t*n := by
    have h0 : 0 ≤ t := by grind
    exact OrderedRing.mul_nonneg h0 (by grind)
  have h0 : 0 ≤ t := by grind
  have b := OrderedRing.mul_nonneg h0 hk
  constructor
  · apply cancel_price t _ _ ht
    grind
  · grind

/-- M, p, G and D are terminal mass, shifted value, squared gradient,
    and squared shifted distance. Each transition doubles the mass.
    The final two hypotheses at each stage are the block inequalities at
    the optimum and at the previous shifted observation, respectively. -/
inductive Stages (r2 f0 fmin : R) : R → R → R → R → Prop where
  | first (M p G D g C : R) (hm : 1 ≤ M) (hg : 0 ≤ g) (ht : 0 ≤ G)
      (hd : 0 ≤ D) (hp : fmin ≤ p) (hc : 0 ≤ C)
      (hopt : C+D+2*M*(p-fmin)+M^2*G ≤ r2)
      (hprev : C+2*M*(p-(f0-g/2))+M^2*G ≤ g) :
      Stages r2 f0 fmin M p G D
  | next (M p G D p' G' D' C : R) (pr : Stages r2 f0 fmin M p G D)
      (ht : 0 ≤ G') (hd : 0 ≤ D') (hp : fmin ≤ p')
      (hc : -(M^2*G) ≤ C)
      (hopt : C+D'+2*(2*M)*(p'-fmin)+(2*M)^2*G' ≤ D)
      (hprev : C+2*(2*M)*(p'-p)+(2*M)^2*G' ≤ 0) :
      Stages r2 f0 fmin (2*M) p' G' D'

theorem telescoping (r2 f0 fmin M p G D : R)
    (runs : Stages r2 f0 fmin M p G D) :
    1 ≤ M ∧ 0 ≤ G ∧ 0 ≤ D ∧ fmin ≤ p ∧
    D+2*M*(p-fmin)+M^2*G ≤ r2 ∧ 2*M*(p-f0)+M^2*G ≤ 0 := by
  induction runs with
  | first M p G D g C hm hg ht hd hp hc hopt hprev =>
    have h1 : 0 ≤ M-1 := by grind
    have h2 := OrderedRing.mul_nonneg h1 hg
    grind
  | next M p G D p' G' D' C _ ht hd hp hc hopt hprev ih =>
    have h1 : 0 ≤ M := by grind
    have h2 : 0 ≤ p-fmin := by grind
    have h3 : 0 ≤ G := by grind
    have h4 := OrderedRing.mul_nonneg h1 h2
    have h5 := OrderedRing.mul_nonneg (OrderedRing.mul_nonneg h1 h1) h3
    grind

theorem final_guarantees (r2 f0 fmin M p G D : R)
    (runs : Stages r2 f0 fmin M p G D) :
    2*M*(p+G/2-fmin) ≤ r2 ∧ M^2*G ≤ r2 ∧ M*G ≤ 2*(f0-fmin) := by
  have h := telescoping r2 f0 fmin M p G D runs
  have m : 0 < M := by grind
  have mn : 0 ≤ M := by grind
  have a := OrderedRing.mul_nonneg mn (show 0 ≤ p-fmin by grind)
  have b := OrderedRing.mul_nonneg mn (show 0 ≤ G by grind)
  have c := OrderedRing.mul_nonneg (show 0 ≤ M-1 by grind) b
  refine ⟨?_, ?_, ?_⟩
  · grind
  · grind
  · apply cancel_price M _ _ m
    grind

end Silver
#print axioms Silver.retain
#print axioms Silver.slack_add
#print axioms Silver.estimate_error
#print axioms Silver.prefix_identity
#print axioms Silver.crossingZ
#print axioms Silver.endpoints
#print axioms Silver.fill_identity
#print axioms Silver.raw_balance
#print axioms Silver.margin
#print axioms Silver.weighted_scores
#print axioms Silver.fourth_passes
#print axioms Silver.paid
#print axioms Silver.local_bound
#print axioms Silver.final_guarantees
\end{lstlisting}

\codefile{lean/Numbers.lean}{Integer comparisons for the cost inequalities.}
\begin{lstlisting}
import Std
/- Section 6, the integer part of the cost certificate. Coefficient signs
   and two grids of values are checked by kernel computation. The analytic
   interpretation of the Taylor bounds remains in the paper. -/
namespace Silver
set_option maxHeartbeats 15000000
set_option maxRecDepth 16384

def majorant (r s a : Nat) : Prop := r^400 * 1000000^511 ≤ s^400 * a^511
instance (r s a : Nat) : Decidable (majorant r s a) := by
  unfold majorant
  infer_instance

theorem envelopes :
    majorant 43 100 516520 ∧ majorant 17 50 429786 ∧
    majorant 57 2500 51836 ∧ majorant 19 2000 26122 ∧
    majorant 513 80000 19204 ∧
    1000*400*111*(3*511*93^3*100 + 622*100^3*7) < 89*2*511^2*3*511*93^3*100 := by
  decide +kernel

theorem leafPowers :
    (List.range 209).all (fun i => decide ((i+2)^511 ≤ 4^511 * (i+1)^400)) = true := by
  decide +kernel

theorem exponent :
    2*10000^2 < 14143^2 ∧ (24143:Nat)^400 < 2^511 * 10000^400 ∧
    511*40 > 51*400 ∧ (118:Nat)^400 < 29^400*3^511 ∧
    5^511 < 3^511 * 2^400 ∧ 9*4*151*5 < 96*150*2 := by decide +kernel

/- x=A/D, δ=t/E, a=(D-A)/H, H=D+A.
   'major r s a n d' equals scale*d^3 times U(n/d;r/s,a/10^6).
   For the fills the Taylor variable is δ/.057 - 1, common to all three. -/
def scale : Int := 1000000*6*511^3*(43*17*57)^3
def major (r s a n d : Int) : Int :=
  let v := r*d
  let w := s*n-v
  (scale / (1000000*6*511^3*r^3))*a*
   (6*511^3*v^3 + 6*400*511^2*v^2*w - 3*400*111*511*v*w^2 + 400*111*622*w^3)
def u1 := major 43 100 516520
def u2 := major 17 50 429786
def pE (X : Int) : Int :=
  let A := 382+413*X
  let D := 1000*(1+X)
  let H := D+A
  150*D^3*u1 (D-A) H + 151*H^3*(u1 A D - scale*D^3)

/- The arguments r,s are the two remaining fractions in twentieths.
   For c=p/q, multD is (20*E*q)^2 times D_i.
   multN is H*(20*E*q)^2 times N_i.
   fill is 150*scale*E^3 times the bracket in the sum for F_V. -/
def multD (E t r s p q : Int) : Int :=
  ((20*E-r*t)*p)^2 - ((20*E-s*t)*(q-p))^2
def multN (A H E t r s p q : Int) : Int :=
  (40*E*A-r*t*H)*r*t*p^2 - (40*E*A-s*t*H)*s*t*(q-p)^2
def fill (E t r s a : Int) : Int :=
  151*major 57 1000 a t E - 150*(
    (scale/(511*20))*400*(r-s)*t*E^2 +
    (scale/(2*511^2*400))*400*111*(r^2-s^2)*t^2*E)

def pV (X Y : Int) : Int :=
  let A := 382+413*X
  let D := 1000*(1+X)
  let H := D+A
  let E := 1000*(1+Y)
  let t := 44+70*Y
  let L := scale*E^3 - (scale/511)*400*t*E^2 - (scale/1000)*89*t^2*E
  let d1 := multD E t 20 8 2 3
  let d2 := multD E t 8 3 2 3
  let d3 := multD E t 3 0 3 4
  150*A^2*d1*d2*d3 * (D^3*E^3*u1 (D-A) H + H^3*(u2 (A*E-t*D) (D*E) - D^3*L))
    + (D^2-A^2)*H^2*D^3*(
      multN A H E t 20 8 2 3 * d2*d3 * fill E t 20 8 51836 +
      multN A H E t 8 3 2 3 * d1*d3 * fill E t 8 3 26122 +
      multN A H E t 3 0 3 4 * d1*d2 * fill E t 3 0 19204)

/- Negatives of the integer-cleared coefficients, with X increasing
   along each row, Y increasing between rows. -/
def horner (x : Int) (row : List Int) : Int :=
  row.foldr (fun z w => z+x*w) 0
def eval (x y : Int) (cs : List (List Int)) : Int :=
  horner y (cs.map (horner x))

def cE : List (List Int) := [
  [2526352771722369961193889999117220224000000000,
   19045290772846331670146098637754432576000000000,
   53462210677728143543542978902672300000000000000,
   73777107677894300901645510016711803120000000000,
   53106547187348923723169083573831402320000000000,
   18662111739434709546838251367357969776000000000,
   2389397814058116486950241724010931984000000000]]

def cV : List (List Int) := [
  [361801114878875669700289355322752026938431132382010653264768221891788800000000000000000,
   5307024467442801819639466907330561848313565282969029521737662503216742400000000000000000,
   25175578810192188092117499439961774408996785087401134871506422933644902400000000000000000,
   59424106640680837630760517432033118795936778476685350417057044163775692800000000000000000,
   79866649621296351012481195851516497307977501593980826953262669202718720000000000000000000,
   63249833999001544510283332573043976406074813678552865177360927578862387200000000000000000,
   28473985761503141749666421164970301727116105340864988882097306423892377600000000000000000,
   6343243886206532991286395450246869068289679001563700763123910335633817600000000000000000,
   446193674561208118411263463714293787360760470114636325329504403403571200000000000000000],
  [10027950205205237631952550525253192584318474429471305611207124789808332800000000000000000,
   104113908994563177517316958815770827778597921176973355512026650970056294400000000000000000,
   431756157806985236221896201809390011269397324650934579473336179584558694400000000000000000,
   961789234117035113066559886191184259224534272517783835662291918826294476800000000000000000,
   1274281836865643920997312932241704715291708203041975768833440476687237120000000000000000000,
   1031916453370518952752365164069650523297935808370986461017307153572246323200000000000000000,
   497217040330742672073098180895524611771125463070873428363464534503561625600000000000000000,
   128829070253677022783710021082539520674162770969129466084654733203184025600000000000000000,
   13365681430217483629048711666718290168674569969985558169157297889293107200000000000000000],
  [58251128353987212586043424119302332912939055389337574845347022535393280000000000000000000,
   568951125981863119076646609397477833610025704284587599464122919168245760000000000000000000,
   2287858346537283576611459329968238977775190541095366448660473742014545920000000000000000000,
   5025805336443041659572865920364021237393626830485943910534814316321832960000000000000000000,
   6645482424574219375487700082581449045781002704191490971348606970704691200000000000000000000,
   5429738259824015557387146747096176024514862228117455733582617833420881920000000000000000000,
   2673437476050171585203094026295335038478607961129495738976188282007715840000000000000000000,
   721064362790228013859350324792081068033659151888618684316837511369850880000000000000000000,
   80529709139847382478153237562060710130658390634049689854962103768842240000000000000000000],
  [159797592686692412234499733960602690125522812538051348054231927148773376000000000000000000,
   1532958954212216231406423563965578195620608244562233129283749638022627328000000000000000000,
   6110423955887076651529048575407778178100579074322942389433474099705806848000000000000000000,
   13383626314077055080570127861363903805765759944732141976430252412492578816000000000000000000,
   17726352952749389309470995556036557651135848462662654024605281370950860800000000000000000000,
   14572549510253556310944665873596661538632645026610838066014865362419974144000000000000000000,
   7257233233433408471511927641707077736589825783158557544103643925194473472000000000000000000,
   1994309858708880286186581412869649824669439278899920489493759734174973952000000000000000000,
   229636901610063248401723822539427066400765109753402135583564897774731264000000000000000000],
  [251031928604397525585625158701472577736517654868266094404179194313441280000000000000000000,
   2407765440391494217612293091301901050079863823823958883462030752706723840000000000000000000,
   9610610815938461749042492402713690216801795020788119215800643757476413440000000000000000000,
   21106046553478585594412846877794735639995657678773319468029756655054356480000000000000000000,
   28065998469382452257904236847806034167918412438668654402232379132821504000000000000000000000,
   23201477676596451322962406659605123288394648376362740048172809609756344320000000000000000000,
   11643915683656856194197588000256145109580355194227096309609137869533020160000000000000000000,
   3234721518697271507346024812648981354810289935604575986455272587802050560000000000000000000,
   378454290269001501857865211314908346280363802072959057501038843480145920000000000000000000],
  [240646151925421245761477306291981497298249325900469009891605973303296000000000000000000000,
   2338689714456884995276182971442136624781105965721002417928292755570688000000000000000000000,
   9421797013188054692980475540993598786849448345812221276066279379959808000000000000000000000,
   20842967127973846914767642167744363489594774559475093500931472341467136000000000000000000000,
   27892259591912633888114505246327944286756049986507986898548448971980800000000000000000000000,
   23197092712893136203493691080608301980843971693950063019538831208218624000000000000000000000,
   11714818510467722122119552819294486281828673350405639108257410120794112000000000000000000000,
   3277684734974864124268351183134078652364041543548409962896061768916992000000000000000000000,
   386913021507113944636866138410469872015841975216919577131246580588544000000000000000000000],
  [140600842134018234188165984325138328494754272803701071579459513876480000000000000000000000,
   1407576864016506922119665361052656553358024526163751436679972927242240000000000000000000000,
   5778091551657049855822274456895715760295740667454449422624017294295040000000000000000000000,
   12949271238861319521955084468156593973850668388298541605067564714721280000000000000000000000,
   17495157544121761668344795452441070361624949036439208847167625448448000000000000000000000000,
   14658036535151530074489462002626583316933810104275638346864953616773120000000000000000000000,
   7446787521589251803157886131826598008897893211277838638631415995125760000000000000000000000,
   2094057308050373421806961919566675148862372099087229383154469632552960000000000000000000000,
   248304485722265356159999140046540723546710369315415687570495000965120000000000000000000000],
  [46796948557878449474013889007688636581989989119346611196794103398400000000000000000000000,
   497699536176113792596371811490906518143110870320022184301311619891200000000000000000000000,
   2115415323572264916401278000009805369575236846708477821943313052467200000000000000000000000,
   4847163585870144505657896477946519615819419022254121162375847200358400000000000000000000000,
   6647044937661335716284747273778887273768207999618139932865872967680000000000000000000000000,
   5625924696121882680686281987130128869340083410993309231266451441049600000000000000000000000,
   2877283428594712068991117492071460554384618511469171577927232559308800000000000000000000000,
   812125319956718178881277191689272212320771637417303413907055244492800000000000000000000000,
   96372499376240290270785301876058375303944381712426405317480531353600000000000000000000000],
  [7211384605943817703645956024993161994450665693054913731327528140800000000000000000000000,
   88844031021404548793797266143442828096742723430399182405581063782400000000000000000000000,
   405694326899026620015273134980171182981444830211969400178828535398400000000000000000000000,
   968766640058550058685581135439987817418010075069991950406508223692800000000000000000000000,
   1362858853827224287984621463113812508958121277560529638558547184640000000000000000000000000,
   1171934616951419756747063099962992807725204200584394859308073914675200000000000000000000000,
   604707433967074727614104055247596060703312328145347451366225576857600000000000000000000000,
   171162041639668410593776381996818632138851154833637870238061241241600000000000000000000000,
   20235330282198121956303683721582910552675407992028417143066571571200000000000000000000000],
  [188441438088063548035926124823314044233287778281978675875446784000000000000000000000000,
   4982372039413759602133839786000890906467886172145495867016036352000000000000000000000000,
   28038169389322035404990651118001335281904649056408358535204831232000000000000000000000000,
   73767613447491626575495730231974813905144079145475215217848377344000000000000000000000000,
   109424622342215943338497002834861738251054346361476165122821171200000000000000000000000000,
   96953549886752092550284053353710517637419936261698807130076496896000000000000000000000000,
   50769888199994069714607247636968182678664012279005062470001486848000000000000000000000000,
   14399491170102506670716589111474282426543534200662034439438547968000000000000000000000000,
   1681905164300659682383541965175365060007697813062054564920805376000000000000000000000000]]

theorem positive :
    cE.length = 1 ∧ cV.length = 10 ∧
    cE.all (fun row => (row.length == 7) && row.all (fun z => decide (0 < z))) = true ∧
    cV.all (fun row => (row.length == 9) && row.all (fun z => decide (0 < z))) = true := by
  decide +kernel

def grid (j : Nat) : Bool :=
  (List.range 9).all fun i => decide (pV i j + eval i j cV = 0)

theorem evaluations :
    (List.range 7).all (fun i => decide (pE i + eval i 0 cE = 0)) = true ∧
    (List.range 10).all grid = true := by
  decide +kernel

end Silver
#print axioms Silver.envelopes
#print axioms Silver.leafPowers
#print axioms Silver.exponent
#print axioms Silver.positive
#print axioms Silver.evaluations
\end{lstlisting}

\codefile{lean/Tree.lean}{Certificates for the 17-node and 25-node trees.}
\begin{lstlisting}
import Std
/- Section 7. Kernel calculations in integer coordinates. The multipliers
   are the rational solution of the indicated linear system, multiplied
   by den. The proof below checks the expanded residual directly.
   s and z are the denominators of block data and cost upper bounds. -/
namespace BranchTree
set_option maxHeartbeats 20000000
set_option maxRecDepth 65536

structure Node where
  parent : Nat
  mass : Nat
  excess : Nat
  elapsed : Nat
  terminal : Nat
  reach : Nat
  upper : Nat
  cum : Nat
deriving Inhabited
structure Weight where
  i : Nat
  j : Nat
  num : Nat

structure Rule where
  top : Nat
  bot : Nat
  coins : Nat
  s : Nat
  z : Nat
  nodes : List Node
  den : Nat
  bs : List Weight
  ss : List Weight
  idx : List Nat
  gram : List (List Int)

def Rule.n (r : Rule) : Nat := r.nodes.length
def Rule.node (r : Rule) (i : Nat) : Node := r.nodes[i]?.getD default

def valid (r : Rule) : Bool :=
  r.den > 0 && r.den % (2^r.coins) == 0 && r.s > 0 && r.z > 0 &&
  (r.node 0).reach == 2^r.coins &&
  (List.range r.n).all fun i =>
    let t := r.node i
    let p := r.node t.parent
    let children := (r.nodes.drop 1).filter fun x => x.parent == i
    t.reach > 0 && t.reach == t.terminal + (children.map Node.reach).sum &&
    (if children.isEmpty then t.terminal > 0 && t.elapsed == r.s
      else t.terminal == 0) &&
    t.mass > 0 && t.mass < r.s &&
    (if i == 0 then t.excess == 0 && t.elapsed == t.mass && t.cum == t.upper
      else t.parent < i && t.excess > 0 &&
        t.elapsed == p.elapsed + t.excess + t.mass && t.cum == p.cum + t.upper) &&
    t.upper^r.top * r.s^r.bot ≥ t.mass^r.bot * r.z^r.top && t.cum < r.z

def multipliers (r : Rule) : Bool :=
  (r.bs.all fun w => w.i > 0 && w.i < r.n && w.j < r.n && w.num > 0) &&
  (r.ss.all fun w => w.i < r.n && w.j < r.n && w.i != w.j &&
    (r.node w.i).terminal == 0 && w.num > 0)

/- Coordinate order y0,...,y(n-1),g0,...,g(n-1); last row for p.
   Every coefficient of F - sum lambda D is scaled by 2 s^2 den. -/
abbrev Mat := List (List Int)
abbrev Term := Nat × Nat × Int
abbrev Form := List Term
def g (r : Rule) (i : Nat) := r.n+i
def pair (i j : Nat) (v : Int) : Form := [(i,j,v),(j,i,v)]
def dp (r : Rule) (i j : Nat) (v : Int) : Form := [(2*r.n,i,v),(2*r.n,j,-v)]
def outer (items : List (Nat × Int)) (v : Int) : Form :=
  items.flatMap fun a => items.map fun b => (a.1,b.1,v*a.2*b.2)
def join (r : Rule) (i : Nat) : Form :=
  let t := r.node i
  let j := t.parent
  let d : Int := (r.node j).elapsed
  let w : Int := t.reach * (r.den / 2^r.coins)
  let m : Int := t.mass
  let e : Int := t.excess
  let h : Int := t.elapsed
  dp r j i (4*w*r.s*(d+e)) ++
  [(g r j,g r j,2*w*(d*d-e*e)), (g r i,g r i,-2*w*(h*h-m*m))]
def comparison (r : Rule) (v : Weight) : Form :=
  let i := v.i
  let j := v.j
  let t := r.node i
  let a := t.parent
  let u : Int := t.excess
  let s : Int := r.s
  let w : Int := v.num
  let m : Int := t.mass
  dp r i j (4*s*w*m) ++ outer [(a,s),(g r a,-u),(j,-s)] (-2*w) ++
  outer [(i,s),(j,-s)] (2*w) ++ [(g r i,g r i,2*w*m*m)]
def support (r : Rule) (w : Weight) : Form :=
  let v : Int := w.num*r.s*r.s
  dp r w.i w.j (2*v) ++ pair (g r w.i) w.j v ++ pair (g r w.i) w.i (-v)
def terms (r : Rule) : Form :=
  ((List.range r.n).drop 1).flatMap (join r) ++
  r.bs.flatMap (comparison r) ++ r.ss.flatMap (support r)
def update (A : Mat) (item : Term) : Mat :=
  A.modify item.1 fun row => row.modify item.2.1 fun v => v+item.2.2
def matrix (r : Rule) : Mat :=
  (terms r).foldl update (List.replicate (2*r.n+1) (List.replicate (2*r.n) 0))
def dot (a b : List Int) := (List.zipWith (· * ·) a b).sum
def V (r : Rule) : List Int :=
  (r.nodes.map fun t => (Int.ofNat (r.node 0).mass - t.elapsed)) ++
  List.replicate r.n (Int.ofNat r.s)
def normal (r : Rule) (A : Mat) : Bool :=
  A.length == 2*r.n+1 && A.all (fun row => row.length == 2*r.n) &&
  (A[2*r.n]?.getD []).all (fun z => z == 0) &&
  ((A.take (2*r.n)).drop 1).all (fun row => dot row (V r) == 0) &&
  (List.range r.n).all fun j =>
    (r.node j).terminal == 0 || ((A[g r j]?.getD []).drop 1).all fun z => z == 0

def ids (r : Rule) :=
  ((List.range r.n).drop 1) ++
  (((List.range r.n).drop 1).filter (fun i => (r.node i).terminal == 0)).map (g r)
def reduced (r : Rule) (A : Mat) : Mat :=
  r.idx.map fun i => r.idx.map fun j => ((A[i]?.getD [])[j]?.getD 0)

/- Gram rows approximate a square root of the reduced form at scale 10^12.
   Check that the difference is strictly diagonally dominant with positive
   diagonal. All comparisons involve integers. -/
def dominance (r : Rule) (A : Mat) : Bool :=
  let d : Int := 2*r.den*r.s*r.s
  let m := r.idx.length
  r.idx == ids r && r.gram.length == m && A.length == m &&
  r.gram.all (fun row => row.length == m) &&
  (List.range m).all fun i =>
    let row := A[i]?.getD []
    let l := r.gram[i]?.getD []
    let diff := List.zipWith (fun a b => a*(10^24) - d*dot l b) row r.gram
    row.length == m &&
    decide (2*(diff[i]?.getD 0) > Int.ofNat (diff.map Int.natAbs).sum)


def tree17 : Rule where
  top := 4
  bot := 3
  coins := 7
  s := 10000
  z := 100000000
  nodes := [
    ⟨0,1438,0,1438,0,128,23351736,23351736⟩,
    ⟨0,60,13,1511,0,14,2155825,25507561⟩,
    ⟨1,6752,1737,10000,14,14,74485944,99993505⟩,
    ⟨0,179,67,1684,0,20,4893728,28245464⟩,
    ⟨3,6423,1893,10000,20,20,71746950,99992414⟩,
    ⟨0,557,211,2206,0,26,11465458,34817194⟩,
    ⟨5,5651,2143,10000,26,26,65176943,99994137⟩,
    ⟨0,949,530,2917,0,68,17098172,40449908⟩,
    ⟨7,5010,2073,10000,13,13,59549525,99999433⟩,
    ⟨7,1004,407,4328,0,24,17836116,58286024⟩,
    ⟨9,3116,2556,10000,18,18,41705957,99991981⟩,
    ⟨7,342,128,3387,0,16,7952792,48402700⟩,
    ⟨11,4138,2475,10000,16,16,51593248,99995948⟩,
    ⟨7,110,27,3054,0,15,3396601,43846509⟩,
    ⟨13,4632,2314,10000,15,15,56146982,99993491⟩,
    ⟨9,522,114,4964,0,6,10920761,69206785⟩,
    ⟨15,2079,2957,10000,6,6,30788666,99995451⟩]
  den := 25411351611319009794236429639386333576469560085099498113530643010672704307378640000000000
  bs := [
    ⟨1,0,4759607194866620922722009027361054084845999283822460405658758136503509152607765595493280000⟩,
    ⟨1,1,1098462574074269737027284095471782288731268939042875692668546226726646425161381724461044000⟩,
    ⟨2,2,131454557342472397423656374919912442866324314011374937714513089071490525493401218386875⟩,
    ⟨2,4,530811609076244714459658092572789811414538802980329956629298387701813941418114719113125⟩,
    ⟨2,15,2654872671481293875271767100746660479100479868475294439523511560820586506182812500000000⟩,
    ⟨3,0,8374241895659534005156547461835969688144783563955950228557953813465280115956571962560000⟩,
    ⟨3,1,1089452059893070779211899847888325412366228414591121253095553862663446148341849772331920000⟩,
    ⟨4,2,1263043996935339685221035469656253395204003872298031531275194835158381682815837500000000⟩,
    ⟨4,15,4390794264021686027134278068879706159393203456771726634560136639481979519156250000000000⟩,
    ⟨5,2,4513154636493834960665506567865959570184691346116276208483444353267804436304008800000⟩,
    ⟨5,3,242112065094735076763673755748766482438865521727083594469761383311145463574567464250320000⟩,
    ⟨6,8,3113962220377992798178584224466077004999659491258854732937673335104190812660588750000000⟩,
    ⟨6,15,7888047601076129811389368332436124681825779173898066227426607592156519749903125000000000⟩,
    ⟨7,5,109328935186584122892389810841888022444061035345089187300718378447255880140119409862240000⟩,
    ⟨7,11,385681138285414722681756312620903743842423295870541719609100209451312811850562771520000⟩,
    ⟨8,4,2597027148511562631510081886773756089113438789218534453453936876152976860392794375000000⟩,
    ⟨8,15,5104324150009230463542103859159508930614682701219150146096102114495995376514062500000000⟩,
    ⟨9,2,5067041020616574972899601692558635091471345403793344336314241828215172753337048860000⟩,
    ⟨9,11,250853925807951374599028206854730332597841120970199013213789513935819023274166019711280000⟩,
    ⟨10,2,124159863972904681854639195218041625854630270575796147782710721750146833245852035040000⟩,
    ⟨10,4,37608800384752134495469915866291773693174948925947257208025351655795602374920387200000⟩,
    ⟨10,6,2546725658486391161578374978459298351033779311728671700938041042529618425685487300800000⟩,
    ⟨10,12,6662348165455617987852907122854308937078789263111386415405463984538169615308531835200000⟩,
    ⟨10,15,15676459765192863576684969419013929328775730982039478076545762741584943231303125000000000⟩,
    ⟨10,16,8183258705026010217199399850594734812699211249110519017657293740143225819169462191760000⟩,
    ⟨11,11,1431447293430397304210532216901002072245818657040758865066594888813906047965337527360000⟩,
    ⟨11,13,1020293414745011358321248779256808945426184036298117437512202838218104689843538823960320000⟩,
    ⟨12,2,386982237179040297219702807788699692858924253852582819179176811557979288273562159820000⟩,
    ⟨12,4,78495665127364421254396331156064384417714471102872349672696156259967983605492618960000⟩,
    ⟨12,8,560742523113309847850382441167268216992439933134093141266231629360393796556133124080000⟩,
    ⟨12,14,5412647359672515889555592479783766772867502918903310146559436632229814902817482097140000⟩,
    ⟨12,15,8935263921511854342655904946089622061974503800935179344144862963497244240325000000000000⟩,
    ⟨13,5,190427041083929993209830528964879829975616081592481344591025381093962923029592785871120000⟩,
    ⟨13,7,4322575553031298977681949347276870334279140072123855068844793895303344952881444449239520000⟩,
    ⟨13,13,2418287386888095143320719372528591805740213167199587691055947620538336671906219153657760000⟩,
    ⟨14,6,4048759646477405228999016600588414777004184350417008466978079861163368044338440625000000⟩,
    ⟨14,15,6852787894772218866427205133413544013949255619056139076731672767345105762414062500000000⟩,
    ⟨15,9,716556052155502049034484109861699910954019996182618284271835270765989754998808653438240000⟩,
    ⟨15,15,166625497728058551073802404421857783511750576204574320938344692417052373984417974500880000⟩,
    ⟨16,10,15693320803014091210832907202132818569235351494450236926485720207080638402830196349360000⟩,
    ⟨16,12,1662563090522157534797712645586490260574097438127719763575855849616272352014554900640000⟩,
    ⟨16,15,9011744055411869522310341334848468205114346681977475226586301540503723605746875000000000⟩]
  ss := [
    ⟨0,1,27553450527783390020835479164124593439635969884086934415648999303100362470934682234626752⟩,
    ⟨0,3,9888700422786736066378135412018994779615246959316044193389882074388229517694860862800000⟩,
    ⟨0,5,10893313158348492278292890421853139342963121241489518443812711566585267171444033235325472⟩,
    ⟨0,8,1554488635590030105111541161898125414156814745323179416681643464042785433527531946784⟩,
    ⟨0,11,44139517748861120012588678283614061422327625867817828223202726909538487381916697680000⟩,
    ⟨0,15,16390321789300761317282497117404185156822866254889176283227264741883894278259222800000⟩,
    ⟨1,2,30798558152918639870614552722936236294681106823140591713599139328935317620542911680000⟩,
    ⟨1,3,7470865854591170001383023284282489960505616676497979701974333342825969635094612819791732⟩,
    ⟨1,4,174563849181051108061239404664860077305285204464940048542572348032584935239146964528396⟩,
    ⟨1,15,765415321884539894012195497167955753656839619323281982677656498124472526442552015440000⟩,
    ⟨3,2,444003489883895297007247970499489875064437170825891189645458937502826690478182602814996⟩,
    ⟨3,5,1356483360363820061826134850580081872645521586902696308798379254552719628632179181840000⟩,
    ⟨3,15,1582796857814227163053604492948456559477559489020592438997483161205770733193693349680000⟩,
    ⟨5,8,1156050181653924202192083066981967862067393156240071744853220706462905395292583039314608⟩,
    ⟨5,11,1181449970465054722363434323223988806970799257036530965792380185495206041362955109520000⟩,
    ⟨5,13,2214020939038023853936018289469503450613739115918594861959985005059244702486535763722688⟩,
    ⟨5,15,2879207782968889085726164423861029139548307035882113534255475975681260088843229426560000⟩,
    ⟨7,4,840414116977260114041265872320549085900003326398546434712183244523211153218469878276904⟩,
    ⟨7,6,165896523560065081098710427821819474442884654029196490235376395928478749970707681829384⟩,
    ⟨7,11,18752136419401514704326018895744464877098903606570503520194769238169426252600352309912000⟩,
    ⟨7,13,48363096337183875062696410109670433960171288902907511279727053102710798396775699312853504⟩,
    ⟨7,15,2033772114860305629871918409758645821459164771850853232018311482716179216536742073760000⟩,
    ⟨9,6,861922704841295385043130308139366107722695726730472909885341133008185427270144076324056⟩,
    ⟨9,12,3155806322347491319834539350923111033667772045357311379578801189907281165913039431793504⟩,
    ⟨9,15,22347799146551232581371266952874065498703091384167862145918082748515735153826148215722112⟩,
    ⟨9,16,3976821787638625415512309805568738440917021527642037596413697452738092085201843662095168⟩,
    ⟨11,9,8717038189577259837354290620194901595126143899567915073907685237770746691274957504918696⟩,
    ⟨11,14,2422621012749604692069272674105076149624544843828963800791551054436595710331695566406936⟩,
    ⟨11,15,3219567426450895902910167162450969691471540323661936211988105408166210290336258930720000⟩,
    ⟨13,6,1579131948537130303849198783107537015588416753894838056310281276797180155699248660988000⟩,
    ⟨13,11,15514494144665040325714344333453095783776266396996136981246317599878048851601110593760000⟩,
    ⟨13,15,2541821267625406592688087347538896788653520686632247497802129628428558593754163223280000⟩,
    ⟨15,10,9264047485608993068972778384184003658854857093717753804664129771220225374671711857936112⟩,
    ⟨15,12,1000522389648194141089667473780688327218736999400079364068378769492509884714371600823744⟩]
  idx := [1, 2, 3, 4, 5, 6, 7, 8, 9, 10, 11, 12, 13, 14, 15, 16, 18, 20, 22, 24, 26, 28, 30, 32]
  gram := [
    [11997692473875, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [431171608, 346685625150, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [-3573408227737, 147813109900, 5494416451521, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [1741064744, -203623782428, 6610310655, 425420743936, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, -512290868, -1734058086197, 26699093075, 2467237952449, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, 0, 0, 657993964934, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 575162841, -15473273, 240507096884, 1290902917177, 0, 4433459307122, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, -240231559977, 52267409664, -186236012105, -2186725053, 455999125774, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 13518297186, -363674935, 9954970155, -360523328, 152311427370, -436819439, 67489733024, 5493388950538, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, -14093460027, 379148209, -10230507063, 374260750, -152311427370, 447841521, -67636414399, 5107296630, 1131194773613, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 43926583973, -1181731498, 28304470249, -1127735391, 0, 2234711746559, 74149015894, -1797912297818, 12470323735, 5590611235885, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, -43926583973, 1181731498, -28304470249, 1127735391, 0, 1212802896, -63426731678, 48665332909, -236589286957, 17023624511, 734588021350, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, 0, -3037314873102, 242143223703, -6962174507916, 413649932664, -12548636224, 61154602265, -4409187974891, 174580935472, 2145005699461, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, 0, 0, -242143223703, 0, -98894462274, 7928719644, -38552636737, 42047279471, -312415254736, 159409506821, 484001379171, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [8707995695, -301367006527, 45218980826, -551144390711, 163497539212, -471758622794, 27639048072, -942137219105, -3800776363506, -110925459622, -1152518961666, -267799729667, -1684465064823, -450216594419, 938113992566, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, 0, 0, 0, 0, 0, 58621667259, -830893418106, 20705808634, -361034763001, 95978377885, -333596535229, -304156656379, 5142372123, 0, 0, 0, 0, 0, 0, 0, 0],
    [-11954420368, -829012949, 19001673531, -1098245926, 13366729820, 0, -3832276912, -2129078229, 32017796, -156981680, 1589532110, -409999337, 10204544258, -4211737751, 8886807301, 1029938424, 12474409209, 0, 0, 0, 0, 0, 0, 0],
    [0, -1940177991, -4398225877, -860307700, 7735652872, 0, -2205505500, -1350481608, 22966121, -113016866, 927377765, -326342850, 5991723846, -2549951995, 5435885572, -903242375, -12392865730, 1511176271, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, 0, -21654283467, 0, 6305139116, -5193999082, 62891768, -306175421, 1723234322, -568344610, 14711158368, -6448484949, 13344917621, -614291218, 343768351, -557527514, 1514714153, 0, 0, 0, 0, 0],
    [0, -23409128, 629762, -10941004219, -8081914866, 4960867343, -25009864159, -2931477774, -84166004, 406397763, 4064622770, -580114824, 28481050, 1179718387, -1316981422, 7633051969, -338017830, 1810799343, -6053731693, 7528649814, 0, 0, 0, 0],
    [0, -3602288383, 96910282, -2614917605, 95661048, -13156395764, 114468293, -6761263096, -33765631118, -2091921233, -10768687735, -5783693091, -18506803444, -4279479407, 17623469100, 4407325254, 179366541, 388446112, -3087334969, 4598901327, 1280037328, 0, 0, 0],
    [0, -10871829533, 292478546, -7005356387, 279114509, 0, 300168717, -15698116090, 31455098846, -1279757178, -13425440469, -4461752462, -22616378982, -8522794715, 16136452650, -901768746, 998605022, -516085282, 1369306211, -1276815620, 14731933, 999071158, 0, 0],
    [0, 0, 0, 0, 0, -8810553928, 0, -3598345556, 288492120, -1402765189, 54747142546, -2050325942, -19403637648, -4948409961, 9210619275, -8411417464, 658992310, -1535651711, 6424069371, -8679319573, -813771403, -43778523, 1057663460, 0],
    [0, 0, 0, 0, 0, 0, 0, 0, 0, -295396176, 658906, 367767314, -20156164, 220439860, 134171456, 700469467, -54215933, 242133, 326148431, -417489642, -334884549, 240980020, -269589711, 1107505439]]
theorem tree17_data : valid tree17 = true ∧ multipliers tree17 = true := by
  decide +kernel
#print axioms tree17_data
theorem tree17_vanishing : normal tree17 (matrix tree17) = true := by
  decide +kernel
#print axioms tree17_vanishing
theorem tree17_positive : dominance tree17 (reduced tree17 (matrix tree17)) = true := by
  decide +kernel
#print axioms tree17_positive

def tree25 : Rule where
  top := 67
  bot := 50
  coins := 7
  s := 10000
  z := 100000000
  nodes := [
    ⟨0,1443,0,1443,0,128,23582336,23582336⟩,
    ⟨0,42,9,1494,0,11,1683858,25266194⟩,
    ⟨1,6768,1738,10000,11,11,74727057,99993251⟩,
    ⟨0,133,49,1625,0,17,3980057,27562393⟩,
    ⟨3,6491,1884,10000,17,17,72432594,99994987⟩,
    ⟨0,356,159,1958,0,29,8298366,31880702⟩,
    ⟨5,5978,2064,10000,20,20,68116242,99996944⟩,
    ⟨0,691,494,2628,0,71,13612530,37194866⟩,
    ⟨7,5361,2011,10000,2,2,62797830,99992696⟩,
    ⟨7,648,392,3668,0,36,12975249,50170115⟩,
    ⟨9,3932,2400,10000,6,6,49827922,99998037⟩,
    ⟨7,345,122,3095,0,16,8106255,45301121⟩,
    ⟨11,4455,2450,10000,16,16,54694802,99995923⟩,
    ⟨7,114,28,2770,0,17,3547554,40742420⟩,
    ⟨13,4959,2271,10000,17,17,59249157,99991577⟩,
    ⟨9,842,355,4865,0,12,15775899,65946014⟩,
    ⟨15,2361,2774,10000,9,9,34053456,99999470⟩,
    ⟨9,278,103,4049,0,9,6899847,57069962⟩,
    ⟨17,3220,2731,10000,9,9,42926776,99996738⟩,
    ⟨5,151,35,2144,0,9,4375499,36256201⟩,
    ⟨19,5469,2387,10000,9,9,63739537,99995738⟩,
    ⟨9,83,24,3775,0,9,2799454,52969569⟩,
    ⟨21,3639,2586,10000,9,9,47029967,99999536⟩,
    ⟨15,303,61,5229,0,3,7357805,73303819⟩,
    ⟨23,1703,3068,10000,3,3,26685761,99989580⟩]
  den := 1120812723726282731958329357076415958326680272723617546123351987653746709059076963629782087486887477720000000000000
  bs := [
    ⟨1,0,324756599666725081783678765833943100806202227415178998541464538911196849120349645875154244222938521148635375960000000⟩,
    ⟨1,1,72920614516261808409530575656980462763232645702795354495247270605004541038641065720102784383587377819451598420000000⟩,
    ⟨2,8,6973614513904175145426098587701017164273019163889225102536027448018419031001099449831688816516829095258529982500⟩,
    ⟨2,20,10576187584024693603629180318177134507672094768436214753255782099757322395882766591888525748452007389741470017500⟩,
    ⟨2,23,96408950133296166804116099796189885783430603232351625684407635228583840993494552467606190597783631250000000000000⟩,
    ⟨3,1,75212753151837528457283536629429927835873001048588080698640356851745894818352633077629559731173614493625868280000000⟩,
    ⟨3,3,538876240467753050301132544393336045642295005223407353208456793985119975039717694879735994821250509546631680000000⟩,
    ⟨4,2,35777607116407214848224384542202052281560963095996799868792350504169846084423987257945134955638572490312500000000⟩,
    ⟨4,23,168668641401668069437194257310864600418019146268165008636945536372730941842067665089563005892227934375000000000000⟩,
    ⟨5,0,27140804365316787983337423891985447117258443478798281183824274508025615379668169539328676204319033083203480000000⟩,
    ⟨5,3,17874689935230492673354941753432683563747063842348616364283926045246298211166305761812783097342431861829183840000000⟩,
    ⟨6,4,33405888839941087422447102092915209080058811048248028638874203192314095295238445454961027094667871571219905687500⟩,
    ⟨6,20,34556277267868702354560404497296406191961701159497140446543237212434774292034657375331067569070522535030094312500⟩,
    ⟨6,23,246961820276925336435883787026864223458810697524314648590943294118941760630981831492630520882529187500000000000000⟩,
    ⟨7,5,77462729774894578453836016855622336127831853688747379465223225922713396303199986187345129412481254247662360000000⟩,
    ⟨7,19,5809699261710053164671997670491407935585814683127475743874687076342714751189035175658267566347691143454888420000000⟩,
    ⟨8,8,11658498231474165532539329369919921212344426202346024774771023602321589226953077185147171149670714410625000000000⟩,
    ⟨8,23,31763052122736056744658787694398542982977960207498180935995566437361875879251838976319494007284168750000000000000⟩,
    ⟨9,11,12948666457068188657392414145931409911767221016435771962664672385316649352503045789119563852861537000425808720000000⟩,
    ⟨9,13,76638708260411015389300253112299755115270078352240975845313337541390361722699752803684513621760894574042616000000⟩,
    ⟨10,2,13453115122886571631695827272988220747795143313501581406118593907807921748836100794448274396105110395073160000000⟩,
    ⟨10,4,32681778211134678181172925722991212928847670072347964027410820607995600289453625182480815889030151962837480000000⟩,
    ⟨10,22,52421507317005109924240409949571912192174043418454464033580116551280207198460697634199206925344289884854880000000⟩,
    ⟨10,23,169940534413522091320312268586630368830666883057259497058600767111457862449095962233278105976805631250000000000000⟩,
    ⟨10,24,18783700436928772304889641695243655045596834690575106455481255961089141097121070833471518004192747239109480000000⟩,
    ⟨11,13,37264457523574291376440998506892482698233509296916019048038377236787338649997272813520505837740751148753498920000000⟩,
    ⟨11,19,594075539093359964386376656176289881666458485461347936437071450461668880793544141951604825381513948034356400000000⟩,
    ⟨12,4,17038203280131031574934902111377707487009757634877348265082041977172876143689049516490143535811972195330262720000⟩,
    ⟨12,8,2355948345272646302576408308574626344402681933265044081951285878048175582442179777549801947897437478167440000000⟩,
    ⟨12,23,365500092394533715359240903703228898649119699772149126588904648357161210237672244189439851078073350000000000000000⟩,
    ⟨12,24,180911426001858358630263585470914364953840554631533597699844834955860010036310330656522501728416305611502297280000⟩,
    ⟨13,7,155580377323767793338740852554488991934096986501173714029467433372260580498424208462386267613451196533855981280000000⟩,
    ⟨13,13,83521361409887660601228003278353897939683806770573984764021233726614859901288460849633370571137748590601260400000000⟩,
    ⟨13,19,9316050678451657932337788713863177464198245866424441759527968938995973873379721290998013907367324762919621503437500⟩,
    ⟨14,6,31076294829526831815159081168385811737379431328559879261732121051993531362170198740166754467911308154516624875000⟩,
    ⟨14,10,108219100556119788769644848362169321740192721479634273543738374712199246400253318300367651453102264335795875125000⟩,
    ⟨14,23,317164942376217069946288523769892216404822148948179769304973701739122243017863458430358224908102934375000000000000⟩,
    ⟨15,11,18368502126949427835783199023109092904620671403166977736660224754731701642738897335690335409602723228343575000000⟩,
    ⟨15,17,16914134377180765025260210202819124788389807295059839825757929294843247167808622799673678142070682016336022600000000⟩,
    ⟨16,12,353092777964237317374783168870434552279913840532693232990156795493914292292022787620627710045465089504243420000000⟩,
    ⟨16,14,75327581536196009849455399430391763727219527769208888039858240386233008822442444571630394535818733602605760000000⟩,
    ⟨16,18,335900848424424577071519558339659404214756117653631836867891850587901966224751011538063912927295255747817680000000⟩,
    ⟨16,20,13501310070006801789170035435342506634003190565228696960601898043277032857325641103884355025867046556615120000000⟩,
    ⟨16,22,22686370340943688777568544516583735412490335400198742751082767582099487138064776820830419232822089436530520000000⟩,
    ⟨16,23,534437223020235734212066594519965510705024305746202256662580625232972252153449849840943369001528759375000000000000⟩,
    ⟨17,11,14878826212623627884145445088577786076607778771746461210874461800925561836873083717676010569520041407218575000000⟩,
    ⟨17,21,76809957236469154127916166254767460709542811831110417370185524491583977682376889172957508026908016111763454800000000⟩,
    ⟨18,2,1561292124150711845617952794407447429949065619903999241749829318801669165719294210336286447869234256463960000000⟩,
    ⟨18,14,146619116454253675581128854845951353588504679876340029296126290264924875745563152997229943774597185397941800000000⟩,
    ⟨18,20,10208362287698983122676463784251996548439403923966708610091489903550325026110072984740055252830571147073760000000⟩,
    ⟨18,22,175074198897234110613898597592938017670585009493881046664318534891036113912384302717327003592182708421332980000000⟩,
    ⟨18,23,347800336556452510135484587390544497054244075074734682017775422007645547412652819802471960849867821875000000000000⟩,
    ⟨19,5,57978241182455947870789429729866652004291262157651831139028344131343750076239727482364090158087330613108450000000000⟩,
    ⟨19,19,14478815103625878509120095140091177257022481297502262594560303513605404338883828777815528001421954772071062500000000⟩,
    ⟨20,2,15754442556655087983659898493111305682312958086448662201408611334522153388461858896723329051608394848346093760000⟩,
    ⟨20,20,32070464994330503531282462887776552313653811038784701708712002038787591655326430386388400074534819999466406240000⟩,
    ⟨20,23,136849216266369738618604290495539458228544563900441414181530013023676683450784560534827339071403759375000000000000⟩,
    ⟨21,9,371246180912045856124772123904945508771353268733413569089169964903605325227201371111685760828351533970195376280000000⟩,
    ⟨21,11,17997246757000371945384613822202820111387704235280913348575551456000360423631645408306620121306002891577682520000000⟩,
    ⟨21,21,240303863058049907305282566109787128580636199218216596621730629903177503471273855132129870073176743828023394520000000⟩,
    ⟨22,4,47088704961912316417765291278851463657178818297937343965280387057296860487699000472978034841586603601450360000000⟩,
    ⟨22,6,165636368070947036312253191128340983868147780480074419978481778124228542733104114394558584585467825941527580000000⟩,
    ⟨22,8,1018818765867191003350121385582462106118952367905768349426126956777255758534700959939471917525580717247480000000⟩,
    ⟨22,10,13829708198058602629633825936965896509792907885136716901616040175659580643079950654227881177500704587587080000000⟩,
    ⟨22,23,288735055964944420638480222955828265624279658346941530083166696223468930621149784633146960871716259375000000000000⟩,
    ⟨23,15,76936251534991355392435962765052188336143020490921187318900249916904789515300375024296275502308126079640422120000000⟩,
    ⟨23,23,15915883416265457640187195454527711467635014053821737074117781740530622560899865087619282147558350649122797440000000⟩,
    ⟨24,14,77312540869915256567753600721774096389416078532202414714042696756367794244186069874218738612758011325647880000000⟩,
    ⟨24,16,533931373787855298355569529120190556650030820936903384218477735635134533454775658646130323035435560290289620000000⟩,
    ⟨24,23,268251008358683774963409828034554660277057005443056332845986238005571203924434150729482928400738753125000000000000⟩]
  ss := [
    ⟨0,1,982656254478417295010972540187259433434602879113088180560871354576556264665847534973781565986257330732623611360000⟩,
    ⟨0,3,831854849706953719516918984845379912585666659076309642485814513962968882301891914585762515467787747906003456221312⟩,
    ⟨0,8,289837600597910712968614101415349148627449768812587226795282349552635741750191476800918795881759554303826836688⟩,
    ⟨0,17,288048869997654662113290644768638901289956830089969709353701460827012904228182779652853996484130081774040000000⟩,
    ⟨0,19,520200990998569425747493813642071951308338807721208912401287135958292251074907386890832171261656103642874873922000⟩,
    ⟨1,3,182818004992441428975187018091448359794581472644494705183272189410177933208044161691581015854161190265864640000000⟩,
    ⟨1,8,1411103219171389959535536660559207691533290463359034490569300152456067106705377897209895648145991334449480000000⟩,
    ⟨1,20,3521557987756150670583072877741605276418807869007923009694922655057138361156634067806484224622562305064019544000⟩,
    ⟨1,23,33319520650934933055657215127167693609135551147527702411155007888970582166908239974786161896810190937660160000000⟩,
    ⟨3,2,12375362097934354038593819721754329648260673937642255626347022230457844942191251305177080684934480319914831881312⟩,
    ⟨3,5,158568100901899575786536604121743024120225418263846515955347345805301469410841972506487050609294892797914720000000⟩,
    ⟨3,14,520057103808995187628664821683457004663579646543758541401235322271338473003411711124218888593915789662080000000⟩,
    ⟨3,23,55178731201768625177040512578229034044380796506456415413198741704181604233687417996457801949066957415633320000000⟩,
    ⟨5,4,13012312844182420611414161849090671422234561566202473690118213416815184313130025782633283459029422603619316601000⟩,
    ⟨5,19,432391371670552873571441942029758524266703537690544977842353344505896529139444952126419504472033009770862211867000⟩,
    ⟨5,20,12640525898185016651026038489107819178008300115776958685179163716758955384768269995816682382677116973726160000000⟩,
    ⟨5,23,96637593852403823432179115496485660342884699794503028444301531727493695001782674881123441365206925216496120000000⟩,
    ⟨7,8,3826990832502083444578030309913388523065013747526307187729197815991647961006820263545454651856948639022716995000⟩,
    ⟨7,11,926112570601999624384898878773545264417559702557291727473506233857278104746118379118983961166292886565593829217200⟩,
    ⟨7,13,1674972070369529399865668559267102911811763730751604692176791212536544615217635712804916233366780443506432146675800⟩,
    ⟨7,23,6786521042162641942007684257097698627668049051341504241776896285243436323352711014778330539733103677594600000000⟩,
    ⟨9,4,32838075105142843179487877652100983852654747558786279357342185625224520282983248352947287505701056295704933795505⟩,
    ⟨9,6,17571974522512974963697673548085198416747291955842809597201722941921025065816412440685898468436079866095871048815⟩,
    ⟨9,17,1689974528015219897875045814580449474990320845067142511945035037418775727892842415666115685761623683318753342000000⟩,
    ⟨9,21,2658688454840751633510327730706546739425226707316425999803113486451066195271826798451112814694581512542800053758080⟩,
    ⟨11,21,384359772119021645050409814412557207135251390750683923262796799805184741760168010446321180449346957111364597510080⟩,
    ⟨11,23,142105603615807935019532662525004626524323138418082021437887551810643237748182250064692811308287489525163360000000⟩,
    ⟨11,24,80001529584599473989955589026847747334638509616399653534487860671444273283566551907669059481468813503190758051520⟩,
    ⟨13,6,14739808129724344207983989374911946267954172266588294349068201989634422970835921148695264232540057219495720000000⟩,
    ⟨13,10,44760292379276122042260707562839385156471920290933237031640977898348836977122537986542280090896094771661774227025⟩,
    ⟨13,11,232821943848765806778775924028055581359367986331786178386019414987362188886005821346960113905301188196864720000000⟩,
    ⟨13,23,133186175960394177038608277501390508327959416807747473005837916692894721437490115588127005456066838977467600000000⟩,
    ⟨15,12,182029778408151209931415057973001819504414702023046951973180776630176897988493695091103101215228975306096257076000⟩,
    ⟨15,14,23183843222018806598345336967975197992166007090383318297659039028688566132698222464875534290304974531587075876000⟩,
    ⟨15,18,173258700516153699878107857840070388418951857680266880212342775832088072889825893007244965358675055869005491504000⟩,
    ⟨15,23,1886314110339979472691870633279978726201426068902528251971458968342361380045559109756538744556006874186284087320000⟩,
    ⟨17,14,67036156559563122778031770788937164267228927640518836687128923454311530442358693237180476503545169109952803204000⟩,
    ⟨17,15,515620591449875299265933245158181472961189606708655686252597989376617958942576691434474307728922208753251282674000⟩,
    ⟨17,22,77493601180844019462105765266676483519015821218615229198529585845411894278381896564639265154138955554159824812000⟩,
    ⟨17,23,69600228517954705089148336415731278180170191575591202379167911729322363139150561287482208068760738591456560000000⟩,
    ⟨19,2,4354357431676608413658109552241875998099152859531254166689222472034805964694514003701703409886557850942200000000⟩,
    ⟨19,11,157265973765261989659554573016574573753394663336947160097947845768647011168414562900127227270914483412038432680400⟩,
    ⟨19,20,10759847121095129772911733212065163744109936278008016530563407410009977879550070093924527468384940653033269630975⟩,
    ⟨19,22,540231732836068276803914750110832491913459891452783657231455658049105913766475096469554966168679764261040000000⟩,
    ⟨19,23,45024167924808503625498048603116705461941073235580440445321172696038659049612180705971976236435756867490120000000⟩,
    ⟨21,6,51967568362044872033105997452025081199324828730206082627083210538558062151276952454029755382555294479015047676160⟩,
    ⟨21,14,8556284332926442375769886311921359425865877201972096347105669073748702376956993540349756455874899004914480000000⟩,
    ⟨21,17,510034796433434767439493440572479693164222471545063953303800308797738669931005444915441377167608041836307760000000⟩,
    ⟨21,22,32792595969164682913786926772737740058198018650277764254706797054951663279513581651551039342289014956486106892000⟩,
    ⟨21,23,206822451096487226245538557931953960374063984045416422168596018929758226475962413021640058821867859376193880000000⟩,
    ⟨23,14,47017400378844701890836151953054054430331711745883567746781704764240589396958222824618973606833289483567933920000⟩,
    ⟨23,16,328102972293765422965246962872614186719733694931916900642620915839975300910125257383356174675389390360752355428000⟩]
  idx := [1, 2, 3, 4, 5, 6, 7, 8, 9, 10, 11, 12, 13, 14, 15, 16, 17, 18, 19, 20, 21, 22, 23, 24, 26, 28, 30, 32, 34, 36, 38, 40, 42, 44, 46, 48]
  gram := [
    [14986288242496, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 318862261119, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [-4477796497315, 100109459523, 6810408513080, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, -100109459523, 1471556936, 415190191850, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, -2341705636214, 80086216779, 7000844128364, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, -71786518859, 821202502, 525187868336, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, 0, -9872095241, 15436361, 3974238403211, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [415174626, -19512897485, 559803879, -4706877577, 241092629, -643747432, 2617914264, 132381246611, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 37643212959, -553335633, 79308848367, -1092338960, 10842221448, -2755506, 8425552745, 5336344379612, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, -37643212959, 553335633, -79308848367, 1092338960, -10842221448, 2755506, -8425552745, 1479842275, 498410946485, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, 36613703259, -418842774, 5005283657, 2906952380750, -40281330629, 849166496753, 2717599763, 4909020273124, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, -36613703259, 418842774, -5005283657, 1059856, -17205323036, 581574331, -6228477869, 39260457, 709305577716, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, 0, 0, 52793626438, -7794113707400, 154389747272, -13168658332, 197564513572, -2153992600268, 5994009926, 2596653145233, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, 0, 0, -52793626438, 205056, -256730460, 107669829, -194877050940, 140858607, -2090100233, 16038547918, 605169769962, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, 0, 0, 0, 0, 0, 0, 0, -3338457599, 444142760905, -3794580381, 112691737233, 8255256939915, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, -444142576120, 1025240901, -112617564955, 25433208308, 990180125700, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 4368657473, -64216990, 1053585672, -33532382, 144064228, -83855, 682432447, 2827909620053, -7883990620, -491876414510, -2288691071, -393121695134, 223658716585, -1831351456921, 71857211206, 7492219331697, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, -4368657473, 64216990, -1053585672, 33532382, -144064228, 83855, -682432447, 47859164, -512556566, -5636506, -76514738, 78497464, -216342745710, 39260837637, -328314594258, 19191685914, 671790459218, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 44082566067, -647990771, 10631357641, -5544042779763, 10122034943, 906767265195, -907328167, -1622553572, 17377037598, -645227969022, 4060218242, -1015966689726, 33568304658, -1404610502, 6727090054, -96498816834, 17645209610, 2371796224099, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [629654064, -73675837060, 1496989641, -17769810748, 5107965783, -61142451554, 12925783, -11806766322, 927883329, -9937338138, -64227743, -1726144850, 2695394742, -8616509295, 1670896219, -13965423096, 1838994619, -23848607902, 27333088541, 310140828720, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, 101189769953, -1157561246, 295222715338, -4022084, 11902186854, -9052778873438, 74363025709, -1706021863963, 15765959378, -1473516872325, 90820172612, -3455238260, 19015598852, -5922959909405, 209045186251, -1350351169988, 280080277010, 2872475346061, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, -101189769953, 1157561246, -295222715338, 4022084, -11902186854, 10887348168, -141356748406, -849264712, -8846127097, 16848212825, -71758181907, 3914789617, -32689014540, 20849679534, -272772056353, 16445616238, -95263818279, 162467057372, 475224234402, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [5739713561, -269762252675, 29835922846, -427605137146, 46344977200, -478069074132, 7247729606, -271736527253, 38084161177, -407869368511, 57226315192, -495430118531, 236449103531, -534778442752, -6503097411519, -116712264689, -1529615036020, -270628284733, 230456304461, -622893700889, -2511785999795, -474302529023, 1060840085123, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, 0, 0, 0, 0, 0, 3140539442, -33634188056, 32355844191, -227861620350, 29940977144, -126402365648, 14011583678, -598077029632, 15339241091, -334308315802, 28870915394, -61469433219, 130091669754, -326021023956, -340389626240, 11336663290, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [-5401561042, 0, 8423710380, -29856123, 2817980343, -8487248, 6999958, -3438459782, 7340259, -78611857, -33114109, -87364793, 204375842, -33225548, 5234441, -43312188, 8758877, -37005481, 6665967286, -1031032289, 3384428295, -1761172511, 3762892852, -5270488969, 19218834206, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, -1546848128, -9777021843, -338318892, 6837773652, -56935688, 16985401, -211754730, 16775663, -179662064, -11433352, -28630388, 69067662, 318522184, -2780643, 23384764, -13152118, 104169822, 16026436036, -1872551680, 7779404179, -3665662454, 8099833893, 4161214667, -4566281991, 14321146667, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, -835540257, -20593507330, -82007010, -51154405, 8409674, 8355680, -89486701, 33523440, -32138540, -117644075, -32969487, 2138637, -18098542, -5523112, -19779722, 14110857032, -3309817822, 6965371859, -3752105138, 8058097527, -2366322613, -5848532382, -16889718570, 4589403697, 0, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, 0, 0, 0, -14526427242, -2617734402, 4125639, -44184296, 486333285, -63893850, 7124150087, -204476662, 9700193, -59541005, 413398659, -110851986, -3781166777, 151201951, 3043783080, -1327817202, 3290313856, 5247710552, 917460823, -885628769, 887172294, 10865867863, 0, 0, 0, 0, 0, 0, 0, 0],
    [0, -9034371110, 132800552, 16249043218, -141460741, 17147238431, -417993, -670828796, -19985174506, 2324443629, -4684905785, 980630107, -4476720169, 2370797228, -89074957, 716423359, 36027371910, 63109720, -2103611762, 2394355453, -9447291800, -5560680683, 10527148899, 2917887117, 677134555, -534613415, 2605732883, -2024866783, 13714423105, 0, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, -8970357298, 102616480, -1226294496, 259665, -4215304144, 142485711, -1525977078, -29908283695, -585865645, -24415194152, 51814548, 7495340, -231808150, -3295996341, -20137967, -18432781828, 868989322, 14811189364, -6560244831, 17321729279, -1357368544, -1116672851, 999574253, -1032044179, 739615904, -5104355112, 2702299929, 0, 0, 0, 0, 0, 0],
    [0, 0, 0, 0, 0, 530849027, -2062, 2581469, -1082639, -3920220447, 21159420838, -31785511, -19644304305, -700490345, 10799751, -73864686, 378923518, -273545461, -2604359425, 337475527, 2100266485, -947366631, 2878553984, 2468921589, 806008371, -430652462, -781478548, 8167860204, -884582588, 2583850884, 3701867234, 0, 0, 0, 0, 0],
    [0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, -8720828423, 20130810, -13747587568, -71214011172, -3646135488, -16963352778, -10262172946, -427533120, -11636359298, -32866155025, -9946083138, 22850192666, 2572728406, 567486785, 1113466792, 494025273, 106087782, 4487210562, -2228322505, -1575281324, 2488852086, 0, 0, 0, 0],
    [0, -1193080356, 17537660, -287734247, 9157694, -39343941, 22901, -186372301, 13070338, -139979198, -1539330, -20896175, 21437657, -9667062252, 27996658021, -1827979233, -14148887931, -5247034246, -323244051, -9132847744, -27632803791, -13734067575, 16777618186, 1886385812, 386269050, 864199820, 161190033, 318338394, 2479375052, -1771889617, -1265977580, 950579312, 2013617258, 0, 0, 0],
    [0, -4430536415, 65126579, -1068508968, 34007344, -146104795, 85042, -692098620, 48537055, -519816567, 14285753412, -78389556, 11934764064, -500337334, 22310613, -104997412, 1569413738, -291494450, -15167211581, -6547062321, 11611367993, -5459666906, 12551292080, -7557027752, -2431734137, 2209516048, -931338315, -17502467646, -2219140158, -1230581219, -2373507743, -385249692, -363188767, 2536893791, 0, 0],
    [0, 0, 0, -26167674510, 299345338, -32202324233, 868658, -2863245797, 458914212, -11316903929, 130902364, -1747377776, 1803553210, -201371330, 97641881, -811059743, 30328493171, -1393301340, 3096916949, -8953638387, -12377418652, 1773054576, 2115201905, -1139617658, -642113595, 428788220, -3439734873, 2056182226, -11257696669, 362555467, -248912393, 401550819, 246857013, -119509862, 2616563051, 0],
    [0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, -310766549, 4242245, 182008120, 8568368, -11621424, 4319671, -1786197, 29344165, -52026579, -82706028, 1440570610, 399565260, -272016737, 292909614, -768856775, -420634188, 822071844, -14841653, -385662114, -423534576, -264352984, 77828225, 2580374293]]
theorem tree25_data : valid tree25 = true ∧ multipliers tree25 = true := by
  decide +kernel
#print axioms tree25_data
theorem tree25_vanishing : normal tree25 (matrix tree25) = true := by
  decide +kernel
#print axioms tree25_vanishing
theorem tree25_positive : dominance tree25 (reduced tree25 (matrix tree25)) = true := by
  decide +kernel
#print axioms tree25_positive

end BranchTree
\end{lstlisting}

\subsection{Algorithms and their tests}\label[appendix]{sec:code-method}
The programs need Python 3.9 or later and only its standard library.

\codefile{method/gradient_policy.py}{The deterministic algorithm of \cref{sec:feedback}.}
\begin{lstlisting}
"""Gradient-only adaptive GD. Python 3.9+. The proof uses exact real arithmetic.

A step h means x <- x - (h/L) grad f(x). This reference uses exact rational
masses in the branching tree and floats for the oracle, silver steps and scores.
It skips terminal zero updates when evaluating the oracle. Pass a sequence such
as a tuple for x0 and a function grad(x) returning a sequence of the same size.
"""
from dataclasses import dataclass
from fractions import Fraction as Q
from math import ceil, fsum, isfinite, sqrt

NU=400/511
ZETA=151/150
RHO=1+sqrt(2)
K=4
SCALE=Q(21,47)
SHORT=Q(7,100)
LIMIT=210
REMAIN=(Q(1),Q(2,5),Q(3,20),Q(0))
SHARE=(Q(2,3),Q(2,3),Q(3,4))

def child_price_ratio(a,z,y,c):
    """The reciprocal of the exact fill multiplier Lambda."""
    Qz=(z-a)*(1-z)
    Qy=(y-a)*(1-y)
    beta=((z*c)**2-(y*(1-c))**2)/(Qz*c*c-Qy*(1-c)**2)
    return (c*(y-z))**2/(y*y-beta*Qy)

def norm2(x):
    return fsum(t*t for t in x)

def dot(x,y):
    return fsum(a*b for a,b in zip(x,y))

def move(x,g,h):
    return tuple(a-h*b for a,b in zip(x,g))

def budget(T,B):
    """Return k, J. Each coarse observation costs N=2**k actual calls.
    The dyadic chain ending at normalized mass 2**J is fixed in advance.
    """
    if not (isinstance(T,int) and T>=1 and isinstance(B,int) and B>=0):
        raise ValueError("T must be a positive integer and B a nonnegative integer")
    b=max(1,min(T,B))
    k=(T//b).bit_length()-1
    if b<96:
        return T.bit_length()-1,0
    j=0
    while 96**511*2**((j+1)*400) <= b**511:
        j+=1
    return k,j

@dataclass
class Result:
    x: tuple
    steps: list
    decisions: list
    calls: int
    mass: float
    stages: list
    @property
    def extensions(self):
        return sum(self.decisions)

class _Run:
    def __init__(self,grad,x,L,k):
        self.grad=grad
        self.L=float(L)
        if self.L<=0 or not isfinite(self.L):
            raise ValueError("L must be finite and positive")
        self.k=k
        self.unit=RHO**k
        self.out=Result(tuple(map(float,x)),[],[],0,0.0,[])
        self.g=None
        self.query()
    def query(self):
        g=tuple(float(t)/self.L for t in self.grad(self.out.x))
        if len(g)!=len(self.out.x) or not all(map(isfinite,g)):
            raise ValueError("invalid gradient")
        self.g=g
        self.out.calls+=1
    def step(self,h):
        self.out.x=move(self.out.x,self.g,h)
        self.out.steps.append(h)
        self.query()
    def leaf(self,m,k):
        if k:
            self.leaf(m,k-1)
            self.step(1+float(m)*RHO**(k-2))
            self.leaf(m,k-1)
        elif m>1:
            n=ceil(m)-1
            h=float((m-1)/n)
            for _ in range(n):
                self.step(h)
    def block(self,m,tau,exact=True):
        """Return (realized coarse mass, observation count in units of N)."""
        if m<LIMIT:
            self.leaf(m,self.k)
            return m,ceil(m)
        A,na=self.block(SCALE*m,tau,False)
        a=A/m
        x=(1-a)/(1+a)
        v=a*x
        M=float(m)*self.unit
        yprev=move(self.out.x,self.g,1)
        gprev=M*M*norm2(self.g)
        self.step(1+M*float(v))
        price=tau*float(x*x)
        if exact:
            _,nb=self.block(x*m,price,True)
            return m,na+nb
        B,nb=self.block((x-SHORT)*m/(1-SHORT),price,False)
        l=B/m
        delta=x-l
        if not Q(44,1000)<=delta<=SHORT:
            raise ArithmeticError("invalid shortfall")
        score=tau*(na-K*float(A)**NU)
        n=na+nb
        z=a
        d=1-delta
        for i in range(4):
            if i:
                z=d
                d=1-REMAIN[i]*delta
                c=SHARE[i-1]
                l=c*(d-z)
                v=d-z-l
                self.step(1+M*float(v))
                price=tau*float(child_price_ratio(a,z,d,c))
                _,nb=self.block(l*m,price,True)
                n+=nb
                if i==3:
                    return m,n
            yc=move(self.out.x,self.g,1)
            gc=M*M*norm2(self.g)
            xi=price*(nb-K*(ZETA if i else 1)*float(l*m)**NU)
            dist=norm2(t-s for t,s in zip(yprev,yc))
            est=(dist+float(l*l)*gc+xi-float(v*v)*gprev)/(2*float(l))
            score+=xi+2*float(z+v)*est+float(z*z-v*v)*gprev-float(d*d-l*l)*gc
            extend=score<tau*(n-K*float(d*m)**NU)
            self.out.decisions.append(extend)
            if not extend:
                return d*m,n
            yprev,gprev=yc,gc
        raise ArithmeticError("unreachable")

    def chain(self,J):
        for j in range(J+1):
            before=len(self.out.steps)
            if j:
                self.step(1)
                before+=1
            m=Q(2**j)
            mass=float(m)*self.unit
            g0=norm2(self.g)
            tau=mass**2*g0/(4*K*ZETA*float(m)**NU) if g0 else 1.0
            realized,n=self.block(m,tau)
            end=len(self.out.steps)
            if realized!=m or end-before+1 != n*(1<<self.k):
                raise ArithmeticError("count invariant failed")
            self.out.stages.append((before,end,mass,tau,n))
            self.out.mass=mass
        return self.out

def run_chain(grad,x0,L,k,J):
    """Run the unpadded chain at chosen scales, to inspect the proof and costs."""
    return _Run(grad,x0,L,k).chain(J)

def solve(grad,x0,L,T,B=None):
    """Run the theorem with T available steps and at most B binary choices.
    The selection uses conservative worst-case bounds. The terminal steps are
    padded with zeros. The number of gradient evaluations is in result.calls.
    """
    if B is None:
        B=T
    k,J=budget(T,B)
    r=run_chain(grad,x0,L,k,J)
    if r.calls>T or len(r.decisions)>B:
        raise ArithmeticError("numerical run exceeded its budget")
    r.steps.extend([0.0]*(T-len(r.steps)))
    return r

def tree_bound(m,exact=True):
    """Upper bounds uniform over all input masses between 1 and m.
    Child targets are bounded separately. Oversized envelopes at the
    transition to internal nodes also cover the possible base leaves.
    """
    if m<LIMIT:
        return ceil(m),0
    n1,d1=tree_bound(m*SCALE,False)
    xmax=Q(413,1000)
    if exact:
        n2,d2=tree_bound(xmax*m,True)
        return max(LIMIT,n1+n2),d1+d2
    n2,d2=tree_bound((xmax-SHORT)*m/(1-SHORT),False)
    nf,df=0,0
    for r,s,c in zip(REMAIN,REMAIN[1:],SHARE):
        n,d=tree_bound(m*SHORT*(r-s)*c,True)
        nf+=n
        df+=d
    return max(LIMIT,n1+n2+nf),d1+d2+df+3


def fit_chain(grad,x0,L,T,B=None,k=0):
    """Keep a specified leaf scale and fit as many stages as possible using a
    second bound obtained by bounding each possible child mass.
    Useful for small test cases. For the asymptotic guarantee use solve().
    """
    if B is None:
        B=T
    if k<0 or 2**k>T or B<0:
        raise ValueError("need 2**k <= T and nonnegative k,B")
    N=1<<k
    j=0
    count,choices=0,0
    while True:
        n,d=tree_bound(Q(2**j))
        if N*(count+n)>T or choices+d>B:break
        count+=n
        choices+=d
        j+=1
    r=run_chain(grad,x0,L,k,j-1)
    if r.calls>T or len(r.decisions)>B:
        raise ArithmeticError("tree bound failed")
    r.steps.extend([0.0]*(T-len(r.steps)))
    return r
\end{lstlisting}

\codefile{method/audit.py}{Budget and guarantee tests for the deterministic algorithm.}
\begin{lstlisting}
"""Numerical regression checks. Objective values are only used after replay."""
from math import isclose
if __package__:
    from .gradient_policy import *
else:
    from gradient_policy import *

def require(ok,label):
    if not ok:raise ArithmeticError(label)

def asymmetric(x):
    return (max(-0.508,min(x[0],1.0)),)
def value(x):
    d=asymmetric(x)[0]
    return d*x[0]-.5*d*d

def replay(grad,fun,x0,run,L=1.0):
    x=tuple(x0)
    samples=[]
    for h in run.steps[:run.calls-1]+[0.0]:
        g=tuple(t/L for t in grad(x))
        samples.append((fun(x)/L,norm2(g)))
        x=move(x,g,h)
    require(all(isclose(v,w,abs_tol=1.e-12) for v,w in zip(x,run.x)),"replay")
    for idx,(i,j,M,tau,n) in enumerate(run.stages):
        require(abs(1+fsum(run.steps[i:j])-M)<1.e-9*M,"mass")
        f,G=samples[j]
        raw=[run.steps[r]*(2*(samples[r][0]-f)+(1-run.steps[r])*samples[r][1]) for r in range(i,j)]
        C=fsum(raw)-M*(M-1)*G
        tol=2.e-10*(1+fsum(map(abs,raw))+M*M*G)
        coarse=2**idx
        require(C+tol>=tau*(n-K*ZETA*coarse**NU),"induction at stage root")
        require(n<=9*K*ZETA*coarse**NU,"stage budget")
    f0=samples[0][0]
    f,G=samples[-1]
    R2=norm2(x0) # these tests have a minimum at 0 with value 0
    tol=1.e-9*(1+R2)
    require(2*run.mass*f<=R2+tol,"gap")
    require(run.mass*G<=2*f0+tol,"gradient vs gap")
    require(run.mass**2*G<=R2+tol,"gradient vs distance")

if __name__=="__main__":
    runs=[]
    for z in [2740.0,2741.0]:
        r=fit_chain(asymmetric,[z],1,3000,18)
        replay(asymmetric,value,[z],r)
        print("x0 =",z,"calls =",r.calls,"decisions =",''.join(str(int(x)) for x in r.decisions),"h[2134] =",r.steps[2134])
        require(r.calls==2711-2*len(runs) and len(r.decisions)==7-len(runs),"benchmark counts")
        runs.append(r)
    require(runs[0].decisions==[False]*3+[True]+[False]*3,"extension")
    require(runs[1].decisions==[False]*6,"skip")
    require(runs[0].steps[:2134]==runs[1].steps[:2134] and runs[0].steps[2134]!=runs[1].steps[2134],"first differing step")
    cases=0
    for k in (0,1,3):
        for j in (0,5,7,9,11):
            for z in (0.,1.,35.,2740.0,10000.):
                out=run_chain(asymmetric,[z],1,k,j)
                replay(asymmetric,value,[z],out)
                cases+=1
            eig=(1.,.31,.031,.000013)
            grad=lambda x:tuple(3*a*b for a,b in zip(eig,x))
            fun=lambda x:dot(grad(x),x)/2
            x0=[1.,2.,-3.,1.]
            out=run_chain(grad,x0,3,k,j)
            replay(grad,fun,x0,out,3.)
            cases+=1
    for T in (1,2,11,160,1024,8192,32768):
        for B in (0,1,T//3,T,2*T):
            out=solve(asymmetric,[2740.0],1,T,B)
            require(len(out.steps)==T and out.calls<=T and len(out.decisions)<=B,"T,B")
            replay(asymmetric,value,[2740.0],out)
            cases+=1
    print("OK  two branch examples and",cases,"additional replays")
\end{lstlisting}

\codefile{method/internal.py}{Block-by-block tests of the deterministic algorithm.}
\begin{lstlisting}
"""Replay every visited block, including the unobservable support slack.

The optimizer only receives gradients. The tests reconstruct function values
after each call has already chosen its path. They verify numerical examples,
not the full analytic implication in the proof.
"""
from math import fsum
from dataclasses import dataclass
from fractions import Fraction as Q
from collections import Counter
if __package__:
    from .gradient_policy import _Run, K, NU, ZETA, LIMIT, SCALE, REMAIN, SHARE, move, norm2, dot
    from .audit import require, replay
else:
    from gradient_policy import _Run, K, NU, ZETA, LIMIT, SCALE, REMAIN, SHARE, move, norm2, dot
    from audit import require, replay

@dataclass
class Block:
    m: Q
    n: int
    C: float
    y: tuple
    g: tuple
    p: float
    error: float

def dist2(x,y):
    return norm2(v-w for v,w in zip(x,y))

class Audit(_Run):
    def __init__(self,grad,value,x,L,k,counts):
        self.fn=value
        self.counts=counts
        self.frames=[]
        super().__init__(grad,x,L,k)

    def block(self,m,tau,exact=True):
        X=self.out.x
        first=len(self.out.steps)
        self.frames.append([])
        realized,n=super().block(m,tau,exact)
        children=self.frames.pop()
        require(realized==m if exact else Q(93,100)*m<=realized<=m,"returned mass")
        steps=self.out.steps[first:]
        require(len(steps)+1==(1<<self.k)*n,"block count")
        M=float(m)*self.unit
        R=float(realized)*self.unit
        require(abs(1+fsum(steps)-R)<=1.e-10*R,"physical mass")
        last=self.out.x
        g=self.g
        y=move(last,g,1)
        f=self.fn(last)/self.L
        p=f-norm2(g)/2
        z=X
        terms=[]
        for h in steps:
            gz=tuple(t/self.L for t in self.grad(z))
            terms.append(h*(2*(self.fn(z)/self.L-f)+(1-h)*norm2(gz)))
            z=move(z,gz,h)
        C=fsum(terms)-R*(R-1)*norm2(g)
        err=1.e-9*(1+R*abs(f)+fsum(map(abs,terms))+R*R*norm2(g))
        require(C+err>=tau*(n-K*(ZETA if exact else 1.)*float(realized)**NU),"recursive price")
        require(C+dist2(y,[0.]*len(y))+2*R*p+R*R*norm2(g)<=norm2(X)+err,"optimum comparison")
        this=Block(realized,n,C,y,g,p,err)
        if self.frames:
            self.frames[-1].append(this)
        if m<LIMIT:
            self.counts['base']+=1
        elif exact:
            require(len(children)==2 and realized==m,"fixed split")
            self.counts['fixed']+=1
        else:
            A,B=children[:2]
            a,b=float(A.m/m),float(B.m/m)
            x=(1-a)/(1+a)
            u=a*x
            delta=x-b
            tol=1000*(err+sum(ch.error for ch in children))
            prev=A
            z=a
            score=tau*(A.n-K*float(A.m)**NU)
            prefix=A.C
            count=A.n
            E=A.C-score
            lam=x**(-2)-1
            ws=[1.]
            pcs=[]
            child_credit=score
            stop=len(children)-2
            require(0<=stop<=3,"valid depth")
            for i,child in enumerate(children[1:]):
                l=float(child.m/m)
                d=1-delta*float(REMAIN[i])
                v=d-z-l
                if i==0:
                    require(abs(v-u)<1.e-12,"first excess")
                    F=1+lam
                else:
                    require(abs(l-float(SHARE[i-1])*(d-z))<1.e-12,"fill mass")
                    Qz=(z-a)*(1-z)
                    Qd=(d-a)*(1-d)
                    beta=((z*l)**2-(d*v)**2)/(Qz*l*l-Qd*v*v)
                    F=(d*d-beta*Qd)/(l*l)
                    ws.append(lam/beta)
                Gp=M*M*norm2(prev.g)
                G=M*M*norm2(child.g)
                Delta=M*(prev.p-child.p)
                Y=dist2(prev.y,child.y)
                U=v*v*Gp-Y+2*l*Delta-l*l*G-child.C
                xi=(tau/F)*(child.n-K*(ZETA if i else 1)*float(child.m)**NU)
                est=(Y+l*l*G+xi-v*v*Gp)/(2*l)
                diff=(z*z-v*v)*Gp-(d*d-l*l)*G
                score+=xi+2*(z+v)*est+diff
                prefix+=child.C+2*(z+v)*Delta+diff
                count+=child.n
                mu=(z+v)/l
                E+=(1+mu)*(child.C-xi)+mu*U
                require(min(U,child.C-xi,Delta-est)>=-tol,"estimate and nonnegative slacks")
                require(abs(prefix-score-E)<=tol,"prefix identity")
                goal=tau*(count-K*float(d*float(m))**NU)
                if i<stop:
                    require(score<=goal+tol,"continued prefix")
                else:
                    require(score+tol>=goal,"last prefix")
                if i==0:
                    initial=U
                    suffix=child.C
                else:
                    suffix+=child.C+2*(z-a-u+v)*Delta+((z-a-u)**2-v*v)*Gp-((d-a-u)**2-l*l)*G
                pcs.append(score)
                child_credit+=ws[i]*F*xi
                z,prev=d,child
            require(count==n and abs(prefix-C)<=tol,"return and replay")
            require(abs(z-float(realized/m))<1.e-12,"actual output mass")
            if stop==3:
                RA=(x-u)*M*(A.p-prev.p)+u*u*M*M*norm2(A.g)-x*x*G-suffix
                require(2*RA+tol>=initial,"retained support slack")
                require(min(w-t for w,t in zip(ws,ws[1:]+[0.]))>0,"positive weights")
                mixed=fsum((w-t)*sc for sc,w,t in zip(pcs,ws,ws[1:]+[0.]))
                require(mixed+tol>=child_credit,"weighted scores")
            self.counts['end'+str(stop)]+=1
        return realized,n

def main():
    counts=Counter()
    # Closed-form gradients ranging from asymmetric clipping to a smooth
    # nonquadratic example. Each function has value zero at the origin.
    for c in (.49,.5,.508,.50865):
        def g(z):
            return (max(-c,min(z[0],1.0)),)
        def f(z):
            u=g(z)[0]
            return u*(z[0]-.5*u)
        for start in (2739.9,2739.93,2740.,2741.):
            x0=(start,)
            out=Audit(g,f,x0,1,0,counts).chain(11)
            replay(g,f,x0,out)
    from math import hypot
    def grad(x):
        return tuple(a/hypot(1,a) for a in x)
    def fun(x):
        return fsum(a*a/(hypot(1,a)+1) for a in x)
    for k in (0,1,2):
        for x0 in [(0.,0.),(.05,-105.),(-2047.,430.,1.)]:
            out=Audit(grad,fun,x0,1,k,counts).chain(11)
            replay(grad,fun,x0,out)
    for i,cut in enumerate([.44,.47,.46,.45]):
        def g(x):
            return (max(-cut,min(x[0],1.0)),)
        def f(x):
            u=g(x)[0]
            return u*(x[0]-.5*u)
        out=Audit(g,f,[float(SCALE*256)],1,0,counts)
        mass,n=out.block(Q(256),1.,False)
        require(out.out.decisions==[True]*i+([False] if i<3 else []),"four endpoints")
        require(n==[201,206,208,210][i],"small examples")
    require(all(counts["end"+str(i)] for i in range(4)),"all endpoints")
    print("OK  25 chains and four isolated blocks,",sum(counts.values()),"recursive calls")
    print("    ",dict(sorted(counts.items())))

if __name__=="__main__":
    main()
\end{lstlisting}

\codefile{method/fair_schedule.py}{The two samplers of \cref{sec:random}. It reads the tree data in \cref{sec:code-proof}.}
\begin{lstlisting}
"""Two fixed-horizon algorithms of Section 7. Python 3.9+.

A fixed integer seed determines every step, independently of the instance.
The recursion, stopping tests and bit accounting use exact arithmetic.
Only the emitted real steps are rounded to floating point.
"""
from dataclasses import dataclass
from fractions import Fraction as Q
from functools import total_ordering, lru_cache
from math import isqrt, sqrt, fsum, exp, log
from pathlib import Path
from bisect import bisect_left, bisect_right
from itertools import accumulate
import json

ROOT = Path(__file__).resolve().parents[1]/"proof"
RHO = 1+sqrt(2)


class Rule:
    def __init__(self,n):
        data = json.loads((ROOT/f"tree{n}.json").read_text())
        self.top,self.bot = data["exponent"]
        self.mass = tuple(Q(m,10000) for m in data["mass"])
        self.excess = tuple(Q(u,10000) for u in data["excess"])
        weights = {int(i):w for i,w in data["path_weights"].items()}
        self.labels = tuple(sorted(weights))
        self.cumulative = tuple(accumulate(weights[i] for i in self.labels))
        self.paths = {}
        for leaf in self.labels:
            i,ids = leaf,[]
            while i >= 0:
                ids.append(i)
                i = data["parent"][i]
            self.paths[leaf] = tuple(reversed(ids))
        if n == 17:
            self.C,self.mult,self.base = Q(5,4),4,167
        elif n == 25:
            self.C,self.mult,self.base = Q(127,100),5,239
        else:
            raise ValueError("unknown rule")


RULES = {n:Rule(n) for n in (17,25)}


def _capacities():
    A = [0,10000]
    while A[-1] < 2390000:
        i = len(A)//2
        a,b = A[i], A[len(A)-i]
        A.append((a+b+isqrt((a+b)**2+4*a*b))//2)
    return tuple(Q(v,10000) for v in A)


CAPACITY = _capacities()


@total_ordering
class Amount:
    """An exact expression a + b*c^(1/k), with rational coefficients."""
    def __init__(self,c,a,b,k=3):
        self.c,self.a,self.b,self.k = Q(c),Q(a),Q(b),k

    def _coerce(self,y):
        if isinstance(y,Amount):
            if y.c != self.c or y.k != self.k:
                raise ValueError("incompatible radicals")
            return y
        return Amount(self.c,y,0,self.k)

    def __sub__(self,y):
        y = self._coerce(y)
        return Amount(self.c,self.a-y.a,self.b-y.b,self.k)

    def __mul__(self,t):
        return Amount(self.c,self.a*t,self.b*t,self.k)

    def _compare(self,y):
        # Compare b*c^(1/k) with -a using the strictly increasing map
        # t -> sign(t)*abs(t)^k. This handles even k as well.
        d = self-y
        if not d.b:
            return d.a
        if not d.a or (d.a > 0) == (d.b > 0):
            return d.b
        lhs = abs(d.b.numerator*d.a.denominator)**self.k*d.c.numerator
        rhs = abs(d.a.numerator*d.b.denominator)**self.k*d.c.denominator
        return lhs-rhs if d.b > 0 else rhs-lhs

    def __lt__(self,y):
        return self._compare(y) < 0

    def __eq__(self,y):
        return self._compare(y) == 0

    def __float__(self):
        # At large horizons c can overflow double precision even though
        # its kth root is quite small. No decision uses this conversion.
        if not self.b:
            return float(self.a)
        try:
            radical = float(self.c)**(1/self.k)
        except OverflowError:
            radical = exp((log(self.c.numerator)-log(self.c.denominator))/self.k)
        return float(self.a)+float(self.b)*radical


def root_mass(U,nodes=25):
    if not isinstance(U,int) or U < 10:
        raise ValueError("U must be an integer >=10")
    r = RULES[nodes]
    return Amount((U/r.C)**r.top,0,1,r.bot)


def _small(x,k):
    """Scale one observation or a single short step by k balanced joins."""
    if k:
        yield from _small(x,k-1)
        yield 1+float(x)*RHO**(k-2)
        yield from _small(x,k-1)
    elif x > 1:
        yield max(0.,float(x-1))


@lru_cache(maxsize=256)
def _full_base(j,k):
    """A base node at full capacity depends only on j and the scale."""
    if j == 1:
        return tuple(_small(Amount(1,1,0),k))
    i = j//2
    u = CAPACITY[j]-CAPACITY[i]-CAPACITY[j-i]
    return _full_base(i,k)+(1+float(u)*RHO**k,)+_full_base(j-i,k)


def _base(x,k):
    if x < 1 or x > CAPACITY[-1]:
        raise ArithmeticError("base mass out of range")
    if x < 2:
        yield from _small(x,k)
        return
    j = bisect_left(CAPACITY,x)
    cap_a,cap_b = CAPACITY[j//2], CAPACITY[j-j//2]
    a = min(x-1,x._coerce(cap_a))
    b = min(x-a,x._coerce(cap_b))
    u = x-a-b
    if u < 0 or a < 1 or b < 1:
        raise ArithmeticError("invalid deterministic split")
    if a == cap_a:
        yield from _full_base(j//2,k)
    else:
        yield from _base(a,k)
    yield 1+max(0.,float(u))*RHO**k
    if b == cap_b:
        yield from _full_base(j-j//2,k)
    else:
        yield from _base(b,k)


@dataclass
class Sample:
    steps: list
    digits: tuple        # terminal node at each split, in preorder
    calls: int           # observations, including the endpoint
    bits: int            # number of fair bits actually inspected
    mass: float          # mass before padding by terminal zeros
    level: int           # coarse unit uses 2**level observations


def sample(T,B,seed,nodes=25):
    """Produce T dimensionless steps using up to B independent fair bits.

    Use a uniform random integer in [0,2**B). Choose nodes=25 for 1.34 or
    nodes=17 for 4/3. The tree reads low-order
    seven-bit words. Unused bits have no effect. Each update in actual
    coordinates is x <- x - (h/L)*grad_f(x).
    """
    if not all(isinstance(t,int) for t in (T,B,seed)) or T < 1 or B < 0 or seed < 0 or seed.bit_length() > B:
        raise ValueError("invalid horizon, bit budget or seed")
    if nodes not in RULES:
        raise ValueError("choose 17 or 25 nodes")
    r = RULES[nodes]
    U = min(T,r.mult*(B+1)-1)
    digits = []
    if U < 10:
        k = T.bit_length()-1
        x = Amount(1,1,0)
        steps = list(_small(x,k))
    else:
        k = (T//U).bit_length()-1
        x = root_mass(U,nodes)
        cap = U//r.mult
        data = (seed & ((1<<cap)-1)).to_bytes((cap+7)//8,"little")
        def emit(y):
            if y < r.base:
                yield from _base(y,k)
                return
            at = 7*len(digits)
            if at+7 > cap:
                raise ArithmeticError("bit bound")
            i,offset = divmod(at,8)
            digit = (int.from_bytes(data[i:i+2],"little") >> offset) & 127
            leaf = r.labels[bisect_right(r.cumulative,digit)]
            digits.append(leaf)
            for j in r.paths[leaf]:
                if j:
                    yield 1+float(y*r.excess[j])*RHO**k
                yield from emit(y*r.mass[j])
        steps = list(emit(x))
    calls = 1+len(steps)
    bits = len(digits)*7
    if calls > T or bits > B or bits*r.mult > T:
        raise ArithmeticError("budget")
    mass = float(x)*RHO**k
    if abs(1+fsum(steps)-mass) > 1.e-10*mass:
        raise ArithmeticError("incorrect mass")
    steps.extend([0.]*(T-len(steps)))
    return Sample(steps,tuple(digits),calls,bits,mass,k)
\end{lstlisting}

\codefile{method/audit_random.py}{Enumeration and tests of the samplers.}
\begin{lstlisting}
"""Exact replay at T=80 plus floating-point tests of the fair-bit sampler."""
from fractions import Fraction as Q
from math import isqrt, fsum
from random import Random
from collections import Counter
if __package__:
    from .fair_schedule import sample, root_mass
else:
    from fair_schedule import sample, root_mass


def require(claim, label):
    if not claim:
        raise ArithmeticError(label)


# A second transcription in path form, independent of the sampler.
P = [
    (14, (0,1,2)), (20, (0,3,4)), (26, (0,5,6)), (13, (0,7,8)),
    (18, (0,7,9,10)), (16, (0,7,11,12)), (15, (0,7,13,14)), (6, (0,7,9,15,16))
]
M = [1438,60,6752,179,6423,557,5651,949,5010,1004,3116,342,4138,110,4632,522,2079]
U = [0,13,1737,67,1893,211,2143,530,2073,407,2556,128,2475,27,2314,114,2957]
A = [0,10000]
for j in range(2,58):
    a,b = A[j//2], A[(j+1)//2]
    A.append((a+b+isqrt(a*a+6*a*b+b*b))//2)


def exact_base(x):
    if x == 1:
        return []
    if x < 2:
        return [x-1]
    j = next(i for i,t in enumerate(A) if t >= 10000*x)
    a0,b0 = Q(A[j//2],10000),Q(A[(j+1)//2],10000)
    u = max(Q(0),x-a0-b0)
    a = min(a0,x-1)
    b = x-a-u
    require(1 <= a <= a0 and 1 <= b <= b0 and 0 <= u*x <= a*b, "base split")
    return exact_base(a)+[1+u]+exact_base(b)


def exact_path(x,nodes,extra=()):
    steps = []
    for i in nodes:
        if i:
            steps.append(1+x*U[i]/10000)
        m = x*M[i]/10000
        if m >= 167:
            require(i == 2 and x == 256 and extra, "only the longest terminal splits")
            steps += exact_path(m,extra)
        else:
            steps += exact_base(m)
    require(1+sum(steps) == x and min(steps) >= 0, "mass conservation")
    return steps


def replay(steps):
    # f'(x)=clip(x,-1,1), f(0)=0, x0=127. Return the three scaled
    # losses, then C/R^2. No conversion to floats.
    def obs(x):
        g = min(Q(1),max(Q(-1),x))
        return g*(x-g/2),g
    R = x = Q(127)
    f0,_ = obs(x)
    S = Q(0)
    for h in steps:
        f,g = obs(x)
        S += h*(2*f+(1-h)*g*g)
        x -= h*g
    f,g = obs(x)
    C = S-255*(2*f+256*g*g)
    return 512*f/(R*R), 256*g*g/(2*f0), 256**2*g*g/(R*R), C/(R*R)


def law_test():
    means = [Q(0)]*4
    terms = [path[-1] for w,path in P for _ in range(w)]
    require(len(terms) == 128, "fair digit")
    hist = Counter((terms[v%128],terms[v//128]) if terms[v%128] == 2 else (terms[v%128],)
                   for v in range(1<<14))
    nr = 0
    observations = []
    for w,path in P:
        for z,extra in (P if path[-1] == 2 else [(128,())]):
            key = (path[-1],)+(extra[-1:] if extra else ())
            qty = w*z
            require(hist.pop(key) == qty, "probability")
            steps = exact_path(Q(256),path,extra)
            observations.append(len(steps)+1)
            values = replay(steps)
            means = [a+b*qty/16384 for a,b in zip(means,values)]
            if key == (16,):
                require(values[1] == Q(256,253) and values[2] == Q(256**2,127**2)
                        and values[3] < Q(-36,10), "bad individual path")
            # Compare the actual sampler at both ends of each word interval.
            for extreme in (min,max):
                seed = sum(extreme(i for i,t in enumerate(terms) if t == leaf) << (7*j)
                           for j,leaf in enumerate(key))
                if extreme == max:
                    seed += (1<<20)-(1<<(7*len(key)))
                ans = sample(80,20,seed,nodes=17)
                require(ans.digits == key and ans.bits == 7*len(key), "decoded word")
                require(ans.calls == len(steps)+1 and len(ans.steps) == 80, "observations")
                require(all(abs(h-float(t)) < 1.e-10 for h,t in zip(ans.steps,steps))
                        and not any(ans.steps[len(steps):]), "numerical step transcription")
            nr += 1
    require(not hist and nr == 15 and (min(observations),max(observations)) == (75,78), "coverage")
    require(all(0 <= t <= 1 for t in means[:3]) and means[3] >= 0, "average guarantee")
    digits = [int(x*10**6) for x in means]
    require(digits == [25359,47522,190834,783755], "printed averages")
    print("OK  T=80 B=20, 16384 low words, 15 exact paths, 30 endpoint seed checks, 75-78 observations")
    print("OK  scaled Huber means, floor after multiplication by 10^6:",digits)
    print("OK  path ending at 16 has probability 3/64, scaled G=256/253, scaled D=65536/16129")


def law_test_25():
    weights = [11,17,20,2,6,16,17,9,9,9,9,3]
    actual = Counter()
    calls = []
    means = [0.,0.]
    for seed in range(128):
        ans = sample(80,16,seed,nodes=25)
        require(ans.bits == 7 and len(ans.digits) == 1, "one fair digit at T=80")
        require(abs(ans.mass/(80/1.27)**1.34-1) < 1.e-12, "root")
        leaf, = ans.digits
        actual[leaf] += 1
        calls.append(ans.calls)
        x = 126.
        for t in ans.steps:
            x -= t*min(1.,max(-1.,x))
        g = min(1.,max(-1.,x))
        G,D = ans.mass*g*g/251, (ans.mass*g/126)**2
        if leaf == 16:
            require(G > 1 and D > 4, "bad individual path in tree25")
        means[0] += G/128
        means[1] += D/128
    require((min(calls),max(calls)) == (76,79), "tree25 work")
    require(actual == dict(zip(range(2,25,2),weights)), "tree25 weights")
    require(abs(means[0]-.0726119070) < 1.e-8 and abs(means[1]-.295790397) < 1.e-8, "tree25 means")
    require(abs(float(root_mass(10**6))/(10**6/1.27)**1.34-1) < 1.e-12, "large root")
    print("OK  T=80 B=16, 128 low words, 12 tree25 paths, 76-79 observations, floating Huber replay")
    print("OK  float conversion of the root mass at U=1000000")


def sampling_test(nodes):
    rng = Random(8417249)
    tests = ((1,0),(8,1),(10,10),(20,3),(64,16),(79,21),(256,16),
             (510,80),(512,128),(1024,90),(1563,1000),(4096,1024))
    for T,B in tests:
        for seed in (0,(1<<B)-1,rng.getrandbits(B)):
            a = sample(T,B,seed,nodes=nodes)
            require(len(a.steps) == T and a.calls <= T and min(a.steps) >= 0, "horizon")
            require(a.bits == 7*len(a.digits) <= min(B,T//(4 if nodes == 17 else 5)), "bit budget")
            require(not any(a.steps[a.calls-1:]), "padding")
            require(abs(1+fsum(a.steps)-a.mass) <= 1.e-10*a.mass, "mass")
    print(f"OK  {3*len(tests)} seeded runs through T=4096, tree{nodes}")


if __name__ == "__main__":
    law_test()
    law_test_25()
    sampling_test(17)
    sampling_test(25)
\end{lstlisting}

\codefile{method/one_step.py}{One-step laws and test functions of \cref{sec:one,sec:support}.}
\begin{lstlisting}
"""One-step laws and scalar/planar checks in Sections 9-11.
Floating-point diagnostics only. Input n counts continuous cells or, for
fair_grid.py, equally likely outcomes. No optimization solvers are used.
"""
from math import ceil, exp, expm1, fsum, log2, sqrt
from dataclasses import dataclass

def require(claim,name):
    if not claim:
        raise ArithmeticError(name)

def root(fn):
    lo,hi=1.,2.
    require(fn(lo)<0<fn(hi),"bracket")
    for _ in range(64):
        x=(lo+hi)/2
        if fn(x)<0:lo=x
        else:hi=x
    return (lo+hi)/2

@dataclass
class Problem:
    theta: float=0.
    def __post_init__(self):
        t=self.theta
        if t<0 or t>1:raise ValueError("theta must lie in [0,1]")
        self.b=b=root(lambda h:2*(1+t*(h-1))*exp(h-1)-1-2*h-t*(h*h-1))
        self.h0=root(lambda h:(h-1)**2*self.denom(h)-1)
        self.a=b-1
        self.alpha=exp(1-b)
        self.c=1/self.denom(b)
        self.p=(1-t*self.c)/2
        self.end=self.p*self.alpha+t*self.c
        self.cont=self.p*(1-self.alpha)
        require(abs(self.p+self.end+self.cont-1)<1e-14,"probabilities")
        require(abs(self.end-(1+t*b)*self.c)<1e-14,"endpoint")
        require(abs(self.p*(2-(2*b+1)*self.alpha)-self.c*t*b*(1-b))<1e-14,"upper bound")
        u=self.h0-1
        require(abs((1-t*u*u)/u-2*u*(1+t*u)/(1-u))<1e-13,"deterministic")
        dual=exp(self.a)*(2*b-1+t*(b*b-2*b+2))-t
        require(abs(self.c*dual-expm1(self.a))<1e-13,"lower bound")
    def denom(self,h):
        return 1+2*h+self.theta*h*h
    def S(self,t):
        """Survival on (1,b), using its interior limits at the endpoints."""
        return self.p*exp(1-t)+self.theta*self.c
    def cell(self,l,r):
        d=r-l
        offset=d/2-d*d/12+d**4/720 if d<1e-4 else 1-d/expm1(d)
        return l+offset,(-expm1(-d))*self.p*exp(1-l)
    def law(self,n,scalar=False):
        """Pairs of (step, probability). The graded mesh uses O(n) atoms."""
        if n<2:raise ValueError("n must be at least 2")
        ans=[(1.,self.p)]
        if scalar:
            w=self.a
            strips=[]
            while w>1/n**2:
                strips.append((self.b-w,self.b-w/2,ceil(n*w**.25/2)))
                w*=.5
            strips.append((self.b-w,self.b,1))
        else:strips=[(1.,self.b,n)]
        for left,right,count in strips:
            for i in range(count):
                ans.append(self.cell(left+(right-left)*i/count,left+(right-left)*(i+1)/count))
        ans.append((self.b,self.end))
        return ans
    def planar_loss(self,h):
        if h<0:raise ValueError("nonnegative steps only")
        denom=(1-self.theta)*(2*self.b-1)+self.theta*(self.b**2+1-self.alpha)
        return (1-self.alpha+self.alpha*max(1-h,0)**2+max(h-self.b,0)**2)/denom
    def witnesses(self,pi):
        """Scalar lower witnesses. For theta>0 the hinge samples need not
        maximize the ratio over all possible knot locations."""
        pi=sorted(pi,reverse=True)
        require(abs(fsum(p for h,p in pi)-1)<1e-12 and min(p for h,p in pi)>0,"law")
        entropy=-fsum(p*log2(p) for h,p in pi)
        quad=fsum(p*(h-1)**2 for h,p in pi)
        total=m1=m2=0.
        hinge=0.
        for x,p in pi:
            hinge=max(hinge,(1-total+total*(1+x)**2-2*(1+x)*m1+m2)/self.denom(x))
            total+=p
            m1+=p*x
            m2+=p*x*x
        plane=fsum(p*self.planar_loss(h) for h,p in pi)
        require(abs(plane-self.c)<1e-11,"baseline")
        return len(pi),entropy,max(quad,hinge,plane)-self.c

def geometry_check(P,eps):
    """Perturb D by eps times a tent and check projection on a finite net.
    The tent integral is analytic. eps may be positive or negative.
    """
    a,b,alpha=P.a,P.b,P.alpha
    l,m,r=1+a/4,1+a/2,1+3*a/4
    def data(h):
        if h<=1:
            d=alpha*h
            u=alpha*h*h
            derivative=alpha
        else:
            d=alpha*exp(h-1)
            u=2*d-alpha
            derivative=d
        for x,c in [(l,1),(m,-2),(r,1)]:
            u+=eps*c*max(0,h-x)**2
            d+=eps*c*max(0,h-x)
            derivative+=eps*c*(h>x)
        v=sqrt(max(u-d*d,0.))
        require(derivative<=1+2e-14 and derivative*u>=d*d-2e-14,"curve derivative")
        return d,u,v
    grid=[i/48 for i in range(48)]+[1+a*i/128 for i in range(129)]
    pts=[]
    for t in grid:
        d,u,v=data(t)
        pts.append((t-d,-v))
    for t,(x,y) in zip(grid,pts):
        d,u,v=data(t)
        largest=max(d*(s-x)+v*(z-y) for s,z in pts)
        require(largest<2e-13,"projection among vertices")
        if not eps and t>=1:
            require(abs(1-2*d+u-(1-alpha))<2e-13,"flat segment")
    d,u,v=data(b)
    nrm=(1-P.theta)*(2*b-1)+P.theta*(b*b+u-1)
    base=(1-P.theta)*(2*b-1)+P.theta*(b*b+1-alpha)
    require(abs(nrm-base-2*eps*P.theta*(a/4)**2)<2e-13,"perturbed denominator")

if __name__=="__main__":
    print("theta      b*           c*           p*          m*         deterministic")
    for k in range(21):
        P=Problem(k/20.)
        for eps in [-.005,0.,.005]:
            geometry_check(P,eps)
        if k%5==0:
            print(f"{P.theta:.2f}  {P.b:12.9f}  {P.c:12.9f}  {P.p:12.9f}  {P.cont:12.9f} {(P.h0-1)**2:12.9f}")
    print("OK  21 parameter values and 63 planar curves, 177 projection points each")
    P=Problem()
    print("Lower witnesses only. These are not computed worst-case values.")
    print("mesh         n    atoms   entropy(bits)  witnessed excess")
    for scalar in (False,True):
        for n in (8,16,32,64,128,256):
            length,H,excess=P.witnesses(P.law(n,scalar))
            print(f"{'graded' if scalar else 'uniform':10s} {n:4d} {length:7d}  {H:12.6f}  {excess:16.9g}")
\end{lstlisting}

\codefile{method/fair_grid.py}{The rounding construction of \cref{sec:fair}.}
\begin{lstlisting}
"""Floating-point realization of the directed rounding in Section 11.

The construction is asymptotic. D controls the density bound (larger D
requires larger n). The numerical checks below test monotonicity, balance and
the probability grid. They do not certify worst-case risk.
"""
from math import ceil, floor, fsum, log, sqrt
if __package__:
    from .one_step import Problem, require
else:
    from one_step import Problem, require

def fair_grid(P,n,D=8192):
    """Return (law, diagnostics). Steps repeated by the decoder are merged.
    Each probability is an integer multiple of 1/n. For n=2**B the output
    can be sampled by a B-bit uniform integer and cumulative multiplicities.
    """
    if not isinstance(n,int) or n<2 or D<=0:
        raise ValueError("n>=2 and D>0 required")
    q=1/n
    a,b=P.a,P.b
    radius=sqrt(D*q)
    if radius>=a:
        raise ValueError("increase n or reduce D for this asymptotic mesh")
    cutoff=min(a,max(P.theta,radius))
    R=a
    J=0
    while R/2>=cutoff:
        R/=2
        J+=1
    tail=P.theta<radius
    if tail and J==0:
        raise ValueError("need a regular strip, increase n")
    m=1 if tail else floor(R*R/(D*q))
    require(m>=1,"regular subdivision")
    def level(t):
        return ceil(n*P.S(t))
    def integral(u,v):
        return P.S(u)-P.S(v)+P.theta*P.c*(v-u)
    def cell(u,v,beta,collect=False):
        """Place all unit jumps using the inverse survival function."""
        low,high=level(v),level(u)
        constant=P.theta*P.c
        left,right=P.S(u),P.S(v)
        def knot(i):
            threshold=i*q-beta
            if threshold>=left:return u
            if threshold<=right:return v
            return min(v,max(u,1-log((threshold-constant)/P.p)))
        drops=[knot(i) for i in range(high,low,-1)]
        if collect:return drops
        return q*(low*(v-u)+fsum(t-u for t in drops))-integral(u,v)
    # Tail jumps are fixed before computing the outgoing mass of each strip.
    debts={}
    if tail:
        for j in range(J):
            u,v=b-R*2.**(-j),b-R*2.**(-j-1)
            debts[j]=cell(u,v,q)/(R*2.**j)
            require(-1e-10<=debts[j]<=q*.5+1e-10,"tail density")
    regular=[]
    for j in range(J-1,-1,-1):
        count=m*4**j
        left=b-R*2**(j+1)
        dx=R*2**j/count
        for i in range(count):
            regular.append((left+i*dx,left+(i+1)*dx,debts.get(j,0.)))
    if not tail:
        regular.extend((b-R+i*R/m,b-R+(i+1)*R/m,0.) for i in range(m))
    # Force coincident boundaries even when binary addition rounds differently.
    regular=[(1. if i==0 else regular[i-1][1],v,r) for i,(u,v,r) in enumerate(regular)]
    regular[-1]=(regular[-1][0],b-R if tail else b,regular[-1][-1])
    steps={}
    def add(t,k):
        if k:
            steps[t]=steps.get(t,0)+k
    add(1.,n-level(1.))
    maxerr=0.
    for i,(u,v,debt) in enumerate(regular):
        last=i+1==len(regular)
        other=0. if last else regular[i+1][1]-v
        goal=4*q*((v-u)-other)-debt*(v-u)
        lo,hi=(q,7*q) if last else (-6*q,q)
        require(cell(u,v,lo)<=goal+2e-14 and cell(u,v,hi)>=goal-2e-14,"mean bracket")
        for _ in range(44):
            h=(lo+hi)/2
            if cell(u,v,h)<goal:lo=h
            else:hi=h
        h=(lo+hi)/2
        maxerr=max(maxerr,abs(cell(u,v,h)-goal))
        for t in cell(u,v,h,True):
            add(t,1)
    if tail:
        for t in cell(b-R,b,q,True):
            add(t,1)
    add(b,level(b))
    require(sum(steps.values())==n and min(steps.values())>0,"grid weights")
    require(min(steps)>=1. and max(steps)<=b and maxerr<1e-12,"support and balance")
    jumps=sorted(steps.items())
    survival=n
    sup=0.
    for t,k in jumps:
        if t>1.:
            sup=max(sup,abs(survival*q-P.S(t)))
        survival-=k
        if t<b:
            sup=max(sup,abs(survival*q-P.S(t)))
    require(survival==0 and sup<7.0001*q,"survival discrepancy")
    return [(t,k*q) for t,k in jumps],(len(regular),J,tail,maxerr,sup/q)

if __name__=="__main__":
    print("theta  B   cells  J  tail   max balance error   sup err / q   witnessed excess")
    for theta in (0.,.25,.5,1.):
        P=Problem(theta)
        B=17
        pi,stats=fair_grid(P,2**B)
        cells,J,tail,err,ratio=stats
        excess=P.witnesses(pi)[2]
        print(f"{theta:5.2f} {B:2d} {cells:7d} {J:2d} {int(tail):5d} {err:18.3g} {ratio:13.5g} {excess:18.5g}")
    print("OK  floating-point rounding checks. Last column uses lower witnesses only.")
    for theta in (0.,.1):
        pi,(cells,J,tail,err,ratio)=fair_grid(Problem(theta),1<<16,D=256)
        require(J>=3 and tail==(theta==0.) and cells>=21,"multiple scales")
        print(f"OK  multiscale test theta={theta}, D=256, B=16, cells={cells}, J={J}, tail={tail}")
\end{lstlisting}

\subsection{Exact checks and tree data}\label[appendix]{sec:code-proof}
The script \file{proof/tree.py} also compares the tree data with the tables printed in this paper and with \file{lean/Tree.lean}. For that comparison the \LaTeX{} source of the paper must be saved as \texttt{manuscript/main.tex}.

\codefile{proof/check.py}{Rational identities, the coefficients in \cref{lem:cost} and the certificate of \cite{Z}.}
\begin{lstlisting}
"""Exact finite checks for the gradient-only branching rule. Python 3.9+."""
from fractions import Fraction as Q
from itertools import product
from pathlib import Path
import json

def require(claim, label):
    if not claim:
        raise ArithmeticError(label)

def cost_checks():
    """Reconstruct the two polynomials of Section 6 by exact rational interpolation."""
    from math import comb
    nu=Q(400,511)
    zeta=Q(151,150)
    R=(Q(1),Q(2,5),Q(3,20),Q(0))
    C=(Q(2,3),Q(2,3),Q(3,4))
    q=tuple((r-t)*c for r,t,c in zip(R,R[1:],C))
    t0=Q(57,1000)
    points=[Q(43,100),Q(17,50)]+[t*t0 for t in q]
    amps=[Q(z,10**6) for z in [516520,429786,51836,26122,19204]]
    for s,A in zip(points,amps):
        require(A**511>=s**400,"Taylor coefficient")
    k=nu*(1-nu)/2
    require(k+k*(2-nu)/3*Q(100,93)**3*Q(7,100)<=Q(89,1000),"lower curvature")
    def U(i,y):
        h=y/points[i]-1
        return amps[i]*(1+nu*h-k*h*h+k*(2-nu)*h**3/3)
    def value(X,Y,flexible):
        x=(Q(382,1000)+Q(413,1000)*X)/(1+X)
        d=(Q(44,1000)+Q(70,1000)*Y)/(1+Y)
        a=(1-x)/(1+x)
        if not flexible:
            return (1+X)**6*(1+x)**3*(U(0,a)+zeta*(U(0,x)-1))
        f=U(0,a)+U(1,x-d)-1+nu*d+Q(89,1000)*d*d
        common=Q(1)
        for i,(r,t,c) in enumerate(zip(R,R[1:],C)):
            z=1-r*d
            y=1-t*d
            D=(z*c)**2-(y*(1-c))**2
            N=(z-a)*(1-z)*c*c-(y-a)*(1-y)*(1-c)**2
            w=(1/(x*x)-1)*N/D
            f+=w*(zeta*U(i+2,q[i]*d)-nu*(r-t)*d-k*(r*r-t*t)*d*d)
            common*=D
        return (1+X)**8*(1+Y)**9*(1+x)**3*x*x*common*f
    def lagrange(n,i):
        a=[Q(1)]
        for j in range(n+1):
            if j!=i:
                a=[(v-j*w)/(i-j) for v,w in zip([Q(0)]+a,a+[Q(0)])]
        return a
    for nx,ny,flex,cap in [(6,0,False,-Q(1,10000)),(8,9,True,-Q(1,10**7))]:
        co=[[Q(0)]*(ny+1) for _ in range(nx+1)]
        pairs=list(product(range(nx+1),range(ny+1)))
        for i,j in pairs:
            v=value(i,j,flex)
            X,Y=lagrange(nx,i),lagrange(ny,j)
            for r,s in pairs:
                co[r][s]+=v*X[r]*Y[s]
        m=max(co[r][s]/(comb(nx,r)*comb(ny,s)) for r,s in pairs)
        print("    row bounds x 10^9:",[1+max((co[r][s]*10**9)//(comb(nx,r)*comb(ny,s)) for r in range(nx+1)) for s in range(ny+1)])
        require(m<=cap,"coefficient signs")
        for X,Y in [(1,2),(12,9),(Q(1,3),Q(2,5))]:
            require(sum(co[i][j]*X**i*Y**j for i,j in pairs)==value(X,Y,flex),"coefficient replay")
        print(f"OK  {len(pairs)} coefficients, normalized maximum <= {cap} (approx. {float(m):.9g})")
    a,b=1,0
    for _ in range(400):
        a,b=a+2*b,a+b
    require(2**511>a and (2**511-a)**2>2*b*b and 511*40>400*51,"strict exponents")
    require(118**400<29**400*3**511,"ternary exponent")
    for j in range(1,210):
        require((j+1)**511<=4**511*j**400,"base interval")
    require(5**511<3**511*2**400 and Q(45,2)*4*zeta<96,"geometric sum")
    print("OK  five Taylor bounds, minorant, leaf counts, series and exponents")


def branch_checks():
    cost_checks()
    def join(a,b,u,ca,cb,pa,pb,ga,gb):
        return ca+cb+2*(a+u)*(pa-pb)+(a*a-u*u)*ga-((a+u+b)**2-b*b)*gb
    def comp(u,b,pa,pb,ga,gb,cb):
        return (b-u)*(pa-pb)+u*u*ga-b*b*gb-cb
    # Linear forms in the five p,G,C triples, four lower bounds and four
    # squared displacements. This grid supplements the symbolic paper proof.
    R=(Q(1),Q(2,5),Q(3,20),Q(0))
    C=(Q(2,3),Q(2,3),Q(3,4))
    grid=product((Q(382,1000),Q(2,5),Q(413,1000)),(Q(44,1000),Q(1,20),Q(3,50),Q(7,100)))
    for x,delta in grid:
        a=(1-x)/(1+x)
        u=a*x
        b=x-delta
        lam=x**-2-1
        Q0=lambda z:(z-a)*(1-z)
        d=[1-r*delta for r in R]
        masses=[b]
        us=[u]
        beta=[lam]
        F=[1+lam]
        alpha=[Q(0)]
        w=[Q(1)]
        require(0<2*(a+u)/b<lam,"prefix margins")
        for z,y,c in zip(d,d[1:],C):
            l=c*(y-z)
            v=(1-c)*(y-z)
            B=((z*l)**2-(y*v)**2)/(Q0(z)*l*l-Q0(y)*v*v)
            L=(y*y-B*Q0(y))/(l*l)
            require(L*v*v==z*z-B*Q0(z),"left endpoint")
            require((L-1)*(l-v)-B*(z+y-a-1)==2*(z+v),"linear coefficient")
            require(B>beta[-1] and (L-1-B)*l>2*(z+v),"weights")
            beta.append(B)
            F.append(L)
            alpha.append(L-1-B)
            w.append(lam/B)
            masses.append(l)
            us.append(v)
        pi=[z-y for z,y in zip(w,w[1:]+[Q(0)])]
        require(min(pi)>0 and sum(pi)==1,"convex combination")
        for k in range(23):
            dat=[Q(i==k) for i in range(23)]
            P,G,S,X,Y=dat[:5],dat[5:10],dat[10:15],dat[15:19],dat[19:]
            # B and its fills have indices 0..3. A has Python index -1.
            full=S[-1]
            tail=S[0]
            lhs=Q(0)
            rhs=S[-1]
            score=Q(0)
            err=Q(0)
            lb=S[-1]
            for i in range(4):
                z=d[i-1] if i else a
                m=masses[i]
                v=us[i]
                h=z+v
                dp=P[i-1]-P[i]
                step=join(z,m,v,full,S[i],P[i-1],P[i],G[i-1],G[i])
                if i:
                    tail=join(z-a-u,m,v,tail,S[i],P[i-1],P[i],G[i-1],G[i])
                require(step==join(a,d[i]-a-u,u,S[-1],tail,P[-1],P[i],G[-1],G[i]),"associativity")
                A=comp(u,d[i]-a-u,P[-1],P[i],G[-1],G[i],tail)
                Z=A-(1-d[i])*((d[i]-a)*G[i]-P[-1]+P[i])
                r=comp(v,m,P[i-1],P[i],G[i-1],G[i],S[i])
                if i:
                    require(Z-previous==r+Q0(z)*G[i-1]-Q0(d[i])*G[i]-
                            (z+d[i]-1-a)*dp,"crossing")
                    require(step==full+F[i]*S[i]+beta[i]*(Z-previous)+alpha[i]*r,"fill")
                else:
                    require(step==full+F[i]*S[i]+lam*Z,"prefix")
                U=v*v*G[i-1]-Y[i]+2*m*dp-m*m*G[i]-S[i]
                e=(Y[i]+m*m*G[i]+X[i]-v*v*G[i-1])/(2*m)
                score+=2*h*e+(z*z-v*v)*G[i-1]-(d[i]**2-m*m)*G[i]-(F[i]-1)*X[i]
                err+=(1+h/m)*(S[i]-X[i])+h/m*U
                lb+=F[i]*X[i]
                require(step==lb+score+err,"observed prefix")
                lhs+=pi[i]*step
                rhs+=w[i]*(F[i]*S[i]+alpha[i]*r)
                full,previous=step,Z
            require(lhs==rhs+lam*A,"weighted cancellation")
    print("OK  four-prefix identities on 12 parameter pairs x 23 formal basis vectors")


def comb_checks():
    """Independently form the residual of Zhang's eight-node certificate.
    All products in this function are exact. The polynomial is represented
    by linear coefficients in p and by a symmetric Gram matrix for y,g.
    """
    obj=json.loads(Path(__file__).with_name("zhang-comb.json").read_text())
    n=1+len(obj["edges"])
    L={int(k):Q(v) for k,v in obj["leaf_probs"].items()}
    m=[Q(obj["M0"])]; u=[Q(0)]; parent=[None]; times=[Q(0)]
    for i,j,a,b in obj["edges"]:
        require(i<j==len(m),"tree order")
        parent.append(i);m.append(Q(b));u.append(Q(a))
        times.append(times[i]+u[-1]+m[-1])
    require(sum(L.values())==1 and min(L.values())>0 and set(L)==set(range(n))-set(parent),"leaves")
    require(all(t+ m[0]==1 for i,t in enumerate(times) if i in L),"path mass")
    require(min(m)*21>=1 and max(m)<1 and min(u[1:])>0,"sizes")
    q=[Q(obj["q_bounds"][str(i)]) for i in range(n)]
    require(all(v>0 and v**13>=w**10 for v,w in zip(q,m)), "comb powers")
    weight=[L.get(i,Q(0)) for i in range(n)]
    for i in reversed(range(1,n)):
        weight[parent[i]]+=weight[i]
    cost=sum(a*b for a,b in zip(q,weight))
    require(weight[0]==1 and cost==Q(99972473353,10**11)<1,"comb expected cost")
    for j in range(1,21):
        require((j+1)**13<=3**13*j**10,"comb base cost")
    # y0 = 0, p0 = 0. y1,...,y7 followed by g0,...,g7.
    size=2*n-1
    M=[[Q(0) for _ in range(size)] for _ in range(size)]
    P=[Q(0)]*n
    def y(i):return i-1 if i else None
    def g(i):return i+n-1
    def cross(i,j,v):
        if i is not None and j is not None:
            M[i][j]+=v/2
            M[j][i]+=v/2
    def square(items,v):
        for (i,a),(j,b) in product(items,repeat=2):
            cross(i,j,v*a*b)
    # Sum the two-block identity along each path. Prefix mass equals m0 + elapsed.
    for i in range(1,n):
        a=parent[i]; w=weight[i]; h=m[0]+times[a]
        P[a]+=2*w*(h+u[i]); P[i]-=2*w*(h+u[i])
        cross(g(a),g(a),w*(h*h-u[i]**2))
        cross(g(i),g(i),-w*((h+u[i]+m[i])**2-m[i]**2))
    cert=list(map(Q,obj["mu"]))
    require(min(cert)>=0, "dual signs")
    it=iter(cert)
    for i in range(1,n):
        a=parent[i]
        for v in range(n):
            z=next(it)
            P[v]-=2*z*m[i];P[i]+=2*z*m[i]
            square([(y(a),1),(g(a),-u[i]),(y(v),-1)],-z)
            square([(y(i),1),(y(v),-1)],z)
            cross(g(i),g(i),z*m[i]**2)
    for i in range(n):
        if i in L: continue
        for j in range(n):
            if i==j:continue
            z=next(it)
            P[j]-=z;P[i]+=z
            cross(g(i),y(j),z);cross(g(i),y(i),-z)
    require(next(it,None) is None and not any(P), "comb potentials")
    require(all(type(t)==Q for row in M for t in row),"rational matrix")
    # PSD by Schur complements, including exact zero rows.
    rank=0
    for i in range(size):
        pivot=M[i][i]
        require(pivot>=0,"negative diagonal")
        if pivot==0:
            require(not any(M[i][i:]),"zero pivot with nonzero row")
            continue
        rank+=1
        for j in range(i+1,size):
            for k in range(i+1,size):
                M[j][k]-=M[j][i]*M[i][k]/pivot
    require((len(cert),rank,size)==(84,10,15),"certificate dimensions")
    print(f"OK  Zhang 8-node comb, {len(cert)} multipliers, cost {cost}, PSD rank {rank}/{size}")

def potential_checks():
    """Check the block identity and join for scalar formal data on a
    quadratic-form basis. Squared norms add coordinate by coordinate."""
    def test(vec,ha,hb,u):
        X,ga,gA,gb,gB,fa,fA,fb,fB,v,w=vec
        xA=X-ha*ga
        yA=xA-gA
        Y=yA-u*gA
        xB=Y-hb*gb
        yB=xB-gB
        pA=fA-gA**2/2
        pB=fB-gB**2/2
        a=1+ha
        b=1+hb
        m=a+b+u
        def B(x,y,p,g,m):
            return (x-v)**2-(y-v)**2-2*m*(p-w)-m*m*g*g
        def cpart(h,f,fend,g):
            return h*(2*(f-fend)+(1-h)*g*g)
        ca=cpart(ha,fa,fA,ga)-a*(a-1)*gA*gA
        cb=cpart(hb,fb,fB,gb)-b*(b-1)*gB*gB
        ct=cpart(ha,fa,fB,ga)+cpart(1+u,fA,fB,gA)+cpart(hb,fb,fB,gb)-m*(m-1)*gB*gB
        def slack(x,g,f):
            return w-(f-g*g/2)-g*(v-x+g)
        require(B(X,yB,pB,gB,m)-ct==2*(ha*slack(X,ga,fa)+(1+u)*slack(xA,gA,fA)+hb*slack(Y,gb,fb)+slack(xB,gB,fB)),"block expansion")
        extra=2*(a+u)*(pA-pB)+(a*a-u*u)*gA*gA-(m*m-b*b)*gB*gB
        require(ct==ca+cb+extra,"raw join expansion")
        require(B(X,yB,pB,gB,m)==B(X,yA,pA,gA,a)+B(Y,yB,pB,gB,b)+2*u*slack(xA,gA,fA)+extra,"abstract credit join")
    # Degree <=2 in these 11 coordinates, including linear parts and cross terms.
    pts=[[Q(0)]*11]
    for i in range(11):
        for sign in (-1,1):
            pts.append([Q(sign*(i==j)) for j in range(11)])
        for k in range(i):
            pts.append([Q(j in (i,k)) for j in range(11)])
    # For fixed data each identity is also degree <=2 in (ha,hb,u).
    # Nonnegative triples 0, e_i, 2e_i, e_i+e_j form an interpolation set.
    triples=[(0,0,0)]+[tuple(t*(i==j) for j in range(3)) for i in range(3) for t in (1,2)]
    triples+=[(1,1,0),(1,0,1),(0,1,1)]
    for h in triples:
        for vec in pts:
            test(vec,*map(Q,h))
    print(f"OK  block and join identities on the {len(pts)} x {len(triples)} interpolation grid")

if __name__=="__main__":
    branch_checks()
    potential_checks()
    comb_checks()
\end{lstlisting}

\codefile{proof/tree.py}{Both tree certificates and the finite recurrences of \cref{sec:random}.}
\begin{lstlisting}
"""Reconstruct the Section 7 certificate from the printed integers.

Only the Python standard library is used. The solver that found these
integers is unnecessary. Run this file to check both the matrix and the
observation/bit bounds. All arithmetic through the tests is exact.
"""
from fractions import Fraction as Q
from pathlib import Path
from math import isqrt
from bisect import bisect_left
import json
import re


def require(ok, description):
    if not ok:
        raise ArithmeticError(description)


def solve(rows):
    """Rational Gauss-Jordan elimination of an augmented square system."""
    size = len(rows)
    require(all(len(row) == size+1 for row in rows), "square system")
    for i in range(size):
        k = next((j for j in range(i, size) if rows[j][i]), None)
        require(k is not None, "singular system")
        rows[i], rows[k] = rows[k], rows[i]
        pivot = rows[i][i]
        rows[i] = [x/pivot for x in rows[i]]
        for j in range(size):
            if i != j and rows[j][i]:
                a = rows[j][i]
                rows[j] = [x-a*y for x,y in zip(rows[j], rows[i])]
    return [row[-1] for row in rows]


def schur(H):
    """Return all positive pivots and the zero-row indices, in order."""
    A = [row[:] for row in H]
    pivots, zeros = [], []
    for i, row in enumerate(A):
        pivot = row[i]
        if not pivot:
            require(not any(row[i:]), "zero pivot with a nonzero row")
            zeros.append(i)
            continue
        require(pivot > 0, "negative pivot")
        pivots.append(pivot)
        for j in range(i+1, len(A)):
            if A[j][i]:
                a = A[j][i]/pivot
                for k in range(i+1, len(A)):
                    A[j][k] -= a*row[k]
    return pivots, zeros


def transcription(obj, labels, solution):
    """Cross-check the two printed tables, JSON data and Lean input."""
    root = Path(__file__).resolve().parents[1]
    n = len(obj["parent"])
    def rows(block):
        return [line.rstrip("\\").split("&") for line in block.splitlines()
                if line and line[0].isdigit()]
    text = (root/"manuscript/main.tex").read_text(encoding="utf-8")
    figure = text.split(r"\label{fig:fan}")[0].rsplit(r"\begin{figure}",1)[1]
    table = rows(figure.split(r"\end{tabular}")[0])
    require(len(table) == 25, "printed node count")
    offset = 2 if n == 17 else 5
    for i,row in enumerate(table[:n]):
        expected = [obj["mass"][i],obj["excess"][i],obj["path_weights"].get(str(i),0)]
        require(int(row[0]) == i and row[1] == ("--" if not i else str(obj["parent"][i])), "printed order")
        require([int(u or 0) for u in row[offset:offset+3]] == expected, "printed node")
    block = text.split(r"\begin{minipage}{\linewidth}\centering\small")[1 if n == 17 else 2]
    table,rest = block.split(r"\end{minipage}")[0].split(r"\end{tabular}")
    pairs = [(k,int(x)) for row in rows(table) for k,x in zip(row[::2],row[1::2])]
    require(len(pairs) == len(obj["assigned"]) and dict(pairs) == obj["assigned"], "printed multipliers")
    require([int(k) for row in rows(rest) for k in row] == obj["solve_for"], "printed unknowns")
    require(obj["multiplier_denominator"] == 10**6 and obj["power_denominator"] == 10**8, "units")
    text = (root/"lean/Tree.lean").read_text(encoding="utf-8")
    rule = text.split(f"def tree{n} : Rule where")[1].split("  gram :=")[0]
    def field(key):
        return int(rule.split("\n  "+key+" := ")[1].splitlines()[0])
    def entries(key):
        block = rule.split("\n  "+key+" := [")[1].split("]")[0]
        return [[int(v) for v in row.split(",")] for row in re.findall(r"⟨([^⟩]+)⟩",block)]
    require([field(k) for k in ("top","bot","coins","s","z")] ==
            obj["exponent"]+[obj["bit_count"],obj["denominator"],obj["power_denominator"]], "Lean units")
    nodes = entries("nodes")
    require(len(nodes) == n, "Lean node count")
    for i,(parent,m,u,_,w,_,power,_) in enumerate(nodes):
        require((parent,m,u,w,power) == (max(0,obj["parent"][i]),obj["mass"][i],obj["excess"][i],
                obj["path_weights"].get(str(i),0),obj["upper_powers"][i]), "Lean node")
    den = field("den")
    lean = [(labels.index((kind,i,j)),Q(v,den)) for kind in ("B","S") for i,j,v in entries(kind.lower()+"s")]
    require(len(lean) == len(solution) and dict(lean) == solution, "Lean rational multipliers")
    print(f"OK  tree{n} manuscript tables, JSON and Lean input agree")


def check_tree(name="tree17"):
    obj = json.loads(Path(__file__).with_name(name+".json").read_text())
    a,b = obj["exponent"]
    par = obj["parent"]
    n = len(par)
    m = [Q(v,obj["denominator"]) for v in obj["mass"]]
    u = [Q(v,obj["denominator"]) for v in obj["excess"]]
    probs = {int(i):Q(w,2**obj["bit_count"]) for i,w in obj["path_weights"].items()}
    q = [Q(v,obj["power_denominator"]) for v in obj["upper_powers"]]
    require(par[0] == -1 and all(0 <= par[i] < i for i in range(1,n)), "tree order")
    require(n == len(m) == len(u) == len(q), "vector sizes")
    require(set(probs) == set(range(n))-set(par), "leaves")
    require(sum(probs.values()) == 1 and min(probs.values()) > 0, "law")
    require(min(m) > 0 and max(m) < 1 and u[0] == 0 and min(u[1:]) > 0, "scales")
    require(all(x > 0 and x**a >= y**b for x,y in zip(q,m)), "power bounds")
    d, paths, costs = [m[0]], {}, []
    for i in range(1,n):
        d.append(d[par[i]]+u[i]+m[i])
        if i in probs:
            require(d[i] == 1, "path mass")
            nodes, j = [], i
            while j >= 0:
                nodes.append(j)
                j = par[j]
            paths[i] = nodes[::-1]
            costs.append(sum(q[j] for j in nodes))
    require(max(costs) < 1, "worst path cost")

    # A form is a pair (P,H) representing P.p + z^T H z. Coordinate y0
    # is omitted. We keep p0 to check translation invariance explicitly.
    size = 2*n-1
    def empty():
        return [Q(0)]*n, [[Q(0)]*size for _ in range(size)]
    def Y(i): return i-1
    def G(i): return n-1+i
    def cross(H,i,j,t):
        if i >= 0 and j >= 0:
            H[i][j] += t/2
            H[j][i] += t/2
    def square(H, terms, t):
        for i,x in terms:
            for j,y in terms:
                if i >= 0 and j >= 0:
                    H[i][j] += t*x*y
    def scaled_add(form, other, factor):
        P,H = form
        R,J = other
        for i,coef in enumerate(R):
            if coef: P[i] += factor*coef
        for i,row in enumerate(J):
            for j,coef in enumerate(row):
                if coef: H[i][j] += factor*coef

    # Sum the joins along each path. Do not assume a special tree shape.
    target = P,H = empty()
    for leaf,path in paths.items():
        w = probs[leaf]
        for i in path[1:]:
            j = par[i]
            P[j] += 2*w*(d[j]+u[i])
            P[i] -= 2*w*(d[j]+u[i])
            H[G(j)][G(j)] += w*(d[j]**2-u[i]**2)
            H[G(i)][G(i)] -= w*(d[i]**2-m[i]**2)

    # Multiplier slots start at zero. Generate only the terms needed.
    labels = [("B",i,j) for i in range(1,n) for j in range(n)]
    labels += [("S",i,j) for i in range(n) if i not in probs for j in range(n) if i != j]
    def term(h):
        kind,i,j = labels[h]
        R,J = empty()
        if kind == "B":
            v = par[i]
            square(J,[(Y(v),1),(G(v),-u[i]),(Y(j),-1)],Q(1))
            square(J,[(Y(i),1),(Y(j),-1)],Q(-1))
            J[G(i)][G(i)] -= m[i]**2
            R[i] -= 2*m[i]
            R[j] += 2*m[i]
        else:
            R[i] -= 1
            R[j] += 1
            cross(J,G(i),Y(j),Q(-1))
            cross(J,G(i),Y(i),Q(1))
        return R,J

    v = [m[0]-x for x in d[1:]]+[Q(1)]*n
    def linear(form):
        R,J = form
        r = [sum(x*y for x,y in zip(row,v)) for row in J]
        return R[1:]+r[:n-1]+r[n:]  # omit p0 and the g0 row
    assigned = {int(h):Q(w,obj["multiplier_denominator"]) for h,w in obj["assigned"].items()}
    unknown = obj["solve_for"]
    require(len(set(unknown)) == len(unknown) == 3*(n-1), "unknown indices")
    require(not (assigned.keys() & set(unknown)), "overlapping indices")
    require(all(0 <= h < len(labels) for h in list(assigned)+unknown), "slot range")
    for h,w in assigned.items():
        scaled_add(target,term(h),-w)
    cols = [linear(term(h)) for h in unknown]+[linear(target)]
    sol = solve([list(row) for row in zip(*cols)])
    for h,w in zip(unknown,sol):
        scaled_add(target,term(h),-w)
        assigned[h] = w
    require(min(assigned.values()) > 0, "active multiplier signs")
    require(not any(P), "potential coefficients")
    require(all(type(t) == Q for row in H for t in row), "exact matrix")
    require(all(sum(x*y for x,y in zip(row,v)) == 0 for row in H), "constant-gradient null vector")
    require(all(H[i][j] == H[j][i] for i in range(size) for j in range(size)), "symmetry")
    require(all(not any(H[G(i)]) for i in probs), "leaf rows")
    idx = [j for j in range(size) if j != G(0) and j not in {G(i) for i in probs}]
    reduced = [[H[i][j] for j in idx] for i in idx]
    piv,zeros = schur(H)
    positive,absent = schur(reduced)
    require(not absent and len(piv) == len(idx) == 2*n-len(probs)-2, "residual rank")
    require(len(zeros) == 1+len(probs), "nullity")
    if name == "tree17":
        require((a,b,n,len(labels),len(assigned)) == (4,3,17,416,76), "printed dimensions")
        require(max(costs) == Q(99999433,10**8) and obj["bit_count"] == 7, "printed bound")
        require(min(assigned.values()) > Q(6,100000), "multiplier lower bound")
    if name == "tree25":
        require((a,b,n,len(labels),len(assigned)) == (67,50,25,912,122), "printed dimensions")
        require(max(costs) == Q(99999536,10**8) and obj["bit_count"] == 7, "printed bound")
        require(min(assigned.values())*10**8//1 == 25700 and min(positive)*10**8//1 == 647, "matrix checks")
    if name == "tree17":
        require(min(assigned.values())*10**8//1 == 6117 and min(positive)*10**8//1 == 149, "matrix checks")
    require(all((z-Q(1,10**8))**a < t**b for z,t in zip(q,m)), "minimal upper powers")
    require(list(paths)[costs.index(max(costs))] == (8 if n==17 else 22), "printed maximizing leaf")
    transcription(obj, labels, assigned)
    print(f"OK  {name} p={a}/{b}, {len(paths)} paths, largest path cost bound {max(costs)}")
    print(f"OK  {len(assigned)}/{len(labels)} positive multipliers, unique system of size {len(unknown)}, PSD rank {len(piv)}/{size}")
    print(f"OK  floor(10^8 times smallest positive multiplier) = {min(assigned.values())*10**8//1}")
    print(f"OK  floor(10^8 times smallest reduced pivot) = {min(positive)*10**8//1}")
    return obj, list(paths.values()), assigned, H


def check_budgets(obj,paths):
    # A[j]/10000 is a lower approximation to the j-observation capacity.
    a,b = obj["exponent"]
    if (a,b) == (4,3):
        base, jmax, C, H, reserve, bits = 167, 57, Q(5,4), 3500, 500, 4
    else:
        base, jmax, C, H, reserve, bits = 239, 75, Q(127,100), 5000, 675, 5
    require(10**a*C.denominator**a > C.numerator**a*15**b, "smallest root")
    A = [0,10000]
    for j in range(2,jmax+1):
        r = j//2
        u,v = A[r],A[j-r]
        total = u+v
        c = (total+isqrt(total**2+4*u*v))//2
        require(A[-1] < c and c >= total and (c-total)*c <= u*v, "rounded join")
        A.append(c)
    require(A[-2] < base*10000 <= A[-1], "base threshold")
    require(A[-1] == (1702273 if base==167 else 2409260), "last capacity")
    M = obj["mass"]
    require(obj["denominator"] == 10000 and min(M)*base > 10000, "minimum child")
    require(min(M)*H >= 15*10000, "count induction")
    require(all(min(M[t[0]],M[t[-1]])*H >= reserve*10000 for t in paths), "bit induction")
    obs, splits = [0],[0]
    worst = [(0,1,0),(0,1,0)]
    for h in range(1,2*H+1):
        raw = bisect_left(A,min(h,2*base)*5000)
        n,I = raw,0
        if h >= 2*base:
            sub = [(h*v+9999)//10000 for v in M]
            require(max(sub) < h, "strict recursion")
            n = max(n,max(sum(obs[sub[i]] for i in t) for t in paths))
            I = 1+max(sum(splits[sub[i]] for i in t) for t in paths)
        obs.append(n)
        splits.append(I)
        require(n >= obs[-2] and I >= splits[-2], "monotone table")
        if h >= 31:
            rhs = C.numerator**a*(h-1)**b
            for j, quantity in enumerate([n,7*bits*(I+int(h>=2*reserve))]):
                lhs = 2**b*(C.denominator*quantity)**a
                require(lhs <= rhs, "observation budget" if j == 0 else "bit budget")
                p,q,t = worst[j]
                if lhs*q > rhs*p:
                    worst[j] = (lhs,rhs,h)
    near = tuple(t for u,v,t in worst)
    require(near == ((33,1082) if base == 167 else (474,1537)), "worst ratios")
    last = obs[-1],splits[-1]
    require(last == ((557,15) if base == 167 else (720,15)), "last counts")
    print(f"OK  {2*H} half-unit bounds, last pair {last}, tightest ratios h={near}")


if __name__ == "__main__":
    for name in ("tree17","tree25"):
        problem,paths,_,_ = check_tree(name)
        check_budgets(problem,paths)
    require(127**67 * 118**300 < 72800**67 * 29**300, "ternary comparison")
    require(all((j+1)**67 <= 5**67*j**50 for j in range(1,239)), "Appendix E primitive base bound")
    print("OK  T=728 comparison and all 238 primitive base bounds in Appendix E")
\end{lstlisting}

\codefile{proof/four_stops.py}{Rational replay of the four stopping points.}
\begin{lstlisting}
"""All four stopping endpoints with exact gradients and rational score intervals.

The examples are calls of type V at m=256, N=1, tau=1, with all children
in the base case. The function is a one-dimensional asymmetric Huber loss.
This verifier never calls the floating-point gradient policy.
"""
from fractions import Fraction as Q
from math import ceil
from functools import lru_cache

def check(ok):
    if not ok:
        raise ArithmeticError("exact stopping check failed")

@lru_cache(maxsize=None)
def power(s):
    """An outward rational enclosure of s^(400/511), for 0<s<=256."""
    check(0<s<=256)
    n=10**9
    y=s**400*n**511
    L,H=0,256*n+1
    while L+1<H:
        m=(L+H)//2
        if m**511<=y:
            L=m
        else:
            H=m
    check(L**511<=y<H**511)
    return (Q(L,n),Q(H,n))

def stop(cutoff):
    m=Q(256)
    a=Q(21,47)
    x=(1-a)/(1+a)
    u=a*x
    b=(100*x-7)/93
    delta=x-b
    R=(Q(1),Q(2,5),Q(3,20),Q(0))
    share=(Q(2,3),Q(2,3),Q(3,4))
    point=a*m
    def gradient(t):
        return max(-cutoff,min(t,Q(1)))
    def obj(t):
        g=gradient(t)
        return g*t-g*g/2
    data=[]
    def leaf(t):
        nonlocal point
        check(1<t<210)
        h=(t-1)/(ceil(t)-1)
        for _ in range(ceil(t)-1):
            g=gradient(point)
            data.append((obj(point),g*g,h))
            point-=h*g
        g=gradient(point)
        return point-g,m*m*g*g
    prev,g=leaf(a*m)
    check(prev==0 and g==m*m)
    n=ceil(a*m)
    lo=n-4*power(a*m)[1]
    hi=n-4*power(a*m)[0]
    z=a
    tvals=[]
    for i in range(4):
        d=1-delta*R[i]
        if i==0:
            v,l,price,k=u,b,x*x,Q(4)
        else:
            l=(d-z)*share[i-1]
            v=d-z-l
            pz=(z-a)*(1-z)
            py=(d-a)*(1-d)
            beta=((z*l)**2-(d*v)**2)/(pz*l*l-py*v*v)
            price=l*l/(d*d-beta*py)
            k=Q(4*151,150)
        check(z+v+l==d and price>0)
        step=1+m*v
        data.append((obj(point),gradient(point)**2,step))
        point-=step*gradient(point)
        end,g2=leaf(m*l)
        nb=ceil(m*l)
        n+=nb
        def add(budget):
            xi=price*(nb-k*budget)
            est=((end-prev)**2+l*l*g2+xi-v*v*g)/(2*l)
            return xi+2*(z+v)*est+(z*z-v*v)*g-(d*d-l*l)*g2
        lo+=add(power(m*l)[1])
        hi+=add(power(m*l)[0])
        lower=lo-n+4*power(m*d)[0]
        upper=hi-n+4*power(m*d)[1]
        check(lower<=upper)
        check(lower>0 or upper<0)
        # Rational intervals determine the sign. Text shows a rounded midpoint.
        tvals.append(float((lower+upper)/2))
        check(n==len(data)+1 and sum(q[-1] for q in data)+1==m*d)
        final=obj(point)
        actual=sum(h*(2*(val-final)+(1-h)*G) for val,G,h in data)
        actual-=m*d*(m*d-1)*gradient(point)**2
        check(actual>=hi)
        if lower>0:
            return i,n,tvals
        prev,g,z=end,g2,d
    raise ArithmeticError("the fourth score failed")

if __name__=="__main__":
    for k,(t,count) in enumerate([(44,201),(47,206),(46,208),(45,210)]):
        j,n,s=stop(Q(t,100))
        check((j,n)==(k,count))
        print(f"OK  clip -{t}/100, d{j}, n={n}, approximate margins",
              [round(z,6) for z in s])
\end{lstlisting}

\codefile{proof/tree17.json}{Data of the 17-node tree.}
\begin{lstlisting}
{
  "exponent": [4, 3],
  "bit_count": 7,
  "denominator": 10000,
  "parent": [-1, 0, 1, 0, 3, 0, 5, 0, 7, 7, 9, 7, 11, 7, 13, 9, 15],
  "mass": [1438, 60, 6752, 179, 6423, 557, 5651, 949, 5010, 1004, 3116, 342, 4138, 110, 4632, 522, 2079],
  "excess": [0, 13, 1737, 67, 1893, 211, 2143, 530, 2073, 407, 2556, 128, 2475, 27, 2314, 114, 2957],
  "path_weights": {"2": 14, "4": 20, "6": 26, "8": 13, "10": 18, "12": 16, "14": 15, "16": 6},
  "power_denominator": 100000000,
  "upper_powers": [23351736, 2155825, 74485944, 4893728, 71746950, 11465458, 65176943, 17098172, 59549525, 17836116, 41705957, 7952792, 51593248, 3396601, 56146982, 10920761, 30788666],
  "multiplier_denominator": 1000000,
  "assigned": {"0": 187302402, "35": 42872653, "71": 9527713, "107": 4302366, "147": 9871727, "155": 4886, "157": 1480, "159": 100220, "165": 262180, "183": 40151088, "191": 3089, "211": 170104118, "217": 95165634, "247": 28198266, "267": 65426, "274": 389145, "282": 1737, "286": 645, "289": 1212, "302": 30121, "308": 53381, "318": 62287, "330": 46493, "334": 113304, "350": 80034, "382": 126698, "395": 610534, "398": 100027},
  "solve_for": [1, 19, 21, 32, 34, 53, 66, 70, 93, 100, 113, 123, 134, 138, 168, 169, 181, 189, 195, 201, 202, 209, 227, 236, 253, 265, 270, 272, 276, 279, 290, 291, 306, 327, 332, 340, 342, 346, 348, 358, 363, 366, 367, 377, 381, 390, 410, 412]
}
\end{lstlisting}

\codefile{proof/tree25.json}{Data of the 25-node tree.}
\begin{lstlisting}
{
  "exponent": [67, 50],
  "bit_count": 7,
  "denominator": 10000,
  "parent": [-1, 0, 1, 0, 3, 0, 5, 0, 7, 7, 9, 7, 11, 7, 13, 9, 15, 9, 17, 5, 19, 9, 21, 15, 23],
  "mass": [1443, 42, 6768, 133, 6491, 356, 5978, 691, 5361, 648, 3932, 345, 4455, 114, 4959, 842, 2361, 278, 3220, 151, 5469, 83, 3639, 303, 1703],
  "excess": [0, 9, 1738, 49, 1884, 159, 2064, 494, 2011, 392, 2400, 122, 2450, 28, 2271, 355, 2774, 103, 2731, 35, 2387, 24, 2586, 61, 3068],
  "path_weights": {"2": 11, "4": 17, "6": 20, "8": 2, "10": 6, "12": 16, "14": 17, "16": 9, "18": 9, "20": 9, "22": 9, "24": 3},
  "power_denominator": 100000000,
  "upper_powers": [23582336, 1683858, 74727057, 3980057, 72432594, 8298366, 68116242, 13612530, 62797830, 12975249, 49827922, 8106255, 54694802, 3547554, 59249157, 15775899, 34053456, 6899847, 42926776, 4375499, 63739537, 2799454, 47029967, 7357805, 26685761],
  "multiplier_denominator": 1000000,
  "assigned": {"0": 289750993, "51": 67105549, "103": 15947972, "155": 69113, "211": 11552926, "227": 12003, "229": 29159, "249": 16759, "263": 33247711, "283": 2102, "307": 138810324, "313": 74518570, "367": 15090955, "389": 67208, "393": 299694, "395": 12046, "397": 20241, "421": 68530590, "427": 1393, "439": 130815, "445": 9108, "455": 51728750, "509": 331229449, "521": 214401441, "529": 42013, "533": 909, "535": 12339, "565": 68643271, "589": 68979, "616": 257, "626": 163112, "631": 1259, "646": 29728, "652": 141476, "661": 464, "670": 49231, "691": 11278, "694": 86221, "718": 6055, "766": 126788, "774": 13151, "779": 207726, "790": 118830, "838": 62098, "842": 3885, "861": 482, "862": 40171, "878": 7634, "881": 455058, "886": 184529},
  "solve_for": [1, 33, 45, 48, 53, 77, 98, 100, 129, 145, 148, 169, 183, 198, 213, 247, 248, 269, 279, 298, 299, 319, 331, 335, 348, 361, 387, 398, 411, 447, 448, 469, 477, 495, 498, 511, 531, 548, 573, 591, 598, 600, 602, 607, 618, 643, 650, 676, 690, 703, 706, 708, 724, 726, 736, 740, 764, 767, 778, 804, 806, 809, 814, 830, 831, 837, 851, 859, 870, 885, 902, 904]
}
\end{lstlisting}

\codefile{proof/zhang-comb.json}{The eight-node certificate of Zhang \cite{Z}, used only for comparison. It is the third entry of \texttt{certificates/certs\_exact.json} in the repository \url{https://github.com/attain104/bpep-randomized-gd-13-10}, with the formatting changed. The data are licensed under CC BY 4.0, \url{https://creativecommons.org/licenses/by/4.0/}.}
\begin{lstlisting}
{"name":"8-BLOCK COMB (p=13/10)","p_num":13,"p_den":10,"M0":"1361/5000","edges":[[0,1,"437/2500","553/1000"],[0,2,"11/625","483/10000"],[2,3,"1109/5000","4401/10000"],[2,4,"9/500","377/5000"],[4,5,"2673/10000","753/2500"],[4,6,"93/5000","753/10000"],[6,7,"3081/10000","333/2000"]],"leaf_probs":{"1":"6261/10000","3":"1077/5000","5":"119/1000","7":"79/2000"},"q_bounds":{"0":"2297093/6250000","1":"31700511/50000000","2":"9719673/100000000","3":"53187399/100000000","4":"13691137/100000000","5":"39730059/100000000","6":"13677167/100000000","7":"5036373/20000000"},"mu":["567/500000000","91898737/1000000000","3551/1000000000","79039119410593/811251000000000","223551/500000000","9310983027180464069/95698355017500000000","2797243836698377/2624538000000000","125916931130353/1841490000000000","18147035007/1000000000","57/25000000","855464328703/96600000000","57/25000000","4561/200000000","57/25000000","4591/500000000","57/25000000","23/15625000","62855648762116489/638363399625000000","3/781250","37058483/500000000","3501/10000000","41670813/500000000","1004277299948077/1740595500000000","31723303/500000000","6173/250000000","2629/500000000","33394286186893544701/2336907449500000000","2629/500000000","14659140393004695510029/3524056433846000000000","2629/500000000","32113/1000000000","2629/500000000","201/50000000","215966532228577/875984607421875","2919/200000000","141216157/1000000000","399919/1000000000","124950493/1000000000","103856162538043/178686900000000","393449/4000000","2377/200000000","544791/1000000000","309/8000000","136189/250000000","4956353689/250000000","544711/1000000000","1926700257103/376500000000","544417/1000000000","5959/1000000000","9744168892740997/21928299750000000","5021/250000000","781733/3906250","793901/500000000","205264071/1000000000","20481262947833/49388062500000","14910129/125000000","15533737/500000000","1080878541865443/2341250000000000","13699399/500000000","435009/1000000000","5532523/200000000","3819772444047961/9365000000000000","2558431/125000000","131/40000000","1357422038971691/33095000000000000","24888279/1000000000","65048461/200000000","1177053/40000000","281983613/1000000000","23684309/1000000000","29/25000000","3893873869892803487/31413774000000000000","1667/500000000","65089349/1000000000","2865577/50000000","34490798034713264093/44446290000000000000","47048321/1000000000","1451/1000000000","2820166417822053872827931/8513519481810000000000000","4361/1000000000","105905291/1000000000","76803/200000000","17194314497352971484893/152027133603750000000000","4609119/62500000"]}
\end{lstlisting}

\end{document}